\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[left=23mm,right=23mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage[hidelinks,bookmarksopen=false,bookmarksnumbered,pdfdisplaydoctitle]{hyperref}
\hypersetup{pdftitle={Positivity of the theta arithmetic sum at every prime},
 pdfauthor={Robert Renneson},
 pdfsubject={A proof of Conjecture 1.1 of Berndt, Bhat, Meyer, Xie and Zaharescu},
 pdfkeywords={Hardy sums, theta functions, modular products, Kloosterman sums, Lean}}
\renewcommand{\subsectionmark}[1]{}
\newcommand{\chapterhead}[4]{%
  \clearpage
  \section[#4]{#2}\label{doc:#3}%
  \markboth{#1.\enspace #4}{}}
\newcommand{\entry}[3]{\hyperref[doc:#3]{%
  \makebox[2em][r]{#1}\hspace{1.15em}#2\leaders\hbox to 0.8em{\hss.\hss}\hfill
  \makebox[1.65em][r]{\pageref*{doc:#3}}}\par}
\newtheorem*{mainthm}{Theorem}
\newtheorem*{paritycor}{Corollary}
\newtheorem*{obs}{Lemma}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Positivity of the theta arithmetic sum\\[3pt]at every prime\par}
\vspace{9pt}
\begingroup
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
{\large Robert Renneson\footnote{I initiated and directed this project. OpenAI's GPT-6 Astra models developed
the proof, implemented the finite checks and the Lean formalization, and drafted the
manuscript. See page~\pageref{methodology} for the methodology and attribution.}\par}
\endgroup
\vspace{3pt}
28 December 2026
\end{center}
\setcounter{footnote}{0}
\begin{abstract}
Let \(S(p)\) be the sum of \((-1)^{j+1+\lfloor hj/p\rfloor}\)
over \(1\le h,j<p\). We prove that \(S(p)\) exceeds both \(p/1250\)
and \(p\log p/46\,250\) for every prime \(p\). This proves the
positivity conjecture of Berndt, Bhat, Meyer, Xie and Zaharescu on
the Hardy sums associated with the classical theta function.
For odd \(p\) it gives a strict bias towards odd residues in the
products of two odd integers chosen uniformly below \(p\).
Cotangent reciprocity separates a positive term from a signed remainder.
We bound the remainder by exploiting congruence restrictions shared by
many of its summands. Finite interval estimates connect the calculation
at small primes to a uniform estimate for the infinite range.
A Lean~4 proof of the same bounds uses the Lean compiler and runtime
to evaluate the finite tests.
\end{abstract}

\section{Introduction}\label{doc:prime_positivity}
The transformation law of \(\log\vartheta_3\) involves the Hardy sum
\[
 S(h,k)=\sum_{j=1}^{k-1}(-1)^{j+1+\lfloor hj/k\rfloor}.
\]
Write \(S(k)=\sum_{h=1}^{k-1}S(h,k)\).
Berndt, Bhat, Meyer, Xie and Zaharescu \cite[Conjecture~1.1]{bbmxz}
asked whether \(S(p)\) is positive for every prime
\(p>5\). For composite moduli the sign can change, as their example
\(S(945)=-296\) shows. We prove the following quantitative result.
Throughout, \(\log\) denotes the natural logarithm.

\begin{mainthm}
For every prime \(p\),
\[
 S(p):=\sum_{h=1}^{p-1}\sum_{j=1}^{p-1}(-1)^{j+1+\lfloor hj/p\rfloor}
 >\max\left\{\frac p{1250},\,\frac{p\log p}{46\,250}\right\}.
\]
\end{mainthm}

There is a simple interpretation in the multiplication table modulo \(p\).
Write \([t]_p\) for the least nonnegative residue of \(t\) modulo \(p\).

\begin{paritycor}
Let \(p\) be an odd prime. If \(a,b\) are independent and uniform
on \(\{1,3,\ldots,p-2\}\), then
\[
 \Pr\bigl([ab]_p\ {\rm is\ odd}\bigr)
  =\frac12+\frac{S(p)}{(p-1)^2}
  >\frac12+\frac{p}{(p-1)^2}
               \max\left\{\frac1{1250},\frac{\log p}{46\,250}\right\}.
\]
\end{paritycor}
\vspace{8pt}
{\small\textit{2020 Mathematics Subject Classification.} Primary 11N37.
Secondary 11F20, 11L05, 68V20.\par
\textit{Keywords.} Hardy sums, modular products, theta functions,
Kloosterman sums, formal verification.\par}

\clearpage
\begin{proof}[Proof of the corollary]
Substitute \(h=p-a\). Since \(p\nmid aj\), the exponent has the
parity of \(\lfloor aj/p\rfloor\). Pair \(j\) with \(p-j\). The two
floors add to \(a-1\), so the terms cancel for even \(a\) and coincide
for odd \(a\). Exactly one member of each pair is odd. Hence
\[
 S(p)=2\sum_{\substack{1\le a,b<p\\a,b\ {\rm odd}}}
             (-1)^{\lfloor ab/p\rfloor}.
\]
Since \(ab\) and \(p\) are odd, the sign is positive precisely when
\([ab]_p\) is odd. If \(N\) of the \(m^2\) ordered pairs have that
property, where \(m=(p-1)/2\), then \(S(p)=2(2N-m^2)\).
Divide by \(4m^2\) and apply the theorem.
\end{proof}

\subsection*{The scale of the bias}
The asymptotic formula in \cite[Theorem~A]{renneson} is
\[
 S(p)=\tfrac12p\log p+
 O\bigl(p(\log p)^{3/4}(\log\log p)^2\bigr)
 \qquad(p\longrightarrow\infty\text{ through primes}).
\]
Fraser \cite{fraser} also gives the leading term
\(\frac12p\log p\), with error \(O(p(\log p)^{19/20})\).
Thus the probability in the corollary tends to \(1/2\) from above,
with excess asymptotic to \((\log p)/(2p)\). Leung also formalized
the growth statement \(S(p)/p\to\infty\) along the odd primes in
Lean \cite{leung}. Such a limit allows finitely many exceptions to
positivity. The earlier explicit estimate \cite[Theorem~B]{renneson}
gives \(S(p)>(2/5)p\log p\)
when \(\log\log p\ge250\). Even a direct test of every prime up to
\(10^{1000}\) would leave a large interval below that threshold.
The proof here does not use these asymptotic results or the earlier cutoff.

One can see the size of the main term by looking at the corner
\(ab<p\) of the odd multiplication table. Each such pair yields
an odd residue. Their number is
\[
 U_0(p)=\sum_{\substack{1\le a<p\\a\ {\rm odd}}}
       \left(\frac{p}{2a}+O(1)\right)
     =\frac p4\log p+O(p).
\]
The excess of odd over even residues in the whole table is \(S(p)/2\).
It follows from the earlier asymptotic that the signed contribution
from \(ab>p\) is \(o(p\log p)\). This latter contribution can have
either sign. For instance, direct enumeration gives
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
\(p\) & Pairs \(m^2\) & \(U_0(p)\) & Excess for \(ab>p\) & Total excess \(S(p)/2\)\\
\midrule
7 & 9 & 5 & 0 & 5\\
11 & 25 & 10 & \(-3\) & 7\\
31 & 225 & 37 & \(6\) & 43\\
233 & \(13\,456\) & 408 & \(-188\) & 220\\
\bottomrule
\end{tabular}
\end{center}
The all-prime question is whether the negative contribution can ever
cancel the entire corner. Our proof controls the full sum after a
finite Fourier transformation.

The relation to Dedekind sums is also useful for comparison.
For odd \(j<p\) the row \(\sum_{h=1}^{p-1}(-1)^{\lfloor hj/p\rfloor}\)
is \(8s(j,2p)-4s(j,p)\) in the usual notation \cite[\S1.1]{renneson}.
Minelli, Sourmelidis and Technau \cite[Theorem~2.1]{minelli} study
a related bias by averaging over denominators. Here the denominator
is fixed throughout the estimate.

\clearpage
\subsection*{Proof of the theorem by ranges}
\pdfbookmark[2]{Proof of the theorem by ranges}{assembly}\label{proof:ranges}
We use the normalization
\[
     x=\log p,\qquad G=\frac{\pi^2}{8p}S(p),\qquad
     g(x)=\max\{1/1000,x/37000\}.
\]
The following table gives the estimates proved in the indicated
sections. Each entry is a strict lower bound for \(G\). The finite
inequalities used in the proofs are part of the argument.

\begin{center}
\setlength{\tabcolsep}{6pt}\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}llrl@{}}
\toprule
Range for \(p>5\) & Method & Lower bound & Proof\\
\midrule
\(x\le24\) & Direct sums and signed prefixes & \(0.001\) & \S\ref{doc:bridge_start}\\
\(24<x\le37\) & Arithmetic progressions & \(0.001\) & \S\ref{doc:bridge_front}\\
\(37\le x\le186\) & Joint bounds for inverse residues & \(0.04063480\) & \S\S\ref{doc:bridge_positivity}--\ref{doc:bridge_smooth_bounds}\\
\(186\le x\le1250\) & Extension of the angular bounds & \(0.03967200\) & \S\ref{doc:bridge_extension}\\
\(1250\le x\le9\,000\,000\) & Weighted prime sums & \(0.004x\) & \S\ref{doc:bridge_middle}\\
\(\log x\ge16\) & Uniform angular estimate & \(0.011x\) & \S\ref{doc:bridge_limit}\\
\bottomrule
\end{tabular}
\end{center}
\begin{proof}[Deduction of the theorem]
For \(x\le37\), \(g(x)=0.001\). On \(37\le x\le1250\) we have
\(g(x)\le1250/37000<0.03967200\). For larger \(x\), the last two
rows each give \(G>x/37000\) wherever they apply, and they overlap
since \(e^{16}<9\,000\,000\). Consequently
\[
     \frac{S(p)}p=\frac8{\pi^2}G>\frac45 g(x)
      =\max\left\{\frac1{1250},\frac{x}{46\,250}\right\},
\]
where we used \(\pi^2<10\). Direct evaluation gives
\(S(2)=1,\ S(3)=2,\ S(5)=4\), which also satisfy the bounds.
\end{proof}

The first calculation treats \(1\,154\,106\,841\) primes individually.
Beyond \(e^{24}\) the finite tests certify whole intervals of \(x\).
For instance, on \(37\le x\le186\) they use the \(144\) possible
values of \(p^{-1}\bmod 630\) and \(596\) closed intervals of length
\(1/4\). Section~\ref{doc:bridge_positivity} derives the bound for a
general interval and gives the full arithmetic of the smallest margin.
The two later transitions remove first the need to distinguish residue
classes and then the need for a finite upper limit on \(x\).

The table uses the numerical implementation described in
\S\ref{doc:bridge_arithmetic}. Section~\ref{sec:lean} gives a second
implementation of the argument in Lean, with a different subdivision
of the range. It proves the theorem directly from the defining double
sum. The two calculations share mathematical ideas but use separate
programs for their finite inequalities. In particular neither a
numerical estimate from the table nor a run of the Python proof is
a hypothesis of the Lean theorem.

The conclusion for \(p>5\) settles \cite[Conjecture~1.1]{bbmxz}.
The stronger thresholds \(S(p)>2p\) for \(p>233\) and \(S(p)>3p\)
for \(p>3119\) in \cite[Conjectures~3.1 and~3.2]{bbmxz} do not
follow from these constants.

\subsection*{Methodology and attribution}\label{methodology}
Robert Renneson selected the problem and directed the project.
OpenAI's GPT-6 Astra models, including GPT-6.3 Astra, developed the
estimates and proof, wrote the numerical programs and the Lean
formalization, and prepared the manuscript, examples and references.
Anthropic's Claude Fable 5.1 assisted with analysis and review in the
earlier work on the asymptotic formula. Section~\ref{sec:lean} records
the computational assumptions and the checks performed on two builds.

\clearpage
\subsection*{Why the rows must be estimated together}
\pdfbookmark[2]{Why the rows must be estimated together}{method}
For \(x\ge24\), \hyperref[doc:bridge_common]{two finite transforms\,\textsuperscript{\scriptsize\S2}}
and \hyperref[doc:bridge_fourier]{a short Fourier estimate\,\textsuperscript{\scriptsize\S3}} replace the
rows by weighted cotangent sums. The starting
inequality is
\begin{equation*}
G>.616789x+.296-E_F-
\sum_{\substack{1\le a\le Q\\a\ {\rm odd}}}
\left(\frac1a-\frac a{Q^2}\right)T_a(p),
\qquad Q=\lfloor e^7\sqrt p\rfloor ,
\end{equation*}
where \(E_F\) bounds the Fourier truncation error and
\begin{equation*}
T_a(p)=-\frac{\pi}{2a}\sum_{\substack{1\le j<a\\j\ {\rm odd}}}
\cot\frac{\pi pj}{2a}.
\end{equation*}
Reciprocity supplies the positive linear term. We have to bound
the signed remainder from above. Using the separate absolute
bounds \((\log a+.82)/2\) would give an error quadratic in \(x\).
The key is that all the rows in this sum have the same \(p\).
The coefficient \(0.616789\) is close to
\(\frac12\sum_{a\ {\rm odd}}a^{-2}=\pi^2/16\). Even an error of the
right order in \(x\) has to be controlled with a sufficiently small
constant. The following observation gives a simple instance of the
divisibility estimates in \S\ref{doc:bridge_common}.

\begin{obs}
Fix integers \(h,m\) with \(pm\ne h\), and let \(z>1\).
Among primes \(q\ge z\) distinct from \(p\), one has
\[
  \sum_{h[p^{-1}]_q\equiv m\pmod q}\frac1q
              \le\frac{\log|pm-h|}{z\log z}.
\]
\end{obs}
\begin{proof}
Every prime in the sum divides \(pm-h\). The sum of their logarithms
is therefore at most \(\log|pm-h|\). For each such \(q\),
\(1/q\le\log q/(z\log z)\).
\end{proof}

For example, the residue \(-1\) gives the largest possible value of
\(T_q(p)\) when \(p\equiv-1\pmod{2q}\) and \(q\) is odd. The corresponding
primes \(q\) all divide \(p+1\). More generally, repeated reciprocity
associates a large contribution with a small difference
\(h[p^{-1}]_{2a}-ja=m\). Such an event forces \(a\mid pm-h\).
When \(a=dq\), keeping the cofactor \(d\) fixed permits a common bound
for many \(q\). Conversely, keeping \(q\) fixed forces different
cofactors to use the same inverse modulo \(q\). Both restrictions
enter the proof.

The intermediate range requires more than the removal of exceptional
terms. We subtract trigonometric polynomials from the rows and bound
their sum jointly by completion. We then bound the residual as a
function of an angle and of \(a/\sqrt p\). For products of small
factors the inverse residues must agree on every common divisor.
Section~\ref{doc:bridge_smooth_bounds} enforces this agreement by
linear inequalities. Near \(x=24\) we also use the actual arithmetic
progression containing \(p\).

\clearpage
\subsection*{Guide to the proof and accompanying files}
\pdfbookmark[2]{Guide to the proof and accompanying files}{guide}
Each section below numbers its own displayed equations and its own
subsections. A superscript section number on a cross-reference
identifies the section containing the cited formula or subsection.

\begingroup
\small
\setlength{\parskip}{1.8pt}
\entry{01}{Statement and method}{prime_positivity}
\entry{02}{Finite transforms and odd Euclidean paths}{bridge_common}
\entry{03}{The short Fourier sum}{bridge_fourier}
\entry{04}{The intermediate estimate}{bridge_positivity}
\entry{05}{Joint completion of the radial polynomials}{bridge_completion}
\entry{06}{Rows with a large prime factor}{bridge_folded_bounds}
\entry{07}{Compatible residues on smooth rows}{bridge_smooth_bounds}
\entry{08}{The initial prime calculation}{bridge_start}
\entry{09}{Testing arithmetic progressions}{bridge_front}
\entry{10}{Extending the angular argument}{bridge_extension}
\entry{11}{The weighted prime estimate}{bridge_middle}
\entry{12}{The infinite tail}{bridge_limit}
\entry{13}{Verification arithmetic}{bridge_arithmetic}
\entry{14}{The proof in Lean}{lean}
\endgroup

The companion archive \texttt{verification.zip} contains two
directories. The commands in \S\S2--13 are relative to
\texttt{numerical/}. The Lean proof and its own instructions are
in \texttt{lean/}. Each directory can be used separately.

From \texttt{numerical/}, with the packages in
\texttt{requirements.txt} and Python assertions enabled, run
\begin{small}
\begin{verbatim}
python -B -u experiments/codex/prime_positivity.py --threads 14
\end{verbatim}
\end{small}
The first stage tests auxiliary routines. The other six correspond to
the table on page~\pageref{proof:ranges}. Each stage runs in a separate
process with array bounds checking. A complete run exits successfully
and ends with \texttt{All numerical proof checks passed}.

\begin{center}
\small\setlength{\tabcolsep}{6pt}\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}lll@{}}\toprule
\textsf{\bfseries Stage} & \textsf{\bfseries Entry file} & \textsf{\bfseries What is checked}\\ \midrule
{\small\ttfamily audit} & {\small\ttfamily bridge\_\allowbreak{}audit.py} & Independent comparisons\\
{\small\ttfamily start} & {\small\ttfamily bridge\_\allowbreak{}start.py} & All primes through \(\lfloor e^{24}\rfloor\)\\
{\small\ttfamily front} & {\small\ttfamily bridge\_\allowbreak{}front.py} & 7,488 cases, including progressions\\
{\small\ttfamily central} & {\small\ttfamily bridge\_\allowbreak{}certificate.py} & 85,824 cases\\
{\small\ttfamily extension} & {\small\ttfamily bridge\_\allowbreak{}extension.py} & 246 intervals and 144 residues\\
{\small\ttfamily middle} & {\small\ttfamily bridge\_\allowbreak{}middle.py} & 270 intervals\\
{\small\ttfamily limit} & {\small\ttfamily bridge\_\allowbreak{}limit.py} & One angular moment and uniform bounds\\
\bottomrule\end{tabular}\end{center}

The inputs specify coefficients, partitions and the order of tests.
The programs recompute the inequalities from these choices.
The shorter command
\begin{small}
\begin{verbatim}
python -B experiments/codex/check_positivity_record.py
\end{verbatim}
\end{small}
checks hashes, progression lengths and the recorded summaries. It
does not rerun the six range calculations. For an example that can
be inspected separately, see the worked interval at the end of
\S\ref{doc:bridge_positivity}.

\chapterhead{2}{Common identities for the prime sign proof}{bridge_common}{Finite transforms and odd Euclidean paths}
\setlength{\parskip}{4.5pt plus 1.2pt minus 1.0pt}
These details fix the signs, factors of two, endpoints and path
conventions used in the certificates. All logarithms are natural.
Write \(p\) for an odd prime, \(x=\log p\), and put
\begin{equation*}
S(p)=\sum_{1\le h,j<p}(-1)^{j+1+\lfloor hj/p\rfloor},
\qquad G=\frac{\pi^2}{8p}S(p).
\end{equation*}

\subsection*{\texorpdfstring{1. Two finite transforms}{1. Two finite transforms}}
\pdfbookmark[2]{1. Two finite transforms}{bridge_common-1}
Write \(L(t)=\operatorname{sgn}\sin(2\pi t)\), with value zero at
discontinuities. Unless specified, the letters \(a,h,j,r,u\) in
this section run through the positive odd integers below \(p\).
For odd \(k,b\) with \(k>0\), let
\begin{equation*}
K_k(b)=\sum_{0<r<k,\ r\ {\rm odd}}\cot\frac{\pi br}{2k},\quad
T_k(b)=-\frac{\pi K_k(b)}{2k},\quad
w_p(r)=\frac{\pi}{2p}\cot\frac{\pi r}{2p}.
\end{equation*}
On odd integers \(z\bmod 2p\), the functions
\(\sin(\pi hz/p)\) are orthogonal with squared norm \(p/2\) by
the geometric progression. They form a basis for functions odd
under \(z\mapsto-z\) by dimension. For \textbf{any} odd \(b\),
\begin{equation*}
\sum_{z\bmod 2p,\ z\ {\rm odd}}L(z/(2p))\sin(\pi bz/p)
=2\sum_j\sin(\pi bj/p)=\cot(\pi b/(2p)).
\end{equation*}
The last equality follows by summing the progression, also when
\(p\mid b\). Hence for odd \(z\),
\begin{equation*}
L(z/(2p))=\frac4\pi\sum_h w_p(h)\sin(\pi hz/p).
\end{equation*}
Replacing \(z\) by \(z+p\) changes both signs, extending the
identity to all integers.

Changing \(h\) in the original definition to \(p-a\) gives the sign
\((-1)^{\lfloor aj/p\rfloor}\). The even \(a\) cancel under
\(j\mapsto p-j\), and for odd \(a\) the two members of each such
pair agree. Consequently
\begin{equation*}
S(p)=\sum_a\sum_{z\bmod 2p,\ z\ {\rm odd}}L(z/(2p))L(az/(2p)).
\end{equation*}
Expand the second factor and sum first in \(z\), then in \(a\).
For the inner cotangent sum use multiplication by \(h\bmod2p\)
on the odd residue classes up to sign, excluding \(p\). If
\(ha\equiv\pm u\bmod 2p\) with \(u<p\), then
\(L(u x_h)=\mp1\) for \(x_h=[(2h)^{-1}]_p/p\), since
\([a/2]_p=(a+p)/2\). This proves both formulas
\begin{equation*}
\boxed{\quad G=\sum_h w_p(h)\frac{\pi K_p(h)}{2p}
=-\sum_h w_p(h)\sum_u w_p(u)L(ux_h).\quad}\tag{1}
\end{equation*}
Here \([\,]_p\) denotes the least nonnegative representative.

\subsection*{\texorpdfstring{2. Shortening one sum}{2. Shortening one sum}}
\pdfbookmark[2]{2. Shortening one sum}{bridge_common-2}
Let \(Q=\lfloor\sqrt p\,e^d\rfloor\) and
\(W_Q(a)=(1/a-a/Q^2)_+\). The error bound \(E_F\) in
\hyperref[doc:bridge_fourier]{the short Fourier estimate\,\textsuperscript{\scriptsize\S3}},
(1), gives
\begin{equation*}
G\ge\sum_{a\le Q,\ a\ {\rm odd}} W_Q(a)\frac{\pi K_p(a)}{2p}-E_F.\tag{2}
\end{equation*}
In this application only the outer \(w_p\) in (1) is changed.
For \(x\ge23,\ 0\le d\le7\) the estimate applies as written.
For \(14\le x<23\) we use the elementary cosine choice \(D=HC\)
with the checks in \hyperref[doc:bridge_start]{the starting calculation\,\textsuperscript{\scriptsize\S8}}.
The short Fourier proof includes the precise trigonometric
approximation and a statement of the complete Kloosterman bound.

Two small conventions are useful for reproducing the constants.
For \(m\) divisible by four, pair odd frequencies \(h<m/2\)
with \(m-h\). The combined Vaaler sine coefficient in units
of \(4/\pi\) is
\((2+\pi(1-2h/m)\cot(\pi h/m))/m\le1/h\), since
\(\cot v\le 1/v\) on \(0<v<\pi/2\). All these coefficients
are nonnegative. For even \(n\ge2\), the sum of odd reciprocals
below \(n\) is \(\le .654+\tfrac12\log n\), by keeping 1 and
applying the midpoint bound to the rest. Use \(n=m/2\).
For a cutoff at a general real \(z\ge 1000\) the sum through
\(z\) is \(\le .64+\tfrac12\log z\). Indeed keep 1, 3, 5, 7, 9
and use the midpoint bound with last endpoint at most \(z+1\).

\subsection*{\texorpdfstring{3. Cotangent reciprocity and the row with modulus \(a\)}{3. Cotangent reciprocity and the row with modulus a}}
\pdfbookmark[2]{3. Cotangent reciprocity and the row with modulus a}{bridge_common-3}
For odd \(k>h>0\) we use the following form of cotangent reciprocity,
which also applies to the interpolation nodes.
\begin{equation*}
\frac{\pi K_k(h)}{2k}
=\frac{J(k/h)}{2h}-T_h(k),\qquad
J(z)=\int_0^\infty\!
\left(\frac{\tanh(zs)}{\tanh s}-\frac{\tanh s}{\tanh(zs)}\right)ds .
\end{equation*}
This holds also when \(k,h\) have a common divisor, as needed
at the interpolation nodes. For \(z\ge1,\ c_0=\gamma_{\rm E}+\log(4/\pi)\),
\begin{equation*}
c_0(1-1/z)\le J(z)-\log z
\le\min\{1.47(1-1/z),c_0(1-z^{-2})\},\qquad .818<c_0<.82.
\end{equation*}
To prove reciprocity integrate \(\tan(\pi h z)\cot(\pi k z)\)
counterclockwise on the rectangle \(0\le\Re z\le1/2,\ |\Im z|\le T\).
At \(0,1/2\) the singularities are removable. The residues at
\(j/k,\ 0<j<k/2\) sum to \(K_k(h)/(\pi k)\) by setting \(r=k-2j\),
and those at \(r/(2h)\), \(0<r<h\) odd, sum to \(-K_h(k)/(\pi h)\).
The two lists are disjoint by parity. A canceled pole contributes
zero. Both horizontal integrands converge uniformly to one.
The integrands on the vertical sides at height \(t\) are
\(\tanh(\pi ht)/\tanh(\pi kt)\) and its reciprocal. The residue
theorem and \(s=\pi h t\) now give the formula.

For the bounds, differentiation under the integral gives
\begin{equation*}
z^2(J'(z)-1/z)=\int_0^\infty u
\left[(\coth(u/z)-z/u)\operatorname{sech}^2u+
\tanh(u/z)\operatorname{csch}^2u\right]du .\tag{3a}
\end{equation*}
Local domination follows from boundedness at zero and exponential
decay at infinity. Both \(\coth t-1/t\) and \(\tanh t\) increase,
so \(J(z)-\log z\) is increasing and concave in \(1-1/z\). Its
initial slope is
\(\int_0^\infty4s/\sinh(2s)\,ds-1=\pi^2/4-1<1.47\) by summing
the odd reciprocal squares. Its limiting value follows along odd
integers \(k\) by using \(h=1\) in reciprocity. Subtract
\(2\sum_{r<k,\ r\ {\rm odd}}1/r=\log k+\gamma_{\rm E}+\log2+o(1)\).
The difference tends to
\(\tfrac12\int_0^1(\pi\cot(\pi t/2)-2/t)\,dt=\log(2/\pi)\).
This proves the tangent and chord bounds involving \(1-1/z\).
The remaining bound follows from convexity in \(z^{-2}\) in \S{}5.
The checker for the positive initial sum uses
\(H_{1000}-\log1000-1/2000<\gamma_{\rm E}<H_{1000}-\log1000\),
by integral and trapezoid bounds, and \(3.14159<\pi<3.142\).

Thus (2) is a positive sum of initial edges minus the signed sum
of \(W_Q(a)T_a(p)\) and the error. For any odd unit \(r\bmod 2a\)
we have
\begin{equation*}
|T_a(r)|\le J(a)/2\le(\log a+.82)/2 .\tag{3}
\end{equation*}
Indeed multiplication by \(r\) permutes the odd labels below
\(a\) up to sign, and the cotangents at these labels are
positive. Apply reciprocity with \(h=1\).

For an odd \(a>1\) and odd \(p\) coprime to \(a\), reduce \(p\)
modulo \(2a\) to \(\varepsilon h\), \(0<h<a,\ \varepsilon=\pm1\).
Then \(T_a(p)=\varepsilon T_h(a)-\varepsilon J(a/h)/(2h)\).
Repeat from \(k=a,h\) down to \(h=1\), replacing \((k,h)\)
by \((h,r)\) when \(k=2mh+\varepsilon' r,\ 0<r<h\).
The sign \(\sigma\) starts at \(\varepsilon\) and is multiplied
by \(\varepsilon'\) at this step. Hence \(T_a(p)\) is a sum
of \(-\sigma J(k/h)/(2h)\) over the resulting edges.
The absolute sum on edges with \(h\ge K\) is bounded by
\((\log a+1.47)/(2K)\). Use \(1/h\le1/K\) on the logarithms
and telescope \(1/h-1/k\) on the corrections. This proof works
for any real \(K\ge1\).

\subsection*{\texorpdfstring{4. Edge labels on the inverse circle}{4. Edge labels on the inverse circle}}
\pdfbookmark[2]{4. Edge labels on the inverse circle}{bridge_common-4}
Here is a direct proof of the particular crossing facts used in
the calculation. It needs no assertion about generic irrational
points, and no primality of the modulus \(a\). Put
\(B=[p^{-1}]_{2a}\), \(\theta=B/(2a)\). On every edge there are
integers \(i,j,U,V\) and a sign \(\delta\) such that
\begin{equation*}
\begin{aligned}
hB-ja&=\delta U,\qquad kB-ia=\delta V,\\
kU-hV&=a,\qquad |V|<U,\qquad \sigma=(-1)^j\delta.
\end{aligned}\tag{4}
\end{equation*}
On the first edge take \(i=B,\ V=0,\ U=1,\ \delta=\varepsilon\).
Then \(j=(hB-\delta)/a\) is even. For the next edge use
\begin{equation*}
\begin{array}{lll}
U'=2mU-V,&V'=-\varepsilon' U,&\delta'=-\varepsilon'\delta,\\
i'=j,&j'=\varepsilon'(i-2mj).&
\end{array}
\end{equation*}
Since \(m\ge1\), we have \(U'>U\). Also \(i,j\) have opposite
parity by the first two equations and \(kU-hV=a\). Thus the sign
rule in (4) gives \(\sigma'=\varepsilon'\sigma\). Substitution
proves the other equations by induction.

In particular \(kj-hi=-\delta\), and
\begin{equation*}
0<\delta(2h\theta-j)=U/a<1/(k-h)\le1/2,\qquad
|k-a/U|<h .\tag{5}
\end{equation*}
Thus \(j\) is the nearest integer to \(2h\theta\).
For \(a\ge H>1\), take the unique crossing \(h<H\le k\).
The congruence \(kj\equiv-\delta\bmod h\) and (5) prove the
arc enumeration in \hyperref[doc:bridge_positivity]{the intermediate proof, \S{}3\,\textsuperscript{\scriptsize\S4}}.
Reducing \(k\) by a multiple of \(2h\) preserves the congruence
and can only enlarge the allowed arc. There is no division by
\(a\bmod h\). If the edge is adverse (\(\sigma=-1\)), the signed
integer \(m_h=\delta U\) satisfies \(pm_h\equiv h\bmod a\) and is
either positive even or negative odd. This follows from
\(m_h\equiv1-j\bmod2\). For \(h=1\) these are exactly the two
adverse terminal cases for the centered representative of
\(p^{-1}\bmod a\).

For caps \(c\ge11\),
\begin{equation*}
\min\{J(z),c+.82\}\le (c+.83)(1-1/z),\qquad z\ge1 .
\end{equation*}
Above \(z=100c+83\) use the cap. Below it, divide the upper
bound in \S{}3 by \(1-1/z\) and use the increasing function
\(z\log z/(z-1)\) plus 1.64. At \(100c+83\) this is below
\(c+.83\), first at \(c=11\) and then by differentiation.
In fact the derivative of \(z\log z/(z-1)\) is at most
\(1/(z-1)\). Hence the absolute capped contribution of all
edges before the crossing is at most \((c+.83)/(2k)\). It is
zero when only \(h<K\) is retained and \(k\ge K\).
Deleting edges with lower entry at least \(K\) and capping the
rest can cost, in an upper bound for \(T_a(p)\), at most
\begin{equation*}
\frac{\log a+1.47}{2K}+
\frac12\sum_{\sigma=-1,\ h<K}\frac{(\log(k/h)-c)_+}{h}.
\end{equation*}
This follows from \S{}3 and the fact that capping the subtracted
terms increases the sum.

\subsection*{\texorpdfstring{5. Directed kernel tables}{5. Directed kernel tables}}
\pdfbookmark[2]{5. Directed kernel tables}{bridge_common-5}
For the common numerical kernel use
\(C(y)=J(1/\sqrt y)+\frac12\log y\) for \(0<y\le1\) and
\(C(0)=c_0\). Multiplying (3a) by \(z/2\) and using
the partial fractions of \(\coth\) and \(\tanh\) gives
\begin{equation*}
-C'(y)=\int_0^\infty u^2\sum_{n\ge1}
\left(\frac{\operatorname{sech}^2u}{(\pi n)^2+yu^2}
+\frac{\operatorname{csch}^2u}{(\pi(n-1/2))^2+yu^2}\right)du .
\end{equation*}
Thus \(-1<C'\le0,\ 0\le C''<1\). In detail the values at zero
dominate the positive integrands for \(-C'\) and \(C''\).
For \(m=2,4\) the integral of \(u^m\operatorname{csch}^2u\)
on the positive axis is \(2^{1-m}m!\zeta(m)\), and replacing
\(\operatorname{csch}\) by \(\operatorname{sech}\) multiplies the
answer by \(1-2^{1-m}\), by the exponential series. Summing the
reciprocal powers gives \(-C'(0)=7\pi^2/72<1\) and
\(C''(0)=127\pi^4/21600<1\). The chord from 0 to 1 gives
\(C(y)\le c_0(1-y)\). The routine
{\small\ttfamily kernel\_\allowbreak{}bounds} ({\small\ttfamily cotangent\_\allowbreak{}margin\_\allowbreak{}audit.py})
uses nodes 0 and \((j/63)^2\) for odd \(1\le j\le63\).
At nonzero nodes use reciprocity and the two finite cotangent sums.
At zero extend the first positive node interval by \(1/63^2\)
upwards. At an interior \(y\in[\alpha,\beta]\), the line through
the endpoint upper bounds is an upper bound. The line through the
lower bounds minus \((y-\alpha)(\beta-y)/2\) is a lower bound.

In {\small\ttfamily correction} ({\small\ttfamily prefix\_\allowbreak{}screen.py}) these
estimates give a second grid \(y=(j/16384)^2\), now used by
monotonicity alone. The code rounds out at scale \(2^{30}\) from
scale \(2^{48}\). For larger integer logarithms shift right by
\(s\) places until the leading integer \(m<16384\). Bracket
\(\log n-s\log2\) by \(\log m,\log(m+1)\), or \(\log m\) exactly
if there is no shift. Tables of integer logarithms sum
\begin{equation*}
\log(n/(n-1))=2\sum_{j\ge1,\ j\ {\rm odd}}
\frac{1}{j(2n-1)^j},
\end{equation*}
using a geometric remainder after the last computed term.
All signs of the logarithm and correction errors are kept separate
until the upper or lower edge bounds have been formed.

\subsection*{\texorpdfstring{6. When a large inverse ratio forces an edge}{6. When a large inverse ratio forces an edge}}
\pdfbookmark[2]{6. When a large inverse ratio forces an edge}{bridge_common-6}
We give a short converse to (5) for the only range needed in the
descent argument. Let \(h\ge1\) be odd, \(hB=ja+m,\ (h,j)=1\),
and suppose
\begin{equation*}
0<2h|m|<a .\tag{6}
\end{equation*}
Then \(h\) occurs on the path from \(a\), with exactly this label
\(j,m\).

Indeed if \(h\) is skipped there is an edge \(k>r\) with
\(r<h<k\). Write \(rB-j'a=\delta U,\ kB-ia=\delta V\) as in
(4). The determinant \(kj'-ri=-\delta\) gives integers
\(A,D\) with
\begin{equation*}
(h,j)=A(r,j')+D(k,i).
\end{equation*}
Here \(D\ne0\) by primitivity, and \(A,D\) have opposite signs.
Since \(0<h<k\) and \(k>r\) we have
\(|A|r>(|D|-1)k\), hence \(|A|\ge |D|\).
Parity of \(h\) makes the inequality strict. Thus
\(|m|=|AU+DV|>U\), whereas
\begin{equation*}
a|D|=|hU-r(AU+DV)|\le hU+r|m|<2h|m|.
\end{equation*}
This contradicts (6). The label is unique by (5).

For an odd prime \(q\) and \(a=dq<p\), suppose an edge has
\(Y=a/(h|m|)>2q\). Put \(g=(h,q)\), write
\(B=B_d+2dt\) with \(B_d=[p^{-1}]_{2d}\), and put
\begin{equation*}
h_0=h/g,\qquad m_0=m/g,\qquad j_0=(q/g)j-2h_0t.
\end{equation*}
Then \(g\mid m,\ (h_0,j_0)=1\) and
\(h_0B_d=j_0d+m_0\). The new ratio
\(Y_0=d/(h_0|m_0|)=g^2Y/q>2g^2\) gives an edge at \(d\) by
(6), with the same sign. The integer
\(N=|pm_0-h_0|/d\) lies in \([1,p)\), since \(h_0<d<p\) and
\(0<|m_0|<d/2\). Moreover
\begin{equation*}
(pm_0-h_0)/d\equiv-p(j_0+2h_0t)\pmod q .
\end{equation*}
The right side vanishes if \(g=1\), and is nonzero if \(g=q\)
by \((j,h)=1\). This recovers \(g=q/(q,N)\), so the
descent is injective for fixed \(q\), even if \(q\mid d\).

\subsection*{\texorpdfstring{7. Charges for the removed excess on large prime factors}{7. Charges for the removed excess on large prime factors}}
\pdfbookmark[2]{7. Charges for the removed excess on large prime factors}{bridge_common-7}
We detail the bound \(E_>\) used in both the intermediate proof
and its extension. This also supplies the descent and progression
estimates used for other cuts. See
the scalar checker ({\small\ttfamily bridge\_\allowbreak{}excess.py}).
We take \(24\le x\le X\le1250,\ D=\lceil X/2+7\rceil,\ K=524289\).
In this section \(X\) may be a rounded upper bound, such as \(N\)
in the intermediate proof.

For odd \(a=dq\le Q,\ q=P^+(a)>e^{10}\), take the adverse edges
from \S{}4 with \(h<K\). The cost is the sum of
\((\log(k/h)-11)_+/(2ah)\). Let
\(Y=a/(h|m|),\ r=|m|/d,\ R=e^{11}-1\), where \(m=\delta U\).
Use \(k/h<1+Y\) and \(\log^+ v=\max(0,\log v)\) to get
\begin{equation*}
(\log(k/h)-11)_+\le
\log^+(Y/(2q))
+\log^+\frac q{R h\max(r,1/(2h))}.\tag{7}
\end{equation*}
Indeed the left side is at most \(\log^+(Y/R)\), and the two
arguments multiply to \(Y/R\) when \(r\le1/(2h)\).

For the first term descend by \S{}6. At each earlier edge the primes
with \(g=1\) divide a common positive integer less than \(p\),
so their log sum is at most \(X\). Others have \(g=q\) and thus
an additional factor \(1/q\) from \(h=gh_0\). Repeated largest
factors are allowed. Since
\(\log^+(Y/(2q))\le\log^+(Y_0/2)\le\log(k_0/h_0)\),
we can sum over the earlier edges by using \(\log d\) and
dropping \(1/h_0\). In particular if \(q\ge e^s,\ q>e^l\)
at this cofactor, a sufficient charge is
\begin{equation*}
\frac{\log d}{2d}\left(Xe^{-s}/s+1/(e^l-1)\right).\tag{8}
\end{equation*}
Use the integral over integers beyond \(e^l\) for the reciprocal
squares. The same bound for the squares holds for \(q\ge e^l\)
by integrating from \(\lceil e^l\rceil-1\).

For the second term, fix \(d,h\). By (4) and the sign rule, \(m\)
is congruent to \(p^{-1}h\bmod d\), positive even or negative odd.
If its least nonnegative representative is \(b\), put \(\theta=b/d\).
The positive distances \(r\) lie in the two lists
\(2i+\theta,2i+1-\theta,\ i\ge0\), when \(b\) is even, and in
these lists shifted up by one when \(b\) is odd. Each distance
in each list specifies at most one label. At that label all the
primes divide \((pm-h)/d\ne0\).

\subsubsection*{\texorpdfstring{From \(e^{10}\) through \(e^{16}\)}{From e^{10} through e^{16}}}
For \(10\le t\le16\) put \(P_t=\prod_{3\le q\le e^t}(1-1/q)^{-1}\)
and \(B_t=\sum_{3\le q\le e^t}\log q/(q-1)\), over primes.
The odd smooth mass and its log moment are \(P_t,P_tB_t\).
The sieve ({\small\ttfamily bulk\_\allowbreak{}smooth.py}) gives
\(P_{10}<8.911,\ B_{10}<8.74\). By (1) of
\hyperref[doc:bridge_folded_bounds]{the folded estimate\,\textsuperscript{\scriptsize\S6}} and
\(q/(q-1)\le1.00005\) above \(e^{10}\),
\begin{equation*}
\log(P_t/P_{10})\le1.00005(\log(t/10)+.0014),\qquad
B_t-B_{10}\le1.00005(t-10+.014).
\end{equation*}
In particular \(P_t\le.9t,\ B_t\le t-1\).

In (8) take \(l=10,\ s=\max(10,\log P^+(d))\).
The log moment up to \(s\le t\) is at most \(.9t^2\)
for \(t\ge10\), using the endpoint 16 thereafter. Integrate
against \(-d(e^{-t}/t)\) from 10 to infinity to obtain
\(.9\cdot12 e^{-10}\). The second coefficient in (8) takes
the full log moment at most \(14.4\cdot15\). Together these
give \(.00025 X+.0051\).

The second term of (7) requires \(r<e^{16}/R<149\). Thus
\(|pm-h|/d<150p\), so the log weights at each label sum to
at most \(X+6\). Use
\(\sup_{q>0}\log^+(q/A)/q=1/(eA)\) for
\(A=Rh\max(r,1/(2h))\) and \(\log q>10\). The first two
distances cost at most \(2h+2\) in reciprocal clamped distances.
Indeed on the middle interval \(1/(2h)\le\theta\le1-1/(2h)\)
use convexity, and on the two outer intervals monotonicity.
For \(i\ge1\) convexity bounds a pair by \(1/(2i)+1/(2i+1)\),
and only \(2i<149\) need be counted, costing at most \(\log150\).
Thus the sum over odd \(h<K\), including \(1/h^2\), costs at most
\(2+\log K+(2+\log150)\pi^2/8<24\). Using \(P_{16}<14.4\),
this second charge is at most
\(7.2\cdot24(X+6)/(10eR)<.000107(X+6)\).
The combined allowance on this range is \(.000357 X+.0058\).

\subsubsection*{\texorpdfstring{Above \(e^{16}\)}{Above e^{16}}}
Put \(a_0=D-16,\ z=D-10,\ b=1+z/2\). Apply (8) with
\(s=l=16\). The odd log moment through \(e^{a_0}\) is at most
\(1+a_0^2/4\). Indeed \(\log t/t\) decreases after 3. Keep the
term at 3 and use the integral thereafter with density \(1/2\).
This gives the first of the three following charges.
\begin{equation*}
\begin{aligned}
&\tfrac12(1+a_0^2/4)\left(X/(16e^{16})+1/(e^{16}-1)\right),\\
&7.6(.64+\max(7,a_0)/2)6X/(16e^{16}),\\
&\frac{1.235}{2eR}
\left[(X-9)\left((b+5)\log((z+10)/10)-z/2\right)
+z+z^2/4+3b(X+1)/10\right].
\end{aligned}\tag{9}
\end{equation*}

For \(r<1\) there are at most two labels and \(|pm-h|/d<p\),
using \(|m|\le d-1,\ h<p\). Each has at most \(X/16\) primes.
The log numerator in the second term of (7) is at most
\(\log q-10\), since \(R/2>e^{10}\). After division by \(q\)
use monotonicity from \(e^{16}\), then sum the odd reciprocals
of \(d,h\) using \S{}2, enlarging \(a_0\) to at least 7 for that bound. This gives the second line of (9).

For \(r\ge1\) only labels with \(\log q>10+\log r,\ dr\le e^z\)
can contribute. Their log budget is at most \(X+1+\log r\).
Use the same maximum \(1/(eA)\) as before. The function to sum
over distances, apart from the factor \(1/(eRh)\), is
\begin{equation*}
f(r)=\frac{X+1+\log r}{r(10+\log r)}
{\bf1}_{dr\le e^z}.
\end{equation*}
It is decreasing on \(r\ge1\). Its sum is at most
\(3f(1)+\int_1^\infty f(r)\,dr\), by allowing \(2f(1)\) on the
initial pair and \(2f(2i)\) on subsequent pairs, with
\(2f(2)\le f(1)+\int_1^2f(r)\,dr\).
Sum the odd reciprocals of \(d\) at \(r=e^w\) by \(b-w/2\).
The integral becomes
\begin{equation*}
\int_0^z\frac{X+1+w}{10+w}(b-w/2)\,dw
=(X-9)((b+5)\log((z+10)/10)-z/2)+z+z^2/4 .
\end{equation*}
Finally \(\sum_{h\ {\rm odd}}1/h^2<1.235\) gives the third line.
The scalar function {\small\ttfamily cost} adds (9) to the preceding allowance.

\subsection*{\texorpdfstring{8. Two linear bounds for the entire smooth positive part}{8. Two linear bounds for the entire smooth positive part}}
\pdfbookmark[2]{8. Two linear bounds for the entire smooth positive part}{bridge_common-8}
Let \(P_t,B_t\) be as in \S{}7 and \(P^+(1)=1\). If \(x\le X\),
the following bounds include every edge, with no truncation.
\begin{equation*}
\sum_{\substack{1\le a<p,\ a\ {\rm odd}\\P^+(a)\le e^M}}
\frac{(T_a(p))_+}{a}
<\begin{cases}
31+.0046 X& (M=10),\\
45.1+.0063 X& (M=14).
\end{cases}\tag{10}
\end{equation*}
The proof uses the same allocation as the
\hyperref[doc:bridge_start]{starting calculation, \S{}3\,\textsuperscript{\scriptsize\S8}} but includes the
terminal edge in the allocation. Here are all the constants.

If \(P^+(a)\le e^7\) use the absolute bound (3), omitting \(a=1\).
Otherwise take \(f(h)=(8+\log h)/h\) on every odd \(h\ge1\).
Allow \(f(h)-f(k)\) on the edge \((k,h)\) in \(2T_a\). The sum of
these allowances is at most 8. The argument for (2) of the
starting calculation gives
\begin{equation*}
2(T_a)_+\le8+
\sum_{\rm adverse}\frac1h\log^+(\eta Y/h),
\qquad \eta=1/1250,\quad Y=a/(h|m|).
\end{equation*}
Indeed \(8-.82-\log1250>(9+\log1250)/1250\), and at
\(\alpha_h=8+\log h\) the left side in the test there stays
constant and the right side decreases. Thus the initial cost is
\begin{equation*}
P_7(B_7+.82)/2-.41+4(P_M-P_7).
\end{equation*}

Write \(a=dq,\ q=P^+(a)>e^7\). Split the logarithm on each edge
as in \S{}4 of the starting calculation, using the present \(\eta\).
For the first part take (8) of \S{}7, with \(s=l\) a lower bound
for \(\max(7,\log P^+(d))\). Use \(l=7\) on the first class,
where \(P^+(d)\le e^7\), and the classes
\(e^l<P^+(d)\le e^{l+1/8}\) for \(l=7,7+1/8,\ldots,M-1/8\).
The mass of \(\log d/d\) on the first class is \(P_7 B_7\).
On each later class it is the increment of \(P_t B_t\) between
the two endpoints.

For the other part fix \(d,h,m\). All the primes divide
\(|pm-h|/d\in[1,pq)\), so, using the smallest prime again,
\(\sum_q \log q/(X+\log q)\le1\). Hence for \(c>0\),
\(\sum_q\log^+(cq)/q\le (1+X/7)c/e\). Use
\(c=\eta/(h^2\max(|m|/d,1/(2h)))\). For the two initial
distances use \(2h+2\) as in \S{}7. Later pairs can contribute
only for \(2i<\eta e^M\), so the sum of their reciprocal bounds
is at most \(\log(\eta e^M+1)<M-7\). Using the odd sums
\(\sum h^{-2}<1.234,\ \sum h^{-3}<1.052\), we have the remaining
charge
\begin{equation*}
\frac{P_M\eta}{2e}(1+X/7)
\big(4.572+1.052(M-7)\big).
\end{equation*}
The constant and the coefficient of \(X\) are checked separately
by {\small\ttfamily simple\_\allowbreak{}coefficients} ({\small\ttfamily bridge\_\allowbreak{}excess.py}).

For the Euler products ({\small\ttfamily bulk\_\allowbreak{}smooth.py})
the functions {\small\ttfamily floors} and {\small\ttfamily data} suffice. Starting with the
degree 54 Taylor series at \(1/1000\), enclose the exponential
between successive directed products at scale \(10^{35}\),
checking equality of the two integer parts at all mesh points
through exponent 14. A sieve through \(1\,202\,604\) gives the
odd primes with logs between the resulting consecutive mesh
points. Round \(P_t\) in both directions and \(B_t\) upwards
at scale \(10^{14}\). The errors of the upper products increase
at each multiplication by \(q/(q-1)\) with upward rounding,
and those of the upper sums increase at each addition. Thus
the error of the upper product \(P_t B_t\) also increases and
the differences of these upper values bound the increments above.

\chapterhead{3}{The short Fourier sum}{bridge_fourier}{The short Fourier sum}
\setlength{\parskip}{4.5pt plus 1.2pt minus 1.0pt}
We prove the error bound \(E_F\) used in (2) of
\hyperref[doc:bridge_common]{the common identities\,\textsuperscript{\scriptsize\S2}}. The only estimate for
complete exponential sums used here or in the radial calculation
is Weil's bound for Kloosterman sums \cite{weil}, in the form given by Harcos \cite[Theorem~1]{harcos}.
With \(e(t)=\exp(2\pi i t)\), \(e_p(t)=e(t/p)\), it gives
\begin{equation*}
\left|\sum_{a\bmod p,\ a\ne0} e_p(ua+v/a)\right|\le2\sqrt p
\qquad(p\nmid v).
\end{equation*}
For \(u=0\) the sum is just \(-1\). All divisions in \(e_p\)
are in the field. The finite scalar checks are in
{\small\ttfamily bulk\_\allowbreak{}short\_\allowbreak{}fourier.py}.

\subsection*{\texorpdfstring{1. Statement}{1. Statement}}
\pdfbookmark[2]{1. Statement}{bridge_fourier-1}
Here \(x=\log p\), \(Q=\lfloor\sqrt p\,e^d\rfloor\), and
\(n,u\) run over odd positive integers below \(p\). We write
\begin{equation*}
w(n)=\frac{\pi}{2p}\cot\frac{\pi n}{2p},\qquad
W(n)=w(n)-(1/n-n/Q^2)_+,\quad x_n=[(2n)^{-1}]_p/p .
\end{equation*}
In this section assume \(d\ge0,\ Q\ge13000,\ p/Q\ge80\).
We have \(0\le W(n)\le\min(n/Q^2,1/n)\).
Indeed the function \(a(t)=1/t-(\pi/2)\cot(\pi t/2)\) on
\(0<t\le1\) satisfies \(0\le a(t)\le t\), since
\(a(t)/t=\sum_{j\ge1}2/(4j^2-t^2)\) increases to 1.
Thus \(1/n-w(n)=a(n/p)/p\le n/p^2\).
Use the constants
\begin{equation*}
\begin{aligned}
H&=.654+x/2,\qquad T=.251+x/4-d/2,\qquad
C=1.35\sqrt p/Q,\quad S=1.60\sqrt p/Q,\\
J_m&=1.274(.654+\tfrac12\log(m/2)),\qquad D=HC .
\end{aligned}
\end{equation*}
For \(x\ge23,\ d\le7\), take instead the smaller of \(HC\) and
\(C(x/4+.006)+(x+3)/(2Q)\) for \(D\). We have
\(\sum w\le H,\ \sum W\le T\). For the first bound use midpoint
integration after the term 1. For the second, the contribution
through \(Q\) is at most \((Q+1)^2/(4Q^2)\), and midpoint
integration starting at or above \(Q\) bounds the rest by
\(\tfrac12\log(p/Q)\). Use
\(\log(\sqrt p\,e^d/Q)\le1/Q\).

For multiples of four \(4\le m,j<p\), and \(L(t)=\operatorname{sgn}\sin(2\pi t)\),
the error is bounded by
\begin{equation*}
\begin{aligned}
\left|\sum_n W(n)\sum_u w(u)L(ux_n)\right|
&\le 2HT/m+(1-2/m)D\\
&\quad +.786 J_m\{2T/j+(1-2/j)C+J_j S\}.
\end{aligned}\tag{1}
\end{equation*}

\subsection*{\texorpdfstring{2. Two applications of a trigonometric approximation}{2. Two applications of a trigonometric approximation}}
\pdfbookmark[2]{2. Two applications of a trigonometric approximation}{bridge_fourier-2}
We include a proof of the form of Vaaler's inequality needed
here. Write \(\psi(t)=\{t\}-1/2\) off the integers, and zero at
the integers. For \(0<v<1\) put
\begin{equation*}
\Phi(v)=\pi v(1-v)\cot(\pi v)+v,\quad
P_m(t)=-\sum_{h=1}^{m-1}\frac{\Phi(h/m)}{\pi h}\sin(2\pi ht),
\quad F_m(t)=\frac1m\left|\sum_{k=0}^{m-1}e(kt)\right|^2 .
\end{equation*}
Then
\begin{equation*}
|\psi-P_m|\le F_m/(2m).\tag{2}
\end{equation*}
Indeed \(0\le\Phi\le1\) by \(\cot u\le1/u\) on the first half
and \(\Phi(v)+\Phi(1-v)=1\). At the mesh \(t=k/m\) the values
of \(P_m\) agree with \(\psi\). The discrete Fourier coefficient
at \(1\le h<m\) of each list is \(i\cot(\pi h/m)/(2m)\) by the
differentiated geometric series for the mesh values and by
pairing \(h\) and \(m-h\) for \(P_m\). Both means vanish.
The same pairing gives \(P'_m(k/m)=1\) for \(0<k<m\).
The kernel \(F_m\) has double zeros at these interior nodes.
Hence on \([0,1]\) the function
\begin{equation*}
P_m(t)+F_m(t)/(2m)-t+1/2
\end{equation*}
equals 1 at 0, vanishes at 1, and has a zero of order at least
two at every interior node. Its derivative has at least \(2m-2\)
zeros, one at each interior node and one in each of the \(m-1\)
gaps between successive zeros by Rolle's theorem. Its degree is
at most \(m-1\) as a trigonometric polynomial, and its mean is
\(-1\), so this is the maximum counting multiplicities. There are
no further zeros of the function, and all its interior zeros
are double. Thus it is nonnegative. Reflection gives the lower
inequality, proving (2).

Now \(L(t)=2(\psi(t+1/2)-\psi(t))\). Its approximating sine
polynomial has only odd frequencies \(h<m\), with coefficients
\(4\Phi(h/m)/(\pi h)\). To bound their sum by \(J_m\),
pair \(h,m-h\) for \(h<m/2\) and use
\begin{equation*}
\frac{\Phi(h/m)}h+\frac{\Phi(1-h/m)}{m-h}
=\frac{2+\pi(1-2h/m)\cot(\pi h/m)}{m}\le\frac1h .
\end{equation*}
The remaining odd reciprocals are bounded by the midpoint estimate.
An absolute error polynomial is
\((F_m(t)+F_m(t+1/2))/m\). Its constant term is \(2/m\), and
its nonconstant cosine coefficients are nonnegative and sum to
\(1-2/m\), by evaluation at zero.

For every \(v\not\equiv0\bmod p\) we will prove
\begin{equation*}
\begin{aligned}
\left|\sum_n W(n)\cos(2\pi v x_n)\right|&\le C,\qquad
\left|\sum_n W(n)\sin(2\pi v x_n)\right|\le S,\\
\sum_n W(n)\sum_u w(u)\cos(2\pi u v x_n)&\le D .
\end{aligned}\tag{3}
\end{equation*}
Applying the approximation first at \(ux_n\), the error costs
\(2HT/m+(1-2/m)D\). In the sine terms sum over \(u\) first.
The exact sine identity in \hyperref[doc:bridge_common]{the common proof, \S{}1\,\textsuperscript{\scriptsize\S2}}
gives \(\sum_u w(u)\sin(2\pi uhx_n)=(\pi/4)L(hx_n)\).
Apply the approximation with parameter \(j\) to \(L(hx_n)\)
and the two bounds in the first line of (3). All products of
the positive frequencies used are nonzero modulo \(p\). Since
\(\pi/4<.786\), this proves (1).

\subsection*{\texorpdfstring{3. The second cosine bound}{3. The second cosine bound}}
\pdfbookmark[2]{3. The second cosine bound}{bridge_fourier-3}
The choice \(D=HC\) is immediate from the first line of (3).
For the refinement write
\begin{equation*}
F(t)=\sum_{u\ge1,\ u\ {\rm odd}}\frac{\cos(2\pi ut)}u
=\tfrac12\log|\cot(\pi t)|,\qquad
C_p(t)=\sum_{u<p,\ u\ {\rm odd}}w(u)\cos(2\pi ut) .
\end{equation*}
The first formula off the half-integers follows by expanding the
logarithm and passing to the boundary. The coefficient difference
in \(F-C_p\) increases through \(u=p\) to \(1/p\), by the
series for \(a\), then decreases to zero. Integrate its superlevel
intervals and sum each geometric progression to get
\begin{equation*}
|F(t)-C_p(t)|\le 1/(p|\sin(2\pi t)|).
\end{equation*}
The residues \(pvx_n\bmod p\) give one from each opposite pair,
also after doubling. Use \(\sin(\pi y)\ge2y\) on \([0,1/2]\)
and \(W\le1/Q\). The summed discrepancy is at most
\((2Q)^{-1}\sum_{a=1}^{(p-1)/2}1/a\le(x+1)/(2Q)\).

Damp the coefficients of \(F\) by \(e^{-2zu}\) with
\(z=2.7/\sqrt p\), obtaining \(F_z\). Summing the logarithms gives
\begin{equation*}
F(t)-F_z(t)=\tfrac14\log
\frac{1+\sinh^2 z/\sin^2(\pi t)}{1+\sinh^2 z/\cos^2(\pi t)}.
\end{equation*}
Drop the denominator. Factoring \(t^p-1\) at \(t=e^{2z}\) gives
\begin{equation*}
\prod_{a=1}^{(p-1)/2}\left(1+\frac{\sinh^2 z}{\sin^2(\pi a/p)}\right)
=\frac{\sinh(pz)}{p\sinh z}\le e^{pz}.
\end{equation*}
Thus the additional upper error is at most \(pz/(4Q)=C/2\).
The damped coefficient sum is
\(\tfrac12\log\coth z\le x/4-.494\), using \(\coth z\le1+1/z\),
\(\log(2.7)>.99\) and \(x\ge23\). The terms divisible by \(p\)
cost at most \(T/(p(e^{2pz}-1))<1/Q\), since \(T<p\) and
\(e^{2pz}-1>p>Q\). Apply the first cosine bound to every other
term. This gives exactly the second choice for \(D\).

\subsection*{\texorpdfstring{4. Completion of a single inverse sum}{4. Completion of a single inverse sum}}
\pdfbookmark[2]{4. Completion of a single inverse sum}{bridge_fourier-4}
Extend the real weight \(W\) evenly for cosine, oddly for sine,
across zero and with period \(2p\), using zero at \(0,p\).
These continuous, piecewise smooth functions have absolutely
convergent Fourier series, by two integrations by parts.
An original sum in the first line of (3) is the corresponding
real or imaginary part of half the completed sum over odd residues
\(n\bmod 2p\), omitting \(p\). On these residues we have
\(e(kn/(2p))=(-1)^k e_p(kn/2)\). Thus every Fourier coefficient
multiplies a complete sum bounded by \(2\sqrt p\), including
frequencies divisible by \(p\). We need absolute sums of normalized
Fourier coefficients at most \(1.35/Q\) and \(1.60/Q\).

Write \(R=p/Q,\ \Delta=\pi/R\). On the positive line set
\begin{equation*}
f(t)=\min(t,1/t),\qquad f_c(z)+i f_s(z)
=\int_0^\infty f(t)e^{izt}\,dt\quad(z>0).
\end{equation*}
The integrals converge by parts. Extend the original positive
weight by zero above \(p\), and extend \(a(t)\) of \S{}1 by \(1/t\)
above 1. Then
\begin{equation*}
W(t)=Q^{-1}f(t/Q)-p^{-1}a(t/p)\qquad(t>0).
\end{equation*}
For \(k\ge1\) the normalized cosine coefficient is
\((f_c(k\Delta)-d_k)/p\), where
\(d_k=\int_0^\infty a(t)\cos(\pi kt)\,dt\).
We have \(|d_k|\le1/(2k^2)\). Indeed \(a'\) increases separately
on either side of 1, by the positive power series on the left.
Its variation plus \(|a'(0)|\) is \(2a'(1-)+2=\pi^2/2\), so
two integrations by parts give this bound. The odd coefficient
is \(-i f_s(k\Delta)/p\). The correction vanishes because
\begin{equation*}
\int_0^\infty \frac{\sin(\pi kt)}t\,dt
=\frac{\pi}2\int_0^1 \cot(\pi t/2)\sin(\pi kt)\,dt=\frac\pi2 .
\end{equation*}
Use exponential damping for the first integral and the finite
cosine expansion of \(\cot(y/2)\sin(ky)\) for the second.

\subsection*{\texorpdfstring{5. A finite check of the transform norms}{5. A finite check of the transform norms}}
\pdfbookmark[2]{5. A finite check of the transform norms}{bridge_fourier-5}
Write
\begin{equation*}
\begin{aligned}
f_c(z)&=\kappa-\log z+c(z),&
c(z)&=\int_0^1(1/t-t)(1-\cos(zt))\,dt,\\
f_s(z)&=\pi/2+s(z),&
s(z)&=-\int_0^1(1/t-t)\sin(zt)\,dt .
\end{aligned}
\end{equation*}
The constant in the first identity exists by differentiating
\(\int_0^1t\cos(zt)\,dt+\int_z^\infty\cos(v)\,dv/v\).
We have \(|c''|,|s''|\le1/4\). Twice integrating the transforms
by parts gives leading terms \((2\cos z-1)/z^2,\ 2\sin z/z^2\),
respectively. The remaining integrals on \(t\ge1\) have weight
\(2/(z^2t^3)\), so a further integration by parts gives
\begin{equation*}
|f_c(z)|\le 3/z^2+4/z^3,\qquad
|f_s(z)|\le 2/z^2+4/z^3 .\tag{4}
\end{equation*}
For every nonconstant power \(z^k\) in the two regular parts
the term has magnitude \(2z^k/(k!\,k(k+2))\). The two series
alternate within each parity. To evaluate at \(0\le z\le A\)
for \(A=64,256\), truncate through \(4A\). The first omitted
term of either parity is below \(10^{-17}\) by factorial
comparison. Round every retained term outwards at this scale.
At \(z=256\) use (4) and the cosine series to enclose \(\kappa\)
strictly between \(-.08\) and \(-.07\), retaining both computed
endpoints. Machin's identity
\(\pi=16\arctan(1/5)-4\arctan(1/239)\) and 16 terms with
alternating errors give \(3.14159265<\pi<3.14159266\).

Take \(A=64,\ \delta=.01\). The resulting upper integral bounds
for \(\int_0^A|f_c|\) and \(\int_0^A|f_s|\) are denoted by
\(I_c,I_s\). On each mesh interval use the trapezoid on endpoint
magnitudes plus \(\delta^3\sup |f''_{c,s}|/12\), by the linear
interpolation error. For sine use the limit at zero. For cosine
use (on the first cell)
\(\delta(1-\log\delta+.08)+\delta^3/24\), since \(c(0)=c'(0)=0\).
On later cells the extra errors from \(1/z^2\) in \(f_c''\)
sum to at most \(\delta/6\) using \(\sum_{j\ge1}j^{-2}<2\).

For \(1\le k<\lfloor A/\Delta\rfloor\), integrate on the
symmetric interval of length \(\Delta\) about \(k\Delta\).
Multiplying the absolute center value by \(\Delta\) gives at most
the integral of the absolute value plus
\(\Delta^3\sup |f''_{c,s}|/24\), by Taylor expansion and symmetry.
The extra errors of the cosine now sum to at most \(5\Delta/24\)
by \(\sum_{k\ge1}(k-1/2)^{-2}=\pi^2/2<5\). Cover all further
samples by integrating the decreasing bounds (4) from \(Z=A-2\Delta\).

After multiplication by \(Q\), the zero coefficient for cosine
is bounded by \((\log R+1/2)/R\), integrating the model weight
through \(p\). Subtract from \(I_c\) the integral of
\(\kappa-\log z\) on the unused interval \((0,\Delta/2)\).
After the factor \(2/\pi\) for the nonzero frequencies, this
leaves a net cost \((\log(\pi/2)-1/2-\kappa)/R<.032/R\).
The corrections \(d_k\) cost at most \(\pi^2/(6R)<1.647/R\).
Hence the required absolute coefficient sums times \(Q\) are
bounded by
\begin{equation*}
\begin{aligned}
B_c&=\tfrac2\pi(I_c+A\Delta^2/96+5\Delta/24+3/Z+2/Z^2)+1.679/R,\\
B_s&=\tfrac2\pi(I_s+A\Delta^2/96+2/Z+2/Z^2).
\end{aligned}
\end{equation*}
Both bounds are largest at \(R=80\). The checker gives
\(B_c\le1.340920,\ B_s\le1.584459\), which proves (3) and (1).
The trigonometric approximation and the outer estimate also work
for non-power-of-two multiples of four, as needed in the infinite
tail.

\chapterhead{4}{Positivity of the prime sum in the intermediate range}{bridge_positivity}{The intermediate estimate}
\setlength{\parskip}{4.5pt plus 1.2pt minus 1.0pt}
\subsection*{\texorpdfstring{Statement and organization}{Statement and organization}}
\pdfbookmark[2]{Statement and organization}{bridge_positivity-1}
For odd primes let
\begin{equation*}
S(p)=\sum_{1\le h,j<p}(-1)^{j+1+\lfloor hj/p\rfloor},
\qquad G=\frac{\pi^2}{8p}S(p),\qquad x=\log p .
\end{equation*}
All logarithms are natural. We study the interval
\begin{equation*}
37\le x\le186.\tag{1}
\end{equation*}
We prove \(G>.04063480\) on this interval. The adjacent ranges in
the proof of Conjecture~1.1 of \cite{bbmxz}
are covered by the \hyperref[doc:bridge_front]{progression calculation\,\textsuperscript{\scriptsize\S9}}
and the \hyperref[doc:bridge_extension]{extension to larger primes\,\textsuperscript{\scriptsize\S10}}.

The hard case is when the inverse of \(p\) has a particularly adverse
residue at many small moduli at once. We use both the costs of such
choices and their compatibility. There are three parts to the proof.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
This section gives the reduction, the common estimates and the assembly
of the certificate.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
\hyperref[doc:bridge_folded_bounds]{Rows with a large prime factor\,\textsuperscript{\scriptsize\S6}} deals with
the angular excess and the improvement obtained by using two
cofactors together or estimating the dispersion of many cofactors.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
\hyperref[doc:bridge_smooth_bounds]{Smooth rows\,\textsuperscript{\scriptsize\S7}} deals with the other rows.
A choice of the inverse at one prime constrains the inverses at
products of that prime with all the others.

The verification program ({\small\ttfamily bridge\_\allowbreak{}certificate.py})
works in quarter intervals of \(x\). Its arithmetic comparisons cover
\emph{every real point} in those intervals and every possible unit modulo
630. Searching for auxiliary coefficients or prices is separate from
the validity of the inequalities in which they are used.

\subsection*{\texorpdfstring{1. Reduction to signed odd rows}{1. Reduction to signed odd rows}}
\pdfbookmark[2]{1. Reduction to signed odd rows}{bridge_positivity-2}
Let \(Q=\lfloor e^7\sqrt p\rfloor,\ q_0=Q/600\) and
\(w(t)=(1-t^2)_+\). Unless indicated otherwise row indices are odd and
positive. Write
\begin{equation*}
T_a(r)=-\frac{\pi}{2a}\sum_{\substack{0<j<a\\j\ {\rm odd}}}
\cot\frac{\pi rj}{2a},\qquad T_a=T_a(p).
\end{equation*}
Here \(r\) is odd and coprime to \(a\). The \hyperref[doc:bridge_common]{common identities\,\textsuperscript{\scriptsize\S2}}
derive the exact transforms, sign rule, short sum and path bounds.
As in the
\hyperref[doc:bridge_start]{starting calculation, \S{}2\,\textsuperscript{\scriptsize\S8}}, we have
\begin{equation*}
G>.616789x+.296-E_F-\sum_{a\le Q}\frac{w(a/Q)}a T_a.\tag{2}
\end{equation*}
Indeed \(p>14\,000\,000\,000,\ Q>6\,000\,000,\ LQ<p\) with \(L=315\).
In the \hyperref[doc:bridge_fourier]{short Fourier estimate, (1)\,\textsuperscript{\scriptsize\S3}}
take shift 7. On \(N-1\le x\le N\) use the explicit upper bound
\(E_F=(N-1)\,e_F\), where \(e_F\) is the first component returned
by {\small\ttfamily tail\_\allowbreak{}cost(N-1,N,7)} in the
Fourier routine ({\small\ttfamily bulk\_\allowbreak{}short\_\allowbreak{}fourier.py}). It uses
the upper endpoint in the increasing factors and the lower endpoint
in the lower bounds for the denominators. The kernel \(J\) and the
reciprocity formula are those of
\hyperref[doc:bridge_common]{the common identities, \S{}\S{}3 and 5\,\textsuperscript{\scriptsize\S2}}.
The positive initial edges through 4095 alone contribute at least
\begin{equation*}
\frac12\sum_{\substack{a\le4095\\a\ {\rm odd}}}
(a^{-2}-6\,000\,000^{-2})
(x-\log a+.818(1-a/14\,000\,000\,000)).
\end{equation*}
The initial-edge check ({\small\ttfamily bridge\_\allowbreak{}excess.py})
bounds its two coefficients separately.

On the odd Euclidean path for \(T_a\) the contribution of the edge
\(k>h\) is \(-\sigma J(k/h)/(2h)\), with the accumulated sign
\(\sigma\) of the signed reductions. A reduction takes the least
absolute residue modulo twice the current divisor, changing sign if it
is negative. For \(K=524289\), write \(V^{(c)}_a\) for the same row
keeping only \(h<K\) and replacing \(J\) by \(\min(J,c+.82)\). Write
\(V_a=V^{(11)}_a\). We use
\begin{equation*}
\begin{aligned}
|T_a|&\le(\log a+.82)/2,\qquad
|V^{(c)}_a|\le(c+.83)/2\quad(c=11,20),\\
T_a&\le V^{(c)}_a+\tfrac12 R_c(a)+(\log a+1.47)/(2K),\\
R_c(a)&=\sum_{\substack{(k,h)\ {\rm on\ the\ path}\\\sigma=-1,\ h<K}}
h^{-1}(\log(k/h)-c)_+ .
\end{aligned}\tag{3}
\end{equation*}
See \hyperref[doc:bridge_common]{the common identities, \S{}\S{}3--4\,\textsuperscript{\scriptsize\S2}}. The same telescoping
argument applies for \(c=20\). For \(1<z\le100c+83\), bound
\(z\log z/(z-1)+.82(1+1/z)\) by its upper bound
\((100c+83)\log(100c+83)/(100c+82)+1.64<c+.83\), and above that
point use the cap.

Use (3) \textbf{before} changing the weight of an individual row. For
\(D=\lceil N/2+7\rceil\) the cost of the last term is at most
\begin{equation*}
E_K=\frac{(D+1.47)(.64+D/2)}{2K}.
\end{equation*}
This covers all rows at once. The odd harmonic bound follows by
midpoint integration after the initial odd terms. We need \(R_{11}\)
only where the row has a prime factor exceeding 53. If
\(e^{10}<P^+(a)\le e^{16}\) the total cost with weights \(1/(2a)\)
is at most
\begin{equation*}
.000357N+.0058 .
\end{equation*}
This and the three terms used for \(P^+(a)>e^{16}\) are proved
in \hyperref[doc:bridge_common]{the common estimates, \S{}7\,\textsuperscript{\scriptsize\S2}}, using \(X=N\)
there. The excess checker ({\small\ttfamily bridge\_\allowbreak{}excess.py})
evaluates their sum.
The cost for \(53<P^+(a)\le e^{10}\) is handled in the smooth argument.

\subsection*{\texorpdfstring{2. Simultaneous radial subtraction}{2. Simultaneous radial subtraction}}
\pdfbookmark[2]{2. Simultaneous radial subtraction}{bridge_positivity-3}
Write every odd integer uniquely as \(bv\), \(v\mid L\), with \(b\)
a product of generators
\begin{equation*}
25,\ 27,\ 49,\quad\text{and the primes }\ge11.
\end{equation*}
We call these \(b\) admissible. This follows by reducing the
valuations of \(3,5,7\) modulo \(3,2,2\), respectively. Define
\begin{equation*}
W=\sum_{v\mid L}1/v=624/315,\qquad
\theta_a=\frac{[p^{-1}]_{2a}}{2a},\quad
\theta_{bv}=\frac Lv\theta_{bL}\pmod1,\qquad
Z_b=\frac1W\sum_{v\mid L}\frac{V_{bv}}v .
\end{equation*}
Here and below brackets denote the least nonnegative representative.
Smooth means all prime factors are \(\le e^{10}\). We can use
\(\theta_a\) at all smooth indices, even beyond \(Q\), since \(p>e^{10}\).

Take the knots
\begin{equation*}
(s_0,\ldots,s_{11})=(5,9,15,25,45,80,150,275,450,800,1500,3000)/5 .
\end{equation*}
The coefficient file ({\small\ttfamily bridge\_\allowbreak{}profiles.json}) gives
eleven polynomials \(P_i\) in units \(2^{-27}\), with basis \(1\),
\(-\sin(2\pi h\theta)\) for odd \(h>0\) and \(\cos(2\pi h\theta)\) for
even \(h>0\), through degree 1024. Define \(A(y,\theta)\) by
interpolation affine in \(y^2\) of the values
\begin{equation*}
A(0,\theta)=A(600,\theta)=0,\qquad
A(s_i,\theta)=w(s_i/600)P_i(\theta)\quad(0\le i<11).
\end{equation*}
Take \(A=0\) beyond 600. By (1) of the
\hyperref[doc:bridge_completion]{radial completion\,\textsuperscript{\scriptsize\S5}},
\(A\) is \((w(y/600)-w(y))\) times a convex combination of the
\(P_i\). Its total charge is
\begin{equation*}
\sum_{a\le Q}\frac{A(a/q_0,\theta_a)}a\le 3.52277483 .\tag{4}
\end{equation*}
For clarity, this uses \S{}\S{}1--3 of that estimate with \(R=600,d=7\),
including the transformation to the polynomials \(P_i^*\) there.
We are estimating the polynomial sum on \textbf{all} odd rows, so there is no
omission term or pointwise majorization hypothesis. Use the integral
mean with the total variation error, the joint Kloosterman estimate
with the \hyperref[doc:bridge_completion]{transform correction in \S{}4\,\textsuperscript{\scriptsize\S5}}
and \(10^{-7}\) for reciprocity. The coefficient norms, period lower
bound, support and rounding checks are made by {\small\ttfamily price} in the
radial checker ({\small\ttfamily bridge\_\allowbreak{}radial.py}). In particular
the polynomial coefficient norms are below 20 and the period lower
bound exceeds twice the support radius. The period computation in those
notes uses 2520 independently of our \(L=315\).

\subsection*{\texorpdfstring{3. A piecewise affine bound on the residual}{3. A piecewise affine bound on the residual}}
\pdfbookmark[2]{3. A piecewise affine bound on the residual}{bridge_positivity-4}
For each \(b\) set \(t=b/q_0\) and define
\begin{equation*}
R_b(t)=\frac1W\sum_{v\mid L}
\frac{w(tv/600)V_{bv}-A(tv,\theta_{bv})}{v}.
\end{equation*}
Thus \(R_b(0)=Z_b\) and \(R_b(t)=0\) for \(t\ge600\). We also use
\(\widetilde R_b\) for the corresponding expression with any row
choices allowed by \S{}1. We take \(V\) on nonsmooth rows and on smooth
rows with a prime factor exceeding 53. On purely small rows we may
use \(T\), or \(V^{(20)}\) if \(\log(bL)<20\), when \(R_{20}=0\).
The function of \(t\) for fixed angles and row values is affine in
\(t^2\) between the ordered knots
\begin{equation*}
t_j\in\{0\}\cup\{s_i/v:0\le i\le11,\ v\mid L\}.
\end{equation*}
There are 109 distinct knots, numbered from 0. Put \(u=\log(b/\sqrt p)\).
The position in \(u\) of each positive knot is in
\begin{equation*}
[\,7+\log(t_j/600)-10^{-7},\ 7+\log(t_j/600)\,].\tag{5}
\end{equation*}
This covers the floor in \(Q\).

For each candidate \(C\) the program takes a function \(B(t)\) on these
same knots, affine in \(t^2\), with
\(B(0)=C,\ B(600)=0\) and zero thereafter. We have
\(-1<B(t)<4\). The ordinary choices of \(C\) are
\(1.95,2,\ldots,2.30\), rounded \textbf{up} to multiples of \(2^{-16}\).
Only the verified bounds after choosing \(B\) matter. In particular
the rule {\small\ttfamily calibrate} in the profile checker ({\small\ttfamily bridge\_\allowbreak{}fold.py})
can be regarded as a way to specify rational numbers.

Here are details of the pointwise checks used throughout.

\noindent\makebox[1.65em][l]{\textsf{\textbf{1.}}}%
For \(a\ge H=3001\) the angular checker ({\small\ttfamily bridge\_\allowbreak{}rows.py})
gives an upper bound for \(V_a\) on each open cell of mesh \(2^{-23}\)
in \(\theta_a\). It uses the crossing \(h<H\le k\) of the decreasing
path. The congruences, arcs and integer bounds for \(k\) are those in
\hyperref[doc:bridge_common]{the common estimates, \S{}4\,\textsuperscript{\scriptsize\S2}} and
\hyperref[doc:bridge_arithmetic]{the arithmetic checks, \S{}1\,\textsuperscript{\scriptsize\S13}}.
Concretely, use \(k=k_0+2mh\), \(H\le k_0<H+2h\), \(m\ge0\), and
the two lifts \(j\bmod 2h\) of \(jk_0\equiv-\delta\bmod h\) for
each \(\delta=\pm1\). On the arc
\(0<\delta(2h\theta_a-j)<1/(k_0-h)\) the sign is
\(\sigma=(-1)^j\delta\), and \(|k-1/|2h\theta_a-j||<h\).
The part below the crossing is exactly \(T_h(\sigma k_0)\), since
\(\log H<11\). On the edge use monotonicity of the capped \(J\),
using the cap itself as upper bound if the nearer endpoint does
not bound \(k\) above. The part above the crossing is at most
\((c+.83)/(2k_{\min})\) by telescoping, zero if \(k_{\min}\ge K\).
We may take the maximum of the bounds at \(\theta\) and
\(1/2-\theta\) modulo one and intersect with the absolute cap.
We bound \(-V\) by using \(1-\theta\) since changing \(p\) to
\(-p\) reverses the signs. The same procedure works with \(c=20\)
and with the smaller cutoffs 59 and 1201 used below. Dyadic cell
boundaries cannot occur at a true angle with odd \(a>1\).

\noindent\makebox[1.65em][l]{\textsf{\textbf{2.}}}%
Write \(\theta_{bL}=(k+y)/(2L)\), \(0<y<1/2\), after reflecting
the angle about \(1/4\) if necessary and reducing modulo one.
Here \(k\bmod 2L\) is integral and \(b>1\). All dilations \(L/v\)
are odd so the reflections are compatible. The polynomials are
invariant under this reflection. For each of the 630 values of \(k\)
and each interval of the grid {\small\ttfamily phase\_\allowbreak{}grid} in \(y\), use the maxima
of the row bounds at \((k+y)/(2v)\). For \(P_i\) take the \textbf{minimum}
of a lower linear interpolant over the corresponding interval,
using the integer Fourier transform of
\hyperref[doc:bridge_arithmetic]{the arithmetic checks, \S{}2\,\textsuperscript{\scriptsize\S13}}
with \(2^{18}\) nodes. The interpolation loss in coefficient units
is at most \(5\sum h^2|c_h|/2^{36}\), by the second derivative bound,
with \(c_h\) in the same integer units. In particular \(P_i\ge-8\).

\noindent\makebox[1.65em][l]{\textsf{\textbf{3.}}}%
At each radial knot use these bounds in the affine expression for
\(R_b\). For \(R_b-Z_b\) the coefficient of \(V_{bv}\) changes to
\(w(tv/600)-1\), so use the bound for \(-V\). For
\(R_b-\max(Z_b,13/8)\) use the minimum of the bounds for
\(R_b-Z_b\) and \(R_b-13/8\). The latter two differences with
\(Z_b\) or \(\max(Z_b,13/8)\) fixed are themselves affine in
\(t^2\), so bounds at both ends interpolate. For each \(v\) at most
three weights are rounded to the nearest multiple of \(2^{-26}\).
The absolute values they multiply are at most 8, hence an extra
\(2^{-16}\) covers rounding for all 12 divisors together. The
resulting tables are rounded up to that same mesh. Store the upper
bounds for \(R_b\) by parity of \(k\) and \(g=(k,L)\), and those
for the differences also maximized over \(k,y\).

Two useful consequences for \(b\ge H\) are
\begin{equation*}
\begin{aligned}
R_b(t)-B(t)&\le13,\\
C-B(t)+R_b(t)-Z_b&\le \gamma(u):=
4\cdot2^{-16}+3e^{3u/2}\qquad (u\le-1).
\end{aligned}\tag{6}
\end{equation*}
For the second, {\small\ttfamily gamma\_\allowbreak{}check} in the
real-variable checker ({\small\ttfamily bridge\_\allowbreak{}bounds.py}) uses
the lower endpoints in (5) at all knots through the first one past
the cutoff. Interpolate using concavity of \((t^2)^{3/4}\). These tests
also apply to the larger choices of \(C\) used in the dispersion bound.

\subsection*{\texorpdfstring{4. Isolating the harmonic term}{4. Isolating the harmonic term}}
\pdfbookmark[2]{4. Isolating the harmonic term}{bridge_positivity-5}
Write \(P_{10}=W\sum_{b\ {\rm smooth}}1/b\), always summing over
admissible \(b\). By the odd Euler product
\(8.91040614\le P_{10}\le8.91040616\). We have the identity
\begin{equation*}
\begin{aligned}
W\sum_b\frac{\widetilde R_b(t)}b
=&\underbrace{W\sum_b\frac{B(t)}b-C P_{10}}_{\mathcal B}\\
&+W\sum_{b\ {\rm nonsmooth}}\frac{R_b(t)-B(t)}b
+W\sum_{b\ {\rm smooth}}\frac{C-B(t)+\widetilde R_b(t)}b .
\end{aligned}\tag{7}
\end{equation*}
Terms with zero radial support do not need an angle, and the final
sum is extended over \textbf{all} smooth indices. In particular a smooth
index above \(Q\) contributes \(C\) inside the last numerator.

For \(z>0\) the admissible harmonic mass satisfies
\begin{equation*}
\left| W\sum_{b\le z}\frac1b-\tfrac12\log z-\kappa\right|
\le 180 z^{-4/5},\quad
\kappa=\frac{\gamma_{\rm E}+\log2}{2}
+\sum_{v\mid L}\frac{\log v}{2vW}<1.1024 .\tag{8}
\end{equation*}
To see this first use the odd harmonic sum with constant
\((\gamma_{\rm E}+\log2)/2\) and error \(2z^{-4/5}\). If \(m\) is the
last odd term, the error at \(m+1\) is at most \(1/(2(m+1))\), by
comparing the midpoint and trapezoid estimates on subsequent intervals
of length two and telescoping. Moving the endpoint costs at most
\(1/(2m)\). These suffice also for \(m=1\), and \(0<z<1\) follows
directly. Convolve with the coefficients of
\begin{equation*}
\prod_{(r,e)=(3,3),(5,2),(7,2)}
(1-r^{-s})/(1-r^{-es}).
\end{equation*}
Its value at 1 is \(1/W\), with logarithmic derivative
\(\sum_{v\mid L}(\log v)/(vW)\). Its absolute series at \(1/5\)
times \(2W\) is below 180 by {\small\ttfamily harmonic\_\allowbreak{}check}, which also bounds the
constant using the odd sum through 4095 and the midpoint inequality.

Integrate (8) against \(-dB\). On a segment from \(t_{j-1}\) to
\(t_j\) let \(\Delta_j=B(t_{j-1})-B(t_j)\). The mean of \(u\)
on this segment for uniform squared radius is
\begin{equation*}
\bar u_j=u_j-\tfrac12+\frac{\log(t_j/t_{j-1})}{(t_j/t_{j-1})^2-1},
\end{equation*}
with zero last term on the first segment. Thus
\begin{equation*}
\mathcal B\le Cx/4+C(1.1024-8.91040614)
+\tfrac12\sum_j\Delta_j\bar u_j+E_B .\tag{9}
\end{equation*}
For \(E_B\) take 180 times the sum of \(|\Delta_j|\) times the
lower \textbf{physical} radius of the segment to power \(-4/5\), using
\(x=37\) and (5). For the first segment use the right radius instead
and multiply by \(5/3\), the integral of \(y^{-2/5}\) on \([0,1]\).
The signs of the differences are allowed to vary. The routine
{\small\ttfamily harmonic} returns an upper bound for (9) with \(Cx/4\) removed.

\subsection*{\texorpdfstring{5. Assembly on closed intervals}{5. Assembly on closed intervals}}
\pdfbookmark[2]{5. Assembly on closed intervals}{bridge_positivity-6}
For each integer \(149\le i\le744\), put
\begin{equation*}
x_0=(i-1)/4,\qquad X=i/4,\qquad N=\lceil X\rceil .
\end{equation*}
These 596 closed intervals cover (1), including the two endpoints.
All comparisons in the final sums use units \(10^{-8}\), with gains
rounded down and costs up. The relevant routines are
{\small\ttfamily calculate} ({\small\ttfamily bridge\_\allowbreak{}allowance.py}),
{\small\ttfamily Check} ({\small\ttfamily bridge\_\allowbreak{}certificate.py}) and the two
accompanying calculations linked above.

For clarity split the cost in \S{}1 into \(E_F,E_K\), the two
nonsmooth excess bounds denoted together by \(E_>\), and the
medium-prime excess \(E_m\) estimated by
\hyperref[doc:bridge_smooth_bounds]{(2) of the smooth argument\,\textsuperscript{\scriptsize\S7}}.
For a given ordinary choice of \(C,B\), let
\begin{equation*}
\begin{array}{ll}
H_B &\text{be the upper bound in (9) with }Cx/4\text{ removed},\\
E_A &\text{be the charge in (4)},\\
E_d &\text{be the direct change of weights in the smooth argument},\\
E_\partial &\text{be its nonnegative smooth boundary cost},\\
E_p &\text{be the change of weights on the remaining pure rows}.
\end{array}
\end{equation*}
Use for \(E_d\) the largest direct charge over the ordinary
choices of \(C\). In \(E_p\) one may use \(\lfloor x_0\rfloor\) as
lower endpoint. These three changes of weights are specified in
\hyperref[doc:bridge_smooth_bounds]{the smooth argument, \S{}2\,\textsuperscript{\scriptsize\S7}}.
Write \(N_B\) for the upper bound in
\hyperref[doc:bridge_folded_bounds]{the nonsmooth argument\,\textsuperscript{\scriptsize\S6}}, including the
repeated-prime error, auxiliary labels, pairings and dispersion.
The repeated-prime error .0032 is grouped with \(E_F+E_K+E_>\)
in the program. No other charge includes it.

After (2), (3), (4) and (7), the quantity available to cover the
remaining smooth terms is at least
\begin{equation*}
\begin{aligned}
\mathcal A_i=\max_{C,B}\Big\{&
(.616789-C/4)x_0+.296-E_F-E_K-E_>-E_A\\
&\hspace{12mm}-H_B-N_B-E_d-E_\partial\Big\} -E_p-E_m .
\end{aligned}\tag{10}
\end{equation*}
Indeed \(.616789-C/4>0\) for all the ordinary choices. The rest of
the smooth bound is independent of \(C,B\). The first array called
{\small\ttfamily budget} is the maximum in braces, and {\small\ttfamily available} in {\small\ttfamily Check} is
(10) rounded outwards. For the nonsmooth estimates the upper
endpoint \(X\) goes into the label heights and cofactor tables and
\(x_0\) into the early-band tests. A larger integer upper bound
\(N\) goes into \(E_F,E_K,E_>,E_m\). This permits \(x\) to vary
continuously throughout the interval.

Let \(u=[p^{-1}]_{630}\). For each tested upper endpoint \(Y\ge X\)
in the list {\small\ttfamily XS} of
the continuation table ({\small\ttfamily bridge\_\allowbreak{}continuation.py}),
take the following two bounds.

\noindent\makebox[1.65em][l]{\textsf{\textbf{1.}}}%
\(U_Y\) contains the pure log bound and remaining continuations
from (9) and the preceding bullet of \S{}4 of the smooth argument,
including the factor \(W\). This is {\small\ttfamily term[Y]} in the program.

\noindent\makebox[1.65em][l]{\textsf{\textbf{2.}}}%
\(V_{u,Y}\) covers (8) of that argument with the same factor
\(W\). It may use the first estimate in \S{}4 or the joint estimate
(14), with or without (17). For the joint estimate set
\(s_{u,Y}=W\sum_m\lambda_m\), otherwise take \(s_{u,Y}=0\).

All bounds are valid at upper endpoint \(X\), with the improvement
\(s_{u,Y}(Y-X)\) proved at the end of the smooth argument. By the
strict inequality (2), we have
\begin{equation*}
\boxed{\quad G>\mathcal A_i-U_Y-V_{u,Y}+s_{u,Y}(Y-X)
\quad (x_0\le x\le X\le Y).\quad}\tag{11}
\end{equation*}
For each \((u,i)\) the checker takes the largest verified lower
bound in (11). The arithmetic assertion is that the smallest of
these \(144\cdot596=85\,824\) entries is strictly positive.
It does not suffice to test a single endpoint in each interval or
a subset of the roots.

\subsection*{\texorpdfstring{6. Reproduction}{6. Reproduction}}
\pdfbookmark[2]{6. Reproduction}{bridge_positivity-7}
Run from \texttt{numerical/} in 64-bit Python with NumPy, Numba and SymPy
and with assertions enabled. Use a single machine with sufficient
memory for the angular tables. The bridge calculation uses the CPU.
The following commands are for PowerShell.

\begingroup\footnotesize\begin{verbatim}
$env:OPENBLAS_NUM_THREADS = "2"
python -B experiments/codex/bridge_rows.py
python -B -u experiments/codex/bridge_certificate.py --threads 13 `
    --plan experiments/codex/bridge_plan.json
\end{verbatim}\endgroup

The first command is a separate consistency test on direct signed
rows. The second regenerates the proof bounds. The index, polynomial
and paired-profile files in the calculation are finite choices of
parameters. In particular the plan ({\small\ttfamily bridge\_\allowbreak{}plan.json})
specifies residues, grouping thresholds, endpoints and iteration
counts, with optional parameters for (17). It contains no certified
margin, angular tables or accepted prices. Even with this file the
verifier computes the initial bound for every unit, checks the
integer inequalities for every additional bound, and requires full
coverage at the end. Calling the checker without {\small\ttfamily --plan} allows
it to choose the order of the extra tests. The option {\small\ttfamily --roots}
is only for partial diagnostics.

\subsubsection*{\texorpdfstring{Arithmetic conventions}{Arithmetic conventions}}
All inequality checks use integers or rational numbers. The search
for auxiliary prices and the selection of trial parameters can use
floating point. In particular the multiplier arrays from the search
are rounded to integers, checked for shape, sign where required and
range, and the objective is recomputed. A different sequence of trial
parameters can change the verified output. Positive entries of the
recomputed array are required in every run.

The powers and logarithms are enclosed by Taylor series or the
directed log tables described in \S\ref{doc:bridge_arithmetic}. For example
{\small\ttfamily exp\_\allowbreak{}lower} sums through degree 54. Where a small upper error is
added, the tail for \(0\le s<56\) is at most
\(s^{55}/(55!(1-s/56))\). In particular the errors are below
\(10^{-22}\) for \(0\le s\le1\) and below \(10^{-8}\) through 10.
When the exponential is only used as a lower bound all omitted
terms are positive. The upper and lower evaluations of the
Euclidean correction \(J(z)-\log z\) use the monotonicity and
directed tables of \hyperref[doc:bridge_common]{the common estimates, \S{}5\,\textsuperscript{\scriptsize\S2}}.

\subsubsection*{\texorpdfstring{Result}{Result}}
In the run with array bounds checking, the output of the final
comparison was

\begingroup\footnotesize\begin{verbatim}
Overall minimum 4063480 units 100000000 at 107 161
Complete coverage 144 596
\end{verbatim}\endgroup

These indices denote \(p^{-1}\equiv107\bmod630\) and
\(40\le x\le40.25\). All 144 root tests had zero nonpositive
entries. The smallest entry in (11) gives the claimed strict
lower bound on \(G\). The calculation bounds a function of
possible residues and intervals. It does not assert that a prime
attains that lower bound.

\subsubsection*{\texorpdfstring{Worked interval}{Worked interval}}
Here is the arithmetic of (11) in the case just identified.
Take \(u=107,\ i=161,\ x_0=40,\ X=40.25,\ N=41\).
The single-interval calculation ({\small\ttfamily prime\_\allowbreak{}positivity\_\allowbreak{}example.py})
regenerates this bound without searching over the whole schedule.
It uses \(Y=56\), grouping threshold 170 and 15 iterations for
the joint estimate (14) of the smooth argument. No deduction
for pairs of medium primes is needed in this example.
The maximizing ordinary coefficient is \(C=68813/32768\).
Both columns of signed amounts below add to \(\mathcal A_i\)
in (10) when taken together. The repetition error is included
in the second entry on the left.

\begin{center}
\small\setlength{\tabcolsep}{8pt}\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}lrlr@{}}\toprule
\textsf{\bfseries Contribution} & \textsf{\bfseries Amount} & \textsf{\bfseries Contribution} & \textsf{\bfseries Amount}\\ \midrule
Initial term less \(Cx_0/4\) & \(+3.96749896\) & Dispersion & \(0\)\\
Fourier, clipping, repetitions & \(-.11135112\) & Paired cofactors & \(+.14727598\)\\
Radial polynomials & \(-3.52277483\) & Smooth boundary & \(-.41905069\)\\
Harmonic constant & \(+17.28761684\) & Auxiliary labels & \(-.06951036\)\\
Ordinary profiles & \(-.69551367\) & Pure weight change & \(-.01361935\)\\
Direct weight change & \(-.00472057\) & Medium excess & \(-.23168607\)\\
\bottomrule\end{tabular}\end{center}

The verified multipliers give \(s_{u,Y}=9733789/880803840\).
Thus the last term of (11), rounded down, is .17405371.
Here are the four contributions in order, in units of \(G\).
\begin{equation*}
G>16.33416512-2.09874964-14.36883439+.17405371
=.04063480 .
\end{equation*}
The two subtractions are the remaining continuations and pure
products, then the joint bound for the lifts. All terms cover
the whole interval. To reproduce this particular calculation run

\begingroup\footnotesize\begin{verbatim}
$env:OPENBLAS_NUM_THREADS = "2"
python -B -u experiments/codex/prime_positivity_example.py --threads 5
\end{verbatim}\endgroup

\chapterhead{5}{Completing the radial polynomials together}{bridge_completion}{Joint completion of the radial polynomials}
\setlength{\parskip}{4.5pt plus 1.2pt minus 1.0pt}
This section proves the estimate for the total polynomial cost
in \hyperref[doc:bridge_positivity]{the intermediate proof, (4)\,\textsuperscript{\scriptsize\S4}} and its
\hyperref[doc:bridge_front]{smaller-endpoint version\,\textsuperscript{\scriptsize\S9}}. We estimate a single
sum over all odd \(a\le Q\). Keeping the harmonics together before
applying the complete Kloosterman bound makes a difference at the
scale of the final comparisons.

\subsection*{\texorpdfstring{1. Radial weights and the zero angular coefficient}{1. Radial weights and the zero angular coefficient}}
\pdfbookmark[2]{1. Radial weights and the zero angular coefficient}{bridge_completion-1}
Write \(q=Q/600\), \(y=a/q\), and take the knots \(s_i\) and
polynomials \(P_i\) of the intermediate proof. Thus \(s_0=1\)
and \(s_k=600\), with \(k=11\). On the positive axis put
\begin{equation*}
U_s(y)=\min(y/s^2,1/y),\quad G_i=U_{s_i}-U_{s_{i+1}},\quad
t_i=s_i^{-2},\qquad U_s(0)=0 .
\end{equation*}
Define \(P_{k-1}^*=P_{k-1}\) and for \(i<k-1\) set
\begin{equation*}
P_i^*=P_i+\frac{t_{i+1}-t_k}{t_i-t_{i+1}}(P_i-P_{i+1}).
\end{equation*}
Then the interpolation used for \(A\) satisfies
\begin{equation*}
\frac{A(y,\theta)}a=\frac1q
\sum_{i<k}G_i(y)P_i^*(\theta).\tag{1}
\end{equation*}
Indeed multiply by \(a\). Each \(yG_i(y)\) is affine in
\(y^2\) on each segment and
\(\sum_{j\ge i}(t_j-t_{j+1})P_j^*=(t_i-t_k)P_i\) at each knot.
This proves (1), including zero values at the two ends of the
support. Since \(y\sum G_i(y)=w(y/600)-w(y)\), the quotient
of \(A\) by this difference, wherever positive in the denominator,
is a convex combination of the original adjacent \(P_i\)'s.
This last assertion follows by taking the ratio of the two linear
interpolants, with the single adjacent value on the first and last
segments.

Each \(G_i\) is nonnegative, bounded by 1, first increasing and
then decreasing. Comparing the odd sum against the integral on
intervals of radius one gives
\begin{equation*}
\left|\sum_a G_i(a/q)/q-\tfrac12\log(s_{i+1}/s_i)\right|
\le 2/q .
\end{equation*}
Indeed the total variation bounds the discrepancy and the
integral of \(G_i\) is the displayed log ratio. The same applies
to \(\sum_iG_i\). Apply this to the constant coefficient of each
\(P_i^*\), retaining its sign. The price routine ({\small\ttfamily bridge\_\allowbreak{}radial.py})
uses an integer lower bound for \(q\).

Reciprocity of inverses gives
\(\theta_a\equiv-x_a+1/(2pa)\bmod1\), with \(x_a=[(2a)^{-1}]_p/p\).
Replace \(\theta_a\) by \(-x_a\). The coefficient check gives
angular degree at most 1024 and sum of absolute nonconstant
coefficients below 25 on each original \(P_i\). Use (1), its convex
combination property and \(\tfrac12\log600+2/q<4\). The change in
the entire sum is therefore at most \(4\pi\cdot1024\cdot25/p\).

\subsection*{\texorpdfstring{2. A common frequency for several harmonics}{2. A common frequency for several harmonics}}
\pdfbookmark[2]{2. A common frequency for several harmonics}{bridge_completion-2}
Let \(H_h(y)=\sum_i c^*_{ih}G_i(y)\), using the coefficients
of \(P_i^*(-x)\) on \(\cos(2\pi h x)\) for even \(h>0\) and
\(\sin(2\pi h x)\) for odd \(h>0\). Fix the grouping integer
\(L_*\) of the calculation, usually 2520. Group the nonzero
frequencies by \(h=rd,\ d=(h,L_*)\). For each fixed \(r\),
put \(N=2\operatorname{lcm}\{d\}\), so \(N\mid2L_*\). For
\(g\mid N\) define, using just these \(d\)'s,
\begin{equation*}
\begin{aligned}
F_g(y)&=\sum_{d\mid g,\ rd\ {\rm even}}(-1)^{g/d}dH_{rd}(dy),\\
Z_g(y)&=\sum_{d\mid g,\ rd\ {\rm odd}}(-1)^{g/d}dH_{rd}(dy).
\end{aligned}
\end{equation*}
Both functions are supported on \([0,600]\) and vanish at zero.
Denote by \(A_\nu,B_\nu\) their cosine and sine transforms,
respectively, at \(x=\pi q\nu/p,\ g=(\nu,N)\). Thus for instance
\(A_\nu=\int_0^\infty F_g(y)\cos(xy)\,dy\).

The completed contribution of this group is
\begin{equation*}
-\frac{A_0}{2p}
+\frac1{2p}\sum_{\nu>0}\left[
(A_\nu-B_\nu)\mathcal K_p(r\nu/4)
+(A_\nu+B_\nu)\mathcal K_p(-r\nu/4)\right],\tag{2}
\end{equation*}
where \(\mathcal K_p(v)=\sum_{a\bmod p,\ a\ne0}e_p(a+v/a)\).
To see this, reflect the radial coefficients evenly for cosine,
oddly for sine, exactly as in \hyperref[doc:bridge_fourier]{the short sum, \S{}4\,\textsuperscript{\scriptsize\S3}}.
At an integer frequency \(\mu\) the normalized Fourier coefficient
for the radial weight \(H_h(a/q)/q\) is its cosine transform
divided by \(p\), or \(-i\) times its sine transform divided by
\(p\), at \(\pi q\mu/p\). The odd classes supply \((-1)^\mu\).
Expanding the angular cosine and sine gives the complete sums at
\(\pm h\mu/4\). For \(\mu\equiv0\bmod p\) each equals \(-1\)
since \(0<h<p\), consistent with the formula. Pair the opposite
frequencies and set \(\nu=d\mu\). For \(d\mid\nu\) the parity of
\(\mu\) agrees with that of \(g/d\), since \(2d\mid N\).
Rescaling the transforms now gives precisely (2).

By the complete bound and
\(|A+B|+|A-B|=2\max(|A|,|B|)\), the absolute value of (2) is at most
\begin{equation*}
p^{-1/2}\sum_{\nu\in\mathbb Z}
\max(|A_\nu|,|B_\nu|).
\end{equation*}
Work in one residue class modulo \(N\). The transform arguments
form a progression of spacing \(2\pi/T,\ T=2p/(Nq)\).
There is a common checked lower bound
\begin{equation*}
T_*=\left\lfloor
\frac{600\,\underline{\sqrt p}}{L_*\,\overline{e^7}}\right\rfloor
>1200.
\end{equation*}
Use the even and odd extensions on \([-T/2,T/2]\), with the
translated Fourier basis belonging to this progression.
Parseval on the functions and their derivatives gives
\begin{equation*}
\sum(A_\nu^2+B_\nu^2)=TI/2,\qquad
\sum x^2(A_\nu^2+B_\nu^2)=TJ/2,
\end{equation*}
where \(I=\int_0^\infty(F_g^2+Z_g^2)\),
\(J=\int_0^\infty((F'_g)^2+(Z'_g)^2)\).
There are no endpoint terms by the support bound. These formulas
apply to the continuous piecewise smooth functions used here.

\subsection*{\texorpdfstring{3. An inequality with a computable remainder}{3. An inequality with a computable remainder}}
\pdfbookmark[2]{3. An inequality with a computable remainder}{bridge_completion-3}
Skip \(I=J=0\). Otherwise put
\begin{equation*}
\lambda=\sqrt{I/J},\quad K=\sqrt{2\lambda I},\quad
H(x)=K/(1+\lambda^2 x^2).
\end{equation*}
At each transform argument we have the exact identity
\begin{equation*}
\max(|A|,|B|)=\frac{A^2+B^2}{2H}+\frac H2-S(x),\qquad
S(x)=\sum_{\pm}\frac{(|A\pm B|-H)^2}{4H}.\tag{3}
\end{equation*}
Sum on the progression and multiply by \(2/T\). The positive
terms are bounded by \((4IJ)^{1/4}(1+\lambda/T_*)\).
Indeed use Parseval and
\(\sum H\le K(1+T/(2\lambda))\), by the integral and maximum
of the unimodal function. The price is now averaged over the
\(N\) classes, multiplied by \(\sqrt p/q\) and summed over \(r\),
since \(2\sqrt p/(TqN)=1/\sqrt p\).

Here are details on the Gram calculation ({\small\ttfamily bulk\_\allowbreak{}radial\_\allowbreak{}band.py}).
The identity \(dU_s(dy)=U_{s/d}(y)\) expresses each function as
a sum of \(v_i U_{a_i/(5L_*)}/C\) with integer \(v_i,C\) and
\(a_i=5s_jL_*/d\) sorted increasingly. In the Gram calculation
the knot coefficients are successive differences with zeros
appended at both ends. The remainder calculation uses all these
differences with the opposite sign. This preserves both norms
and \(S\) in (3), since it negates the two transforms together.
For \(s\le t\),
direct integration gives
\begin{equation*}
\int U_sU_t=2/t-2s/(3t^2),\qquad
\int U_s'U_t'=4/(3t^3).
\end{equation*}
Let \(M=\operatorname{lcm}_j(5s_j)\), \(b_i=Md/(5s_j)\),
\(P=\sum_{h<i}v_h,\ Z=\sum_{h<i}a_hv_h\).
Hence the diagonal and both cross terms with earlier indices
add to the two integrals, respectively,
\begin{equation*}
\frac{20v_i b_i((v_i+3P)ML_*-Zb_i)}{3M^2L_*C^2},\qquad
\frac{500 v_i(v_i+2P)b_i^3}{3M^3 C^2}.
\end{equation*}
The verifier rounds the fourth root up at scale \(10^{11}\)
and uses \(1+\lfloor\lambda\rfloor\) in the period factor.

For \(r\le100\) we also deduct a lower bound for \(S\).
Write \(\sigma=\sum|v_i|/C\), summing both functions and
counting separate terms even at repeated knots. If on a positive
cell \([a,b)\) we have \(S(x)/\sigma\ge w\ge0\), the reflected
cell has the same bound. Each cell has at least
\(\max(0,T(b-a)/(2\pi)-1)\) points of the progression. After
multiplication by \(2/T\) this permits a deduction of at least
\begin{equation*}
\frac7{11}\sigma w\max(0,b-a-2\pi/T_*)\tag{4}
\end{equation*}
using \(2/\pi>7/11\). This estimate is made before averaging
over the residue classes and before the factor \(\sqrt p/q\).

\subsection*{\texorpdfstring{4. Checking the deduction on frequency cells}{4. Checking the deduction on frequency cells}}
\pdfbookmark[2]{4. Checking the deduction on frequency cells}{bridge_completion-4}
The remainder calculation ({\small\ttfamily bulk\_\allowbreak{}transform\_\allowbreak{}credit.py})
uses scales \(X=10^8,\ P=10^7,\ V=10^9\) locally. Its positive
frequency nodes start at \(10^{-4}\) in units \(1/X\) and each
integer index increases by its quotient on division by 128 until
reaching at least \(100X\). On these cells we need enclosures of
the normalized transforms \((A\pm B)/\sigma\).

For each fixed \(d\) the coefficients on \(U_{s_i/d}\) sum
to zero by the differences in \(G_i\). In the formulas for
\(f_c,f_s\) in \hyperref[doc:bridge_fourier]{the short sum, \S{}5\,\textsuperscript{\scriptsize\S3}} the common
terms therefore cancel, leaving for each knot the values
\begin{equation*}
c(x s_i/d)-\log s_i,\qquad s(x s_i/d).
\end{equation*}
Here rescaling \(U_a\) takes the transform of \(U_1\) at argument
\(ax\). Conditional convergence at each strictly positive argument
is sufficient. The regular parts \(c,s\) have second derivatives
bounded by \(1/4\) and also by \(7/z^2\). For the latter bound
above \(z=3\), differentiation of the full transforms gives
\begin{equation*}
\begin{aligned}
f_c''&=-2\cos z/z^2+6\sin z/z^3-6(1-\cos z)/z^4,\\
f_s''&=-2\sin z/z^2-6\cos z/z^3+6\sin z/z^4 ,
\end{aligned}
\end{equation*}
and use \(c''=f_c''-1/z^2\). Below 3 use \(1/4\).

For the regular parts use a table in units \(1/P\) on a second
grid. Starting at zero, the node indices in hundredths increase
by the larger of 1 and their quotient on division by 128,
continuing through 70000 in the argument. Through 256 use the
series in the short sum with the least of 256, 512 and 1024
terms reaching four times the argument. The same factorial
checks apply. Above 256 use \(\log z-\underline\kappa\) and
\(-\overline\pi/2\), respectively. The enclosure of \(\kappa\)
uses 2048 terms at 512 and has width below .000024. The tail
bound in (4) of the short sum gives
\(3/z^2+4/z^3<.0000461\) above 256. With the verified series,
log and rounding widths the node errors are below .000071.

Interpolate at the exact rational argument, round down,
and in the cosine case subtract the rounded lower log. Multiply
the entries by \(\lfloor Vv_i/\sum |v_i|\rfloor\), sum and
form both signs. Divide by \(V\) rounding down. In units \(1/P\)
take the minimum and maximum of the two endpoint values on a
frequency cell and expand both ways by 2000. To check this error,
before scaling by \(P\) the costs are bounded as follows.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
The absolute coefficient sum after exact normalization is one.
Allow .000071 at the table nodes.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
Interpolation on the second grid costs at most
\(7/(8\cdot128^2)\). The early intervals of width .01 cost
at most \(.01^2/32\), which is smaller.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
Allow \(4/P\) for the rounded interpolant, logarithm and
division, including the checked logarithm width below \(10^{-8}\).
Allow \(16\cdot800/V\) for rounding coefficients by the bounds
on the table entries and on the number of terms.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
Interpolation on the frequency grid costs at most another
\(7/(8\cdot128^2)\) by the relative steps and the same
derivative bound, which is preserved under rescaling.

The sum is below .0002. For the comparison with \(H\) put
\(k=\lfloor PK/\sigma\rfloor\) by two integer square roots, using
\(K^4=4I^3/J\), and set \(h(x)=\lfloor k/(1+(I/J)x^2)\rfloor\).
On a cell \([a,b]\), \(PH/\sigma\) lies in \([h(b),h(a)+2]\).
For each sign take the distance from that interval to the
absolute values in the transform enclosure. Square the two
distances and add. Division by \(4(h(a)+2)\), rounded down,
gives a lower bound for \(PS/\sigma\) by (3). Cap it at
\(10^8\) and use (4) with the spacing rounded upwards.

For the array operations the two sums and both their signed
combinations are bounded in magnitude by \(16P(V+800)\).
The tests give \(k<100P\) and each distance below \(10^9\).
Thus the sum of squares is below \(2\cdot10^{18}\).
The total cell width in integer units is below \(11\cdot10^9\),
so even with every entry at the cap the dot product fits signed
64 bits. All Gram computations use Python integers.

\subsection*{\texorpdfstring{5. Separate checks of the profiles}{5. Separate checks of the profiles}}
\pdfbookmark[2]{5. Separate checks of the profiles}{bridge_completion-5}
The optional profile test ({\small\ttfamily check\_\allowbreak{}positivity\_\allowbreak{}profiles.py})
checks (1) at all \(12\cdot1025\) combinations of radial knots
and coefficients. For all five grouping integers it counts the
signs directly over one period. It also checks the Gram calculation
by integrating each function separately between successive knots.
On an interval \((l,r)\) the function has the form \(P/y+Ay\).
Antiderivatives of its square and the square of its derivative
are, respectively,
\begin{equation*}
-P^2/y+2PAy+A^2y^3/3,\qquad
-P^2/(3y^3)+2PA/y+A^2y .
\end{equation*}
On the first interval \(P=0\). Beyond the last knot both terms
vanish. This gives a second calculation in integer arithmetic
for 23,602 norms, including sums which vanish.

The same test evaluates each original polynomial directly on
the \(2^{18}\) grid. It brackets \(\pi\) by Machin's identity,
uses the cosine series through degree 24 on the first quadrant
with an alternating remainder, and extends by symmetry. The
root components have error at most two units at scale \(2^{30}\).
The absolute coefficient sum is below \(20\cdot2^{27}\), so
each direct dot product fits signed 64 bits. Subtract the root
error times the absolute coefficient sum and the curvature
allowance of the intermediate proof. The result is checked to
be at least the lower bound used in the proof at each of
\(11\cdot2^{18}=2\,883\,584\) nodes.

\chapterhead{6}{Rows with a large prime factor}{bridge_folded_bounds}{Rows with a large prime factor}
\setlength{\parskip}{3.3pt plus 1.0pt minus 1.0pt}
This is the estimate of the nonsmooth sum in
\hyperref[doc:bridge_positivity]{the intermediate-range proof, (7)\,\textsuperscript{\scriptsize\S4}}. Keep that
notation. We work with \(X-1/4\le x\le X\), \(37.25\le X\le186\).
We write \(t=\log q\) for the logarithm of a prime. In this section the
radial argument of \(R_{nq}\) and \(B\) is always \(nq/q_0\) unless
specified. Our target is an upper bound for
\begin{equation*}
\mathcal N=W\sum_{\substack{b\le Q\\b\ {\rm nonsmooth}}}
(R_b-B)/b .
\end{equation*}

\subsection*{\texorpdfstring{1. Reciprocal measures and the ordered expansion}{1. Reciprocal measures and the ordered expansion}}
\pdfbookmark[2]{1. Reciprocal measures and the ordered expansion}{bridge_folded_bounds-1}
Use the following two bounds on Chebyshev functions.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
Proposition~2.1 of Lichtman and Pomerance~\cite{lp}
gives \(.05\sqrt y\le y-\vartheta(y)\le1.95\sqrt y\) for
\(1427\le y\le10^{19}\), and
\(|\vartheta(y)/y-1|<2.3\cdot10^{-8}\) above that range.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
Theorem~12 of Rosser and Schoenfeld~\cite{rs}
gives \(\psi(y)<1.03883y\) for \(y>0\).

For \(10\le l\le r\le104\) it follows that
\begin{equation*}
-3.9e^{-l/2}-.00001\ \le
\sum_{l<\log q\le r}\frac{\log q}q-(r-l)
\le 1.95e^{-l/2}+.00001 .\tag{1}
\end{equation*}
Indeed with \(D(t)=e^{-t}\vartheta(e^t)-1\) the middle quantity is
\(D(r)-D(l)+\int_l^rD(t)\,dt\). Use
\(-1.95e^{-t/2}-2.3\cdot10^{-8}\le D(t)\le2.3\cdot10^{-8}\).
The lower bound retains the positive endpoint \(3.9e^{-r/2}\)
from the integral to cover the negative term at \(r\).
In particular the errors are between \(-.027\) and \(.014\).
For \(1/q\) instead of \((\log q)/q\) and \(\log(r/l)\) instead
of \(r-l\), divide the error bounds by \(l\), by partial summation.
The same reasoning applies to open or closed endpoints by limits.

For admissible \(n\), put \(k=\sum_{q>e^{10}}v_q(n)\) and
\begin{equation*}
\omega_n=\frac{W}{n(k+1)\prod_{q>e^{10}}v_q(n)!}.
\end{equation*}
Use the independent prime sum
\begin{equation*}
\mathcal N\le .0032+
\sum_n\omega_n\sum_{e^{10}<q\le Q/n}\frac{R_{nq}-B}{q}.\tag{2}
\end{equation*}
In fact the total coefficient at \(b=nq\) on the right, excluding
the error, is \(W/(b\prod_{q>e^{10}}v_q(b)!)\), by summing \(v_q(b)\)
over the distinct choices of \(q\). Only a repeated prime can cause
a loss. The numerator is at most 13 by (6) of the main proof.
For \(z\le e^{100}\) the admissible harmonic mass through \(z\) is
at most 52 by (8) of that proof, using monotonicity and evaluating
at \(e^{100}\). Removing \(q^2\) preserves admissibility. Also
\begin{equation*}
\sum_{q>e^{10}}\frac1{q^2}\le
\frac{2(1.000001)-.986}{10e^{10}}
\end{equation*}
by integrating \(y^{-2}\,d\vartheta(y)\) and using
\(\vartheta(e^{10})>.986e^{10}\). Multiplication by \(13\cdot52\)
gives the claimed error.

\subsubsection*{\texorpdfstring{Distributing the mass by \(\log n\)}{Distributing the mass by log  n}}
The mass checker ({\small\ttfamily bridge\_\allowbreak{}measure.py}) assigns
mass to indices \(j\) with
\begin{equation*}
(1-1/1200)j/256\le\log n\le(1+1/1200)j/256.\tag{3}
\end{equation*}
It is harmless to split the mass of one \(n\) between indices.
Use both bounds for the mass in every index. Retain \(0\le j/256\le104\).
Every possible \(n\le Q/e^{10}\) is included, since \(\log n\le90\).

For smooth \(n\) use the Euler product in the admissible generators,
starting with \(W\). For each generator \(v\) the test verifies (3)
at a single index \(j_v\). In order of increasing index, add
the current coefficient at \(j-j_v\) divided by \(v\) to the
coefficient at \(j\). This allows all powers. Round up and down
separately in units \(10^{-16}\). For later estimates on smooth
rows, the missing mass beyond this table is at most the upper
Euler product \(8.91040616\) minus the sum of the lower entries.

For the other factors first form a measure for \(1/q,\ q>e^{10}\).
Through \(e^{14}\) the primes are enumerated, with log brackets from
the verified floors of exponentials at multiples of .001. For larger
primes transport mass by assigning
\(\vartheta(q^-)<y\le\vartheta(q)\) to the prime \(q\).
In \(s=\log y\) integrate \(e^s/(q\log q)\,ds\) on its interval,
of total mass \(1/q\). The bounds on \(\vartheta\) give
\begin{equation*}
-.0018\le s-\log q\le .000001,\qquad
.9982\le e^s/q\le1.000001 .
\end{equation*}
Assign \(s\) to the nearest \(j/256\). In a bin \([a,b]\), integrate
between densities \(.9982/(b+.0018)\) and
\(1.000001/(a-.000001)\), allowing for the two bounds on the initial
endpoint \(\log\vartheta(e^{14})\). This proves (3) for the assigned
prime measure. The inequalities add under multiplication of factors.

Starting at the smooth distribution, convolve with this prime
measure repeatedly. After convolution number \(k\) divide by \(k+1\)
before continuing. The resulting coefficient on an ordered tuple of
\(k\) primes is \(1/(k+1)!\) times its harmonic weight. Summing over
orders gives exactly the desired \(\omega_n\). No eleventh convolution
can meet the table. The code rounds prime masses in units \(2^{-32}\)
and the successive products in units \(2^{-34}\). This provides
a positive measure with rigorous upper and lower bounds even when
the later estimates use just a fraction of a cofactor's mass.

\subsection*{\texorpdfstring{2. Inverse labels and a bound on every prefix}{2. Inverse labels and a bound on every prefix}}
\pdfbookmark[2]{2. Inverse labels and a bound on every prefix}{bridge_folded_bounds-2}
Fix \(n\) in (2), and for each prime \(q\) let \(m\) be the centered
representative of \(p^{-1}\bmod nq\). Write
\begin{equation*}
\xi=|m|/n,\qquad y=\xi/q,\qquad
[p^{-1}]_{2Lnq}=k_0nq+m .
\end{equation*}
We have \(0<y<1/2\). The reflected angular convention of the main
proof gives \(k=k_0\) for \(m>0\), \(k=L-k_0\) for \(m<0\), modulo
\(2L\). Thus the relevant parity \(k\) odd requires \(m>0\) even
or \(m<0\) odd. For either sign
\begin{equation*}
q\mid (pm-1)/n,\qquad g=(k,L)=\gcd((pm-1)/n,L).
\end{equation*}
For each sign the possible \(\xi\)'s with this parity form a
progression \(2i+\alpha,\ i\ge0,\ 0<\alpha\le2\). Their gcd classes
have the form \(\gcd(k_*-2i,L)\) for one fixed \(k_*\) for this sign,
since the step in \((pm-1)/n\) is \(\pm2p\), and \((p,L)=1\).

\textbf{Prefix bound.} For a fixed sign and a fixed class \(g\mid L\),
the sum of \(\log q\) for primes assigned to the first \(N\) labels
of the class is at most
\begin{equation*}
N(X+c_\pm),\qquad c_+=6.31,\quad c_-=4.93 .\tag{4}
\end{equation*}
Include labels with no primes when counting. It suffices to prove
this up to the last possible label, since a longer prefix has the
same left side. In particular \(N<p\).

Here are the details. Let \(\delta=1\) for positive and \(2\) for
negative labels, and \(a=L/g\). Before imposing exact gcd, impose
only divisibility by \(g\). Then
\begin{equation*}
B_j=|pm-1|/(ng\delta),\quad j=1,2,\ldots
\end{equation*}
are positive integers in an arithmetic progression of step
\(2p/\delta\), with \(|m|\le2ngj\). In the negative case \(m\) is odd,
so the division by two is exact. Keep just \((B_j,a)=1\). This is
precisely the exact gcd condition. Each \(q\) divides its \(B_j\).
The primes assigned to all these labels are distinct, so their product
divides the least common multiple of the retained integers.

Put \(\rho=\varphi(a)/a\). On any interval of consecutive integers the
count coprime to \(a\) differs from its density times the length by at
most \(\epsilon_a\), the range of the prefix errors in one period.
This also holds on any progression of step coprime to \(a\), by
multiplying the residue classes by the inverse step. Direct counting
for \(a\mid315\) gives
\begin{equation*}
\rho\ge r_0=16/35,\qquad \epsilon_a\le e_0=18/7,\qquad
\rho+\epsilon_a\le r_0+e_0 .
\end{equation*}
The \(i\)-th retained index is at most \((i+e_0)/\rho\). Hence its
logarithm of \(B_j\) is bounded by
\begin{equation*}
X+.000001+\log(2/(\delta r_0))+\log(i+e_0).\tag{5}
\end{equation*}
The small additive error covers the \(+1\) in \(|pm-1|\). For
\(N\le128\), summing (5) alone proves (4), checked for every \(N\).

For \(N\ge129\) put \(d_0=1+r_0+e_0\),
\(m_0=\lfloor(N-e_0)/d_0\rfloor\). For a prime power \(h\le m_0\)
coprime to \(2a/\delta\), the divisibility \(h\mid B_j\) selects
one congruence class modulo \(h\) since \(h<p\). If the last retained
index is \(J\), the selected progression has length at least
\(\lfloor J/h\rfloor\). The coprimality test on it leaves at least
\begin{equation*}
\rho J/h-\rho-\epsilon_a
\ \ge\ (N-e_0)/h-\rho-\epsilon_a
\end{equation*}
entries. Every occurrence after the first saves \(\Lambda(h)\)
in passing from product to least common multiple, with \(\Lambda\)
the von Mangoldt function. Because
\(\sum_{h\le m_0}\Lambda(h)/h\ge\log(m_0!)/m_0\ge\log m_0-1\),
the total saving in logs is at least
\begin{equation*}
(N-e_0)(\log m_0-1-\kappa_\delta)-d_0\psi(m_0),\qquad
\kappa_\delta=\sum_{\substack{\ell\ {\rm prime}\\\ell\mid 2L/\delta}}
\frac{\log\ell}{\ell-1}.\tag{6}
\end{equation*}
Subtract this from the sum of (5). Use
\(\log(N!)\le N(\log N-1)+1+\log N\),
\(\sum_{i\le N}\log(1+e_0/i)\le e_0(1+\log N)\) and
\(\psi(m_0)\le1.03883m_0\). The resulting average minus \(X\) is
bounded above by
\begin{equation*}
\begin{aligned}
.000001+\log(2/(\delta r_0))+
\log\frac{d_0}{1-(e_0+d_0)/N}
+\kappa_\delta+1.03883
+\frac{(1+e_0)(1+\log N)+e_0\log N}{N}.
\end{aligned}
\end{equation*}
This decreases for \(N\ge129\). The
profile checker ({\small\ttfamily bridge\_\allowbreak{}fold.py}), {\small\ttfamily discrepancy\_\allowbreak{}check},
verifies both endpoint comparisons. For \(\delta=2\) we save
\(\log2\) in (5) and a second \(\log2\) in (6). This proves (4).

\subsection*{\texorpdfstring{3. Folding the moving profiles}{3. Folding the moving profiles}}
\pdfbookmark[2]{3. Folding the moving profiles}{bridge_folded_bounds-3}
\subsubsection*{\texorpdfstring{Auxiliary labels}{Auxiliary labels}}
For \((d,A,v,s)\) in the following table define \(D_d(y)=0\) unless
\(0<|dy-j|\le s\) for a positive integer \(j\). In that case put
\(D_d(y)=\min(A,v/|dy-j|)\).

\begin{center}
\small\setlength{\tabcolsep}{8pt}\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}rrrr@{}}\toprule
\textsf{\bfseries \(d\)} & \textsf{\bfseries \(A\)} & \textsf{\bfseries \(v\)} & \textsf{\bfseries \(s\)}\\ \midrule
3 & .950 & .000035 & .002\\
5 & .650 & .000022 & .002\\
7 & .500 & .000007 & .001\\
\bottomrule\end{tabular}\end{center}

Write \(D(y)=\sum_dD_d(y)\). The case \(dy=j\) cannot occur at a true
angle, since the nonzero centered inverse is coprime to \(nq>d\).
For a contributing \(q\), use the new signed label
\begin{equation*}
m'=dm-\operatorname{sgn}(m)jnq,\quad
q\mid(pm'-d)/n,\qquad |dy-j|=|m'|/(nq).
\end{equation*}
For each sign the possible \(|m'|/n\) have step one, with first
term in \((0,1]\). The same proof as for (4) gives \(N(X+6.31)\)
for each sign. Indeed \(|pm'-d|/n\) is a positive progression of
step \(p\), its \(i\)-th term at most \(pi+7\), with no coprimality
filter. We may use exactly the weaker constants in (5) and (6) for
\(\delta=1\). This handles all the possible \(j\)'s together. There
is only one chosen \(m'\) per \(q,d\).

\subsubsection*{\texorpdfstring{The profiles}{The profiles}}
For each admissible radial function \(B\) in the computation let
\(F_{g,j}(y)\) be the decreasing majorant of
\((R_b-B-D(y))_+\) when \(k\) is odd, \((k,L)=g\) and
the radial argument is at least the knot \(t_j\). The definition here
is constructive. On the grid of the main proof use the upper table at
the knots, subtracting \(B\) and a lower bound for \(D\) on the cell.
The latter uses the larger distance to the chosen integer at the
endpoints, and zero unless the whole cell is in the support. Take
the maximum with zero and with all entries at later radial knots
and at larger \(y\). If \(k\) is even the inequality \(R_b-B\le D\)
is checked at every knot. Linear interpolation proves the same
between knots. In particular on radial segment \(j\) to \(j+1\)
one may use \(F_{g,j}\), and these functions decrease pointwise as
\(j\) increases. They are zero at the last knot. Take left limits
at angular step endpoints and extend by zero beyond \(1/2\).

For any such \(F\) define
\begin{equation*}
H(y)=yF(y),\qquad
H^*(y)=\min\left(\sup_{0<z\le y}H(z),\sup_{z\ge y}H(z)\right).
\end{equation*}
This is a unimodal majorant of \(H\), increasing to the first
maximum and decreasing thereafter, allowing flat parts. Also
\(H^*(y)/y\) decreases. Indeed this holds for the second supremum
divided by \(y\) and for the first one since new values of \(F\)
cannot exceed the preceding ones. Put \(\pi_g=\varphi(L/g)/L\)
and use the weighted averages
\begin{equation*}
M_j=\sum_{g\mid L}\pi_g\max H_{g,j},\qquad
J_j=\sum_{g\mid L}\pi_g\int_0^\infty H^*_{g,j}(y)\frac{dy}{y}.
\end{equation*}
In the checker we allow upward rounding of these numbers. For
\(M_j\) use the right endpoints of cells. To bound \(J_j\) take the
smaller of the prefix and suffix maxima of these right endpoint
heights on each cell and multiply by the logarithmic length, except
on the first cell where \(H^*=yF(y)\) is integrated exactly.
For \(a<b\), with \(v=(b-a)/(b+a)\), {\small\ttfamily logsteps} uses
\(\log(b/a)\le2v+2v^3/(3(1-v^2))\).

Use \(\eta\ge x/2-\log n\). Shift the radial transition points in
prime log \(t\) to
\begin{equation*}
\eta+\rho_j,\qquad
\rho_j\ge7+\log(t_j/600) \quad(j>0)
\end{equation*}
where the \(\rho_j\)'s are rounded up to mesh \(1/1024\), and set
\(\rho_0=-\infty\). Use \(j(t)\) equal to the segment index just
before \(t\) in this shifted list, including the last index beyond
the last transition. This only postpones decreases of \(F\). Use
\(r=\eta+\rho_{\rm last}\) as upper limit. If \(r<10\) the sum is
empty. Otherwise put
\begin{equation*}
f_g(\xi)=\sup_{10\le t\le r}
\frac{H^*_{g,j(t)}(\xi e^{-t})}{t\xi}.
\end{equation*}
This is decreasing and bounds the charge per \(\log q\) at each
label, since \(y=\xi/q\). For each sign, Abel summation and (4)
bound the contribution by
\((X+c_\pm)\sum_{i\ge0}f_{g_i}(2i+\alpha)\)
where \(g_i=\gcd(k_*-2i,L)\). Apply (4) separately in each class.

We use two estimates for this sum. First,
\begin{equation*}
\sum_g\pi_g\int_0^\infty f_g(\xi)\,d\xi
\le \frac{J_{j(10)}}{10}+\int_{10}^r M_{j(t)}\frac{dt}t .\tag{7}
\end{equation*}
To prove this fix \(g\) and use \(\log\xi\) as coordinate. The
integrand for this measure is the supremum of translates of
\(H^*_{g,j}(e^z)/t\) by \(t\). On any segment where \(j\) is
constant, at level \(v>0\) the untranslated superlevel intervals
are nested decreasing as \(t\) increases. The extra length covered
from \(t=a\) to \(t=b\), beyond the interval at \(a\), is at most
\(\int_a^b{\bf1}_{vt\le\max H_{g,j}}\,dt\). This follows by allowing
the initial interval to move to the right without shrinking up to
the time of disappearance. At transitions the new superlevel
interval is contained in the old one. Integrating in \(v\) proves
(7). The integral in (7) is the telescoping sum
\begin{equation*}
\sum_{j\ge1}(M_{j-1}-M_j)
\log^+((\eta+\rho_j)/10),\tag{8}
\end{equation*}
where the logarithm is taken as zero when the argument is at most
one, including nonpositive arguments. In using rounded \(M_j\)
we check monotonicity and that the last one is zero.

\subsubsection*{\texorpdfstring{Error of the arithmetic progression}{Error of the arithmetic progression}}
Second, with \(j_0=j(10)\), we compute \(E_{j_0}\ge0\) for which
\begin{equation*}
\sum_{i\ge0}f_{g_i}(2i+\alpha)
\le \tfrac12\sum_g\pi_g\int f_g(\xi)\,d\xi+
\frac{E_{j_0}}{10e^{10}} .\tag{9}
\end{equation*}
Here is the arithmetic verification in {\small\ttfamily discrepancy}. Normalize by
multiplying the functions by \(10e^{10}\). With \(F=F_{g,j_0}\)
and \(y_*\) the first maximum point of \(H=yF\), let
\(a_g=F(y_*)\), allowed to be raised to a specified floor.
The normalized part above \(a_g\) equals
\begin{equation*}
D_g(y)=\left(\frac{\sup_{z\le y}zF(z)}y-a_g\right)_+,
\qquad y=\xi/e^{10}.\tag{10}
\end{equation*}
For \(y\le y_*\) the initial translate dominates all later ones
by monotonicity of the initial \(H^*\) up to \(y_*\). For
\(y>y_*\) even the peak divided by \(y\) is at most \(a_g\).
This also proves (10) if there is a later upward change provided
all the later normalized values are at most \(a_g\).

For the part capped at \(a_g\), the count excess of class \(g\)
on \([0,\xi]\) over \(\pi_g\xi/2\) is at most
\begin{equation*}
e_g(k_*)=\max_{0\le j<L}
\left(\sum_{i=0}^j{\bf1}_{g_i=g}-j\pi_g\right)
\end{equation*}
by periodicity and \(2i+\alpha\ge2i\). Integration over the levels
of the decreasing function gives error at most \(a_g e_g(k_*)\).
For (10) use the upper sum \(\sum_i D_{g_i}(2i/22027)\), since
\(22026<e^{10}<22027\). Take the value at zero by a right limit.
Only \(4i<22027\) need be kept. Subtract
\(22026\sum_g(\pi_g/2)\int D_g(y)\,dy\) using a \textbf{lower} right
endpoint sum, dividing the running maximum through the cell by its
right endpoint. For the upper sum the evaluation in a cell takes
the larger of \(F\) there and the preceding maximum divided by the
argument, then subtracts the cap and takes the positive part.
Rounding down in locating the cell is safe by monotonicity, also
if the preceding cell is selected at a boundary. Maximize the sum
of the two errors over all \(L\) choices of \(k_*\) and zero.
This establishes (9).

\subsubsection*{\texorpdfstring{Resulting ordinary charge}{Resulting ordinary charge}}
Combining both signs in (7)--(9) gives the bound
\begin{equation*}
(X+5.62)\left(
J_{j(10)}/10+\int_{10}^r M_{j(t)}\frac{dt}t
+\frac{2E_{j(10)}}{10\cdot22026}
\right).\tag{11}
\end{equation*}
Here \(5.62=(6.31+4.93)/2\). This argument charges
\(R_{nq}-B-D\) from above. To cover \(D\), for each auxiliary triple
of parameters \(A,v,s\) use \(F(y)=\min(A,v/y){\bf1}_{y\le s}\)
on positive distances. Now \(H\) is already unimodal, and both
signs have step one and elementary count excess at most one.
The additional charge, summed over the three choices of \(d\), is
\begin{equation*}
(X+6.31)\sum_d 2\left(
\frac{v(1+\log(As/v))}{10}+v\log(r/10)
+\frac{A}{10\cdot22026}\right).\tag{12}
\end{equation*}
It is zero if \(r<10\). The auxiliary cost is paid once, also for
the two refinements below.

For the index \(j\) of (3) take
\(\eta=\max(0,X/2-\lfloor j(1-1/1200)\rfloor/256)\).
In the interval arithmetic ({\small\ttfamily bridge\_\allowbreak{}bounds.py}),
{\small\ttfamily folded} and {\small\ttfamily extras} compute the parentheses of these bounds using
the indicated shifts. The table for \(\log(t/10)\) sums bounds for
\(\log(1+1/i)\) from the alternating series through terms two and
three on the grid \(1/1024\). It returns zero through \(t=10\).
This explains in particular why (11) can be used uniformly even
when a radial transition falls inside the quarter interval in \(x\).

\subsection*{\texorpdfstring{4. Using two cofactors together}{4. Using two cofactors together}}
\pdfbookmark[2]{4. Using two cofactors together}{bridge_folded_bounds-4}
We first record a bound for the error in using (6) of the main
proof on an early band. Suppose \(t_0\ge10\) and for \(10<t\le t_0\)
we have \(u=\log(nq/\sqrt p)\le t-t_0-d\) with \(d\ge1\). Then
\begin{equation*}
\sum_{10<\log q\le t_0}\frac{\gamma(u)}q
\le 4\cdot2^{-16}(\log(t_0/10)+.0014)
+2.2e^{-3d/2}/t_0 =:\Gamma(t_0,d).\tag{13}
\end{equation*}
The constant part uses (1). For the other part integrate
\(f(t)=e^{t/2}/t\) against \(d\vartheta(e^t)\). The main integral
is at most \(e^{3t_0/2}/(1.4t_0)\), by differentiation. Since \(f\)
increases, integration by parts gives an upper error at most
\((1.95e^{-5}+.0001)e^{t_0}f(t_0)\), using the relative lower
bound at 10 and in the derivative integral and the upper bound at
\(t_0\). Multiply by \(3e^{-3(t_0+d)/2}\) to get (13).

Use \(h\) among the primes from 11 to 53. Consider a pair \(n,hn\)
with \(hn\le e^{95/8}\) and \(n\) admissible. Both cofactors are
smooth since \(e^{95/8}<11e^{10}\). Write \(Z,Z'\) and \(y,y'\)
for the corresponding values at \(nq,hnq\). For each \(h\) and
each \(b'=1.95,2,\ldots,2.25\) rounded up in units \(2^{-16}\), the
paired profile check ({\small\ttfamily bridge\_\allowbreak{}pair.py}) proves
\begin{equation*}
Z-D(y)-b'+\tfrac12(Z'-D(y')-b')
\ \le\ P_g(y)+\tfrac12 P'_{g'}(y') .\tag{14}
\end{equation*}
The two functions on the right are taken to be zero at even \(k\)
and even \(k'\), respectively. At odd indices they are nonnegative
and decreasing.

To verify (14), use \(\theta_{nqL}=h\theta_{hnqL}\pmod1\), which
still holds after reflecting both angles since \(h\) is odd. Start
with the first angle in the form \((k+y)/(2L)\), \(0<y<1/2\).
List the \(h\) preimages
\begin{equation*}
(k+y+2Lw)/(2Lh),\quad 0\le w<h .
\end{equation*}
When dividing \(k+2Lw\) by \(h\), a remainder at most
\(\lfloor h/2\rfloor\) leaves the second angle in the required
orientation. Otherwise reflect it again. The code bounds \(Z-D\)
and \(Z'-D\) on the grid of step \(2^{-17}\) in the fractional
coordinate. It groups the first grid into larger cells, taking a
maximum. In each such cell it takes the largest second bound over
all intersected second cells for each lift. In the first pass a
table of hints ({\small\ttfamily bridge\_\allowbreak{}pair\_\allowbreak{}caps.json}) is
used to choose \(P\). In the second pass charge the entire remaining
positive excess to \(P'\), checking that the second index is odd
whenever needed. This charge at the furthest possible \(y'\)
covers all smaller values by taking suffix maxima. Both profiles
are enlarged to be decreasing. The shortcut skipping a second
lookup uses \(Z'-D\le6\). The hints have no role in the validity
of the second pass.

Let \(j/8\) round \(\log(hn)\) up to an eighth. For
\(d\in\{1.5,2,2.5,3,3.5,4\}\) put
\begin{equation*}
t_0=(X-1/4)/2-j/8-d .
\end{equation*}
Use the pair only when \(t_0\ge13\). In \(10<t\le t_0\) both
cofactors satisfy the hypothesis of (13). By (6) of the main
proof, (14) now applies with the additional constant \(b'-C\) and
error \(\gamma\) on each side of the pair. Here \textquotedblleft{}each side\textquotedblright{} means
each cofactor, with the second given half the mass of the first.
For \(t>t_0\) use the ordinary profiles of \S{}3 with their original
transitions.

For each paired profile compute \(J_p,M_p,E_p\) as in \S{}3. In (9)
raise the floor for \(a_g\) to .3. This suffices at the change at
\(t_0\), since the ordinary profiles are checked to be at most 6
and \(6(10/13)e^{-3}<.3\). In (7) the possible upward jump costs
at most \(D_p/t_0\), where
\begin{equation*}
D_p=\sum_g\pi_g\int_0^{1/2}
(H^*_{g,0}(y)/y-P_g(y))_+\,dy\tag{15}
\end{equation*}
and \(P\) is replaced by \(P'\) on the second cofactor. This follows
by integrating the positive difference of the two translates at
the transition, using the largest ordinary profile and the original
paired profile. To evaluate (15) take the common refinement of the
angular grids. On an ordinary cell with left endpoint \(a>0\) an
upper bound on \(H^*/y\) is the smaller of the suffix maximum divided
by \(a\), and the larger of \(F\) and the preceding maximum divided
by \(a\). On the first cell just take \(F\).

Here are details on how the matching checker ({\small\ttfamily bridge\_\allowbreak{}matching.py})
compares the two upper bounds. In the parentheses in (11), the
early part of the ordinary charge is
\begin{equation*}
J_{j(10)}/10+2E_{j(10)}/(10\cdot22026)
+\int_{10}^{t_0}M_{j(t)}\,dt/t .
\end{equation*}
Use the same rounded constants and shifted transitions that were
used in computing (11). The chosen \(\eta\) is at least \(t_0+d\)
on \textbf{both} cofactors. Hence \(j(10)\) is at most the initial index
calculated with \(t_0+d\), and we use the minimum of the first two
terms over indices up to that one. The integral is at least
\begin{equation*}
M_0\log(t_0/10)-
\sum_{j\ge1}(M_{j-1}-M_j)
\left(\log(t_0/10)-\log^+((t_0+d+\rho_j)/10)\right)_+ .
\end{equation*}
This gives a common lower bound \(O\) on the amount \emph{charged},
without requiring a lower bound for the actual row values. Subtract
the upper bound
\begin{equation*}
J_p/10+2E_p/(10\cdot22026)+M_p\log(t_0/10)+D_p/t_0
\end{equation*}
averaged in proportions \(2/3,1/3\), calling this average \(P_*\).
The integral from \(t_0\) onwards is unchanged. The saving per
unit of paired mass is at least
\begin{equation*}
(X+5.62)(O-P_*)+(C-b')\log(t_0/10)
-.0027|C-b'|-\Gamma(t_0,d),\tag{16}
\end{equation*}
by (1) and (13). Maximize this over the allowed \(b',d\) and zero.

Finally the program enumerates the pairs and allocates fractions
\(2a/2^{20}\) of the mass at \(n\) and \(ha/2^{20}\) at \(hn\)
with \(a\) a nonnegative integer. The mass ratio is exactly \(2:1\).
It checks the sum of fractions used at each integer is at most
one. The allocated total mass \(3aW/(2^{20}n)\) is rounded down
and aggregated by \(j,h\) before multiplication by the nonnegative
saving. By (3) all these cofactors have assigned logarithm below
12. This disjointness will be used next.

\subsection*{\texorpdfstring{5. Dispersion on larger cofactor intervals}{5. Dispersion on larger cofactor intervals}}
\pdfbookmark[2]{5. Dispersion on larger cofactor intervals}{bridge_folded_bounds-5}
Group the assigned logarithms \(j/256\) from (3) in intervals
\([z,z+1)\), \(z\) an integer at least 12. Suppose the mass on this
interval is \(m>0\), and use a verified lower bound for \(m\).
For a second choice \(C'=2.4,2.5,\ldots,3\) rounded up as before,
let \(B'\) denote its radial function. We can replace (11) by
the corresponding bound using \(B'\) and add a charge for \(B'-B\).
Use the positive part of the difference on the radial knots and
its decreasing suffix maximum. On each segment use the value at
the left knot. This covers the full difference even when it
changes sign. Integrate the resulting decreasing step function in
\(dt/t\) as in (8) and add .0014 times its largest value, by (1).
This is {\small\ttfamily increase} in the real-variable checker.

We can now save against that new upper bound. Choose \(d=1.5\)
or \(2.25\) and round
\begin{equation*}
(X-1/4)/2-(z+1)(1+1/1200)-d
\end{equation*}
down to obtain \(t_0\) on the quarter grid, allowing separate downward
rounding of the two terms before \(d\). Use only \(t_0>10\). On
\(10<t\le t_0\), every cofactor in the interval has \(nq\le Q\)
and satisfies (13). We may deduct \((C'-Z_{nq})_+\) and add
\(\gamma(u)\) to the profile bound for \(R_{nq}-B'-D\).
Indeed if \(Z_{nq}<C'\) this follows from (6) of the main proof
and nonnegativity of the profile and \(D\). Otherwise the original
profile bound suffices. The common cost of \(\gamma\) per unit mass
is bounded by (13) with \(\log(t_0/10)+.0014\) enlarged to 2.4.

\subsubsection*{\texorpdfstring{Collision estimate}{Collision estimate}}
Split the band into subintervals \(l<t\le r\). In the computation
\(l\) is integral, \(r\) a multiple of \(1/4\), and \(r\le78\).
Normalize the masses of the distinct \(n\)'s in the interval of
cofactors to probabilities \(\lambda_n\), combining equal \(n\)'s.
We have
\begin{equation*}
\max_n\lambda_n\le W e^{-z(1-1/1200)}/m .
\end{equation*}
For \(K_0=12,\ldots,19\) put \(H=e^{l-K_0}\).
For \(d_n=nL<p\), we construct a probability law for a phase \(\phi\)
and conditional probabilities \(P_q(i)\), \(i\bmod q\), simultaneously
for all \(q\) in the band. Each true angle \(\theta_{nqL}\) contributing
to \(i\) is within \(H/(2q)\) of the grid point \(1/2-(i+\phi)/q\).
The estimate gives
\begin{equation*}
\mathbb E_\phi\sum_{l<\log q\le r}(\log q)\sum_i P_q(i)^2
\le X-K_0+1.000001+
1.04 W e^{r-l+K_0-z(1-1/1200)}/m =:\mathcal E.\tag{17}
\end{equation*}
In fact \(\log(pH+1/2)\le X+l-K_0+.000001\) by \(x\ge37,\ l\ge10\),
and \(\psi(e^r)<1.04e^r\). The result is valid for real \(H>0\).
To prove this, write
\(U_n=[(nL)^{-1}]_{2p}\) and \(\mu_n=(U_n-1/(nL))/(2p)\).
At fixed phase assign weight \(\lambda_n/H\) to each \(n,j\)
with \(\mu_n+j\) in the half-open interval of length \(H\)
centered at \(\phi\). Normalize by their sum and integrate against
that sum times \(d\phi\) over \(0\le\phi<1\). This is a
probability law with marginal \(\lambda_n\), since the intervals
for \(\phi-j\) as \(j\) varies tile the real line. Ignore phases
of zero density. Put \(U'=[(nLq)^{-1}]_{2p}\), so
\(qU'=U_n+2ph\) with integral \(h\). Then
\begin{equation*}
\theta_{nqL}\equiv\tfrac12-(U'-1/(nLq))/(2p)
=\tfrac12-(\mu_n+h)/q\pmod1 .
\end{equation*}
The congruence follows by multiplying by \(2nLq\) and checking
the inverse of \(p\). Hence take digit \(i=h-j\bmod q\).
The distance to the asserted grid point is at most \(H/(2q)\)
on the circle. The integers \((U_n-1)/2+pj\) are distinct and
have diameter at most \(pH+1/2\). Their residues determine the
digits by a common permutation since \(2pi\equiv-U_n-2pj\bmod q\).
To estimate the sum in (17), draw two integers independently
at this same phase. For each modulus \(h\) the probability of
equal residues is the sum of squares of the residue probabilities.
Weight it by the von Mangoldt function \(\Lambda(h)\) and sum over
all \(h\le e^r\). For two distinct integers the total weight is
at most the log of the diameter, by factoring their difference.
For identical integers it is \(\psi(e^r)\). Write \(A(\phi)\)
for the sum of the unnormalized weights at this phase. The
conditional probability of identical integers is at most
\(\max_n\lambda_n/(H A(\phi))\), since this bounds every point
probability. Integration against \(A(\phi)\,d\phi\) bounds the
identical part by \(\psi(e^r)\max_n\lambda_n/H\).

For every \(h\), Cauchy--Schwarz bounds the probability of equal
residues from below by \(1/h\). Removing \(h\le e^l\) thus saves at
least \(\sum_{h\le e^l}\Lambda(h)/h\ge l-1\). Indeed for
\(a=\lfloor e^l\rfloor\) the latter sum is at least
\(\log(a!)/a\ge\log a-1+1/a\) by the divisor identity and
integration, and \(\log(a+1)\le\log a+1/a\). Discarding the other
nonprime moduli proves (17). The proof only needs \(d_n<p\),
\(q<p\), the stated upper bound on the diameter and a bound on
the largest \(\lambda_n\). In particular \(H\) may exceed one.

\subsubsection*{\texorpdfstring{From collisions to a signed saving}{From collisions to a signed saving}}
In a quarter subinterval \(a<t\le a+1/4\) take the cap \(c\le C'\)
rounded \textbf{down} to mesh \(2^{-12}\), and \(b\in[0,c)\) a multiple
of \(1/32\). Use the upper angular step table for \(Z\) on the
circle with \(N=630\cdot65536\) cells, truncated to \([0,3]\)
since we will take a positive part after capping at \(c\). Write
\(V\) for an upper bound on the integral over the unit circle of
\begin{equation*}
\left(\min\left(c,\sup_{\|y-x\|\le (1+H)/(2e^a)}
Z_{\rm table}(y)\right)-b\right)_+^2 .
\end{equation*}
For every \(\sigma>0\), the conditional mean of
\((C'-Z_{nq})_+/q\) at the phase is at least
\begin{equation*}
\frac1q\left(c-b-\frac{V}{4\sigma a}\right)
-\sigma(\log q)\sum_iP_q(i)^2.\tag{18}
\end{equation*}
Indeed the capped excess at the \(i\)-th digit is bounded by the
supremum within \(H/(2q)\) of its grid point. Its square is bounded
by the integrand at every point of the centered grid cell of length
\(1/q\). Hence the sum of these squared bounds is at most \(qV\).
Apply \(P_i f_i/q\le\sigma(\log q)P_i^2+
f_i^2/(4\sigma q^2\log q)\) to these excesses. The bound also holds
with the bracket replaced by zero whenever it is negative.

The dispersion checker ({\small\ttfamily bridge\_\allowbreak{}collision.py})
computes \(V\) by enlarging the interval length to \(D/N\) where
\(D=\lceil N(1+H)e^{-a}\rceil\), allowing upward rounding.
Except on a null set this interval intersects \(D+1\) successive
cells. Thus the integral is the mean over the cyclic windows of
that length. To explain the fast count, designate the last maximum
in a tie. If its distances to the previous strictly larger and
next weakly larger values are \(u,v\), its window counts in order
of lengths \(1,2,\ldots\) have generating polynomial
\((1-s^u)(1-s^v)/(1-s)^2\). The routine {\small\ttfamily counts} uses two monotone
stacks and two cumulative sums for this identity, truncating distances
past the largest required length. Counts are checked nonnegative
and sum to \(N\) for each width. The routine {\small\ttfamily moments} computes
the means from the first two moments of the capped histograms.

For each fixed \(\sigma\), retain the best nonnegative bracket found
in (18), reusing earlier brackets when helpful since the width
decreases and \(a\) increases. Integrate this nondecreasing step
function against \(dt/t\) and subtract
\begin{equation*}
3(3.9e^{-l/2}+.00008)/l
\end{equation*}
by (1) on its superlevel intervals. Subtract \(\sigma\mathcal E\)
per band. Maximize the saving over zero, \(K_0\) and positive
\(\sigma\) in millionths. Divide \([10,t_0]\) into at most
\(\min(9,1+\lfloor t_0-10\rfloor)\) equal parts. Their length
is at least \(1/2\) if there is more than one, so rounding interior
endpoints to integers preserves order. Maximize the total over
partitions, counting skipped or empty parts as zero. Subtract
(13) once and multiply the positive part by the lower mass.

Use upper masses for charges and choose the least total on each
cofactor interval, adding (12) once. This compares
{\small\ttfamily normal} with {\small\ttfamily alt + adjust - gains} in
the allowance calculation ({\small\ttfamily bridge\_\allowbreak{}allowance.py}).
All changes here concern assigned logarithms at least 12. Consequently
the saving (16) can be taken simultaneously on the smaller cofactors.
Together with the repeated-prime error in (2) this completes the
estimate of \(\mathcal N\).

\chapterhead{7}{Smooth rows and their compatible inverse residues}{bridge_smooth_bounds}{Compatible residues on smooth rows}
\setlength{\parskip}{4.5pt plus 1.2pt minus 1.0pt}
This is the smooth estimate in \hyperref[doc:bridge_positivity]{the intermediate-range proof\,\textsuperscript{\scriptsize\S4}}.
Keep its notation throughout. The quantity to bound is
\begin{equation*}
\mathcal S=W\sum_{b\ {\rm smooth}}
\frac{C-B(b/q_0)+\widetilde R_b(b/q_0)}b
+\sum_{\substack{a\le Q\\53<P^+(a)\le e^{10}}}
\frac{R_{11}(a)}{2a}.\tag{1}
\end{equation*}
The two kinds of generators of admissible smooth integers are
\begin{equation*}
\mathcal A=\{11,13,17,19,23,25,27,29,31,37,41,43,47,49,53\},
\qquad \mathcal P=\{59=q_1<\cdots<q_{2450}\le e^{10}\},
\end{equation*}
where \(\mathcal P\) contains all primes in the indicated range.
We call the generators small and medium, respectively. A pure
integer here is a product of small generators, possibly empty.
Let \(u=[p^{-1}]_{630}\), one of 144 units, and put
\(U_n=[p^{-1}]_{630n}\). In this proof \(X\) denotes any verified
upper bound on \(x=\log p\), with \(37\le X\le186\).

\subsection*{\texorpdfstring{1. The cost of the removed excess}{1. The cost of the removed excess}}
\pdfbookmark[2]{1. The cost of the removed excess}{bridge_smooth_bounds-1}
For (1) write \(a=dq\) with \(q=P^+(a)\in\mathcal P\).
In particular \(q\ge P^+(d)\), with \(P^+(1)=1\). Put \(R=e^{11}-1\).
At a contributing edge \(k>h\), use the signed inverse distance
\(m\) given by \(h[p^{-1}]_{2a}=ja+m,\ |m|<a/2\), and
\(Y=a/(h|m|)\). The edge identity gives \(|Y-k/h|<1\). Thus
\begin{equation*}
(\log(k/h)-11)_+\le \log^+(Y/R)
\end{equation*}
and a nonzero term requires \(Y>R>2q\). By the
\hyperref[doc:bridge_common]{edge descent identity, \S{}6\,\textsuperscript{\scriptsize\S2}}
each such edge descends to an edge at \(d\) with data
\(h_0,m_0,Y_0\) and ratio \(z_0\), and
\begin{equation*}
N=|pm_0-h_0|/d\in[1,p),\qquad g=q/(q,N),\qquad
h=gh_0,\qquad Y=qY_0/g^2,\qquad Y_0<1+z_0 .
\end{equation*}
This is injective for fixed \(q\), including \(q\mid d\).
The edges with \(g=1\) at any one earlier edge have
\(\sum\log q\le X\) since all their primes divide the same \(N\).
For \(g=q\) we may include every eligible prime.

Define \(\mathcal P_d=\{q\in\mathcal P:q\ge P^+(d)\}\). Use the
function on \(v\ge0\)
\begin{equation*}
\begin{aligned}
F_d(v)={}&
\max_{\substack{0\le \alpha_q\le1\\
\sum_{q\in\mathcal P_d}\alpha_q\log q\le X}}
\sum_{q\in\mathcal P_d}\frac{\alpha_q}{q}
\log^+\frac{q(1+e^v)}R\\
&+\sum_{q\in\mathcal P_d}\frac1{q^2}
\log^+\frac{1+e^v}{qR}.
\end{aligned}
\end{equation*}
This is convex by the log-sum-exp inequality, taking a positive
part and a supremum of convex functions. It is nondecreasing and
\(F_d(0)=0\), so \(F_d(v)+F_d(w)\le F_d(v+w)\) for \(v,w\ge0\)
by convexity on \([0,v+w]\). Dropping \(1/h_0\le1\) and adding all
the log ratios on the earlier path gives the bound
\begin{equation*}
\sum_{\substack{d\le Q\\d\ {\rm odd,\ smooth}}}
\frac{F_d(\log d)}{2d} .\tag{2}
\end{equation*}
In particular this does not put all smooth rows at their absolute
maximum.

The descent checker ({\small\ttfamily bridge\_\allowbreak{}descent.py})
computes (2) with the option {\small\ttfamily full=True}. Form the histogram
of \(1/d\) by multiplying each admissible integer by \(v\mid315\).
Use the log indices of \hyperref[doc:bridge_folded_bounds]{the cofactor measure, (3)\,\textsuperscript{\scriptsize\S6}}
and an added index rounding \(\log v\) up on the same grid.
Group consecutive sets of eight indices together. For group \(i\),
\begin{equation*}
\frac{i(1-1/1200)}{32}-.01 \le\log d
\le\frac{(i+1)(1+1/1200)}{32}.
\end{equation*}
The extra .01 covers the rounding of \(v\) and the upper log
table error. Retaining log indices through 104 covers \(d\le Q\).
When adding each medium prime in order, record just the newly
added mass for its largest-prime class. The initial mass has all
medium primes eligible. Use \(\log(d+1)\le\log d+1/d\) with the
two ends of the group, and \(\log R\ge11-.000017\).

For each class the fractional maximum in (2) is bounded by sorting
the upper values divided by lower log weights and taking from the
largest ratios first, allowing a last fractional item. This is the
usual exchange argument for a single linear constraint. Since
\(48\cdot4>186\) and each lower weight exceeds 4, only the first
48 positive rates need be stored. Weights are in millionths and
rates rounded up in units \(10^{-10}\). The final products with the
mass table at scale \(10^{16}\) are divided into three pieces to
keep the operations within signed 64 bits, each rounded up.

\subsection*{\texorpdfstring{2. Passing to unweighted angles}{2. Passing to unweighted angles}}
\pdfbookmark[2]{2. Passing to unweighted angles}{bridge_smooth_bounds-2}
Let \(Z_b^{(20)}\) and \(Z_b^{(T)}\) mean \(Z_b\) with \(V\)
replaced throughout by \(V^{(20)}\) and \(T\), respectively.
We first pay the errors from changing radial weights, leaving a
sum of angular values with coefficients \(W/b\).

\textbf{Direct rows.} For pure integers with at most three generators,
use \(Z_b^{(T)}\) or \(Z_b^{(20)}\). Both are legitimate since
\(315\cdot53^3<e^{20}\). The choice may depend on the exact residue,
and is made before evaluating (1). For \(b=q,sq\), with
\(s\in\mathcal A,\ q\in\mathcal P\), use \(Z_b\). Also allow
\(Z_b\) for the products \(b=rq,\ r,q\in\mathcal P,\ r\le300,\ r\le q\le5500\),
including the squares. In every case \(bL<e^{21}\) and the absolute
row bounds are below 12. The knot tests imply
\(C-B(t)\le1000t^2\), by interpolation and also beyond the last
knot. As \(P_i\ge-8\), the charge from \(-A(tv,\theta_{bv})\)
is at most \(8\min(1,(tv)^2)\). The error for each direct numerator
in (1) is therefore at most
\begin{equation*}
\left(1000+(8+12/600^2)\sum_{v\mid L}v/W\right)
(b/q_0)^2 .
\end{equation*}
The routine {\small\ttfamily direct\_\allowbreak{}error} in the
interval checker ({\small\ttfamily bridge\_\allowbreak{}bounds.py}) sums this
bound times \(W/b\) using \(x\ge37\). For pure products it permits
all orders, and for \(rq\) it drops \(r\le q\). This charge is paid
even if the direct pair refinement of \S{}6 is omitted.

\textbf{Remaining pure rows.} For at least four small generators take
the absolute bound \((\log(bv)+.82)/2\) without the radial weight.
The smooth mass routine ({\small\ttfamily bridge\_\allowbreak{}smooth\_\allowbreak{}weights.py})
uses
\begin{equation*}
H=\prod_{s\in\mathcal A}(1-1/s)^{-1},\qquad
H\sum_{s\in\mathcal A}\frac{\log s}{s-1}
\end{equation*}
for the full mass and log moment before the factor \(W\), then
removes the enumerated products of lengths zero to three. Denote
the remainders by \(h,\tau\). This contributes
\begin{equation*}
\frac W2\left(\tau+h\left(.82+
\sum_{v\mid L}\frac{\log v}{vW}\right)\right).
\end{equation*}
For \(C-B\) and \(-A\) add at most
\(\min(24,8000(b/q_0)^2)\) per numerator, by the same coefficient
bounds and \(-1<B<4,\ C<4\). The routine {\small\ttfamily change} uses the pure
histogram of \textbf{all} lengths for this nonnegative error, including
the missing mass bounded by \(H\) minus the lower table sum. Use the
upper log position in each bin and a lower bound for \(x\).

\textbf{Remaining rows with a medium prime.} We can now charge
\begin{equation*}
\max(Z_b,13/8)\tag{3}
\end{equation*}
per numerator plus a nonnegative boundary cost. Each such \(b\)
is at least \(59^2\) or at least \(11^2\cdot59\), so the upper
table in \S{}3 of the main proof applies. At radial knot \(t_j\)
add \(C-B(t_j)\) to the table bound on \(R_b(t_j)-\max(Z_b,13/8)\).
Interpolate these bounds in squared radius and take the positive
part. Beyond 600 use the final knot. This includes the virtual
smooth rows \(b>Q\).

For precision here are the interval conventions of {\small\ttfamily grid\_\allowbreak{}gap} and
{\small\ttfamily boundary}. In a quarter interval \(x_1-1/4\le x\le x_1\) and
assigned index \(j\) in (3) of the cofactor measure, put
\begin{equation*}
\ell=j(1-1/1200)/256-x_1/2,\qquad
h'=j(1+1/1200)/256-x_1/2+1/8+10^{-7}.
\end{equation*}
By the floor in \(Q\), the squared radius lies between
\(600^2 e^{2(\ell-7)}\) and \(600^2 e^{2(h'-7)}\). Use cells of
width \(1/256\) in this logarithmic coordinate from \(-10\) to 7,
including a cell extending to \(-\infty\) and the constant tail.
The first possible cell is obtained by rounding \(\ell\) down.
The sliding maximum extends over at least
\(32+2(104\cdot256)/1200+256\cdot10^{-7}+1\) steps. To bound a
cell, intersect with every knot interval it meets and use the high
or low end according to the slope. The knot squares and exponential
recurrence are enclosed on both sides at scale \(10^{18}\).
Sum with the upper smooth masses over all indices, even those
paid for directly. The missing mass takes the largest error.

It remains to bound the unweighted sum. In it the direct pairs
\(rq\) can always be increased from \(Z_{rq}\) to (3). We retain
the option of using \(Z_{rq}\) itself.

\subsection*{\texorpdfstring{3. Continuing from an earlier residue}{3. Continuing from an earlier residue}}
\pdfbookmark[2]{3. Continuing from an earlier residue}{bridge_smooth_bounds-3}
For a smooth \(n>1\) whose next eligible medium prime is \(q_i\),
we need
\begin{equation*}
\sum_{j\ge i}\frac{\max(Z_{nq_j},13/8)}{q_j}
\le D_i(n,U_n;X).\tag{4}
\end{equation*}
We use this only for \(nq_i\ge3001\). This estimate applies to
arbitrarily large smooth \(n\), since the congruences use only
\((p,630nq_j)=1\). The right side will depend on \(n,U_n\) only
through an angular cell.

Reflect \(\theta_{nL}=U_n/(630n)\) about \(1/4\) if necessary to
write it as \((k+\eta)/(2L)\), \(0<\eta<1/2\), modulo one. Recall
that the upper table is symmetrized. When \(k\) is even keep the
whole interval of \(\eta\). When \(k\) is odd split it at
\begin{equation*}
(0,2,12,48,160,480,1024)/2048 .
\end{equation*}
This gives \(315\cdot7=2205\) states. For \(q\ge q_i\) use the
same reflection on \(\theta_{nqL}\), since \(q\) is odd. If the
child angle needs one additional reflection to have fractional
coordinate \(0<y<1/2\), it maps under multiplication by \(q\) to
the reflection of the parent. Thus the child's angle
\((k'+y)/(2L)\) has
\begin{equation*}
\begin{array}{c|c|c}
&qy&qk'\pmod L\\\hline
+ &s+\eta&k-s\\
- &s+1-\eta&-1-k-s
\end{array}\tag{5}
\end{equation*}
with integer \(s\ge0\). The crossing table on \(65536\) cells
per integer \(k'\) verifies \(Z_{nq}\le13/8\) at all even \(k'\).
For odd \(k'\) both signs require \(s\equiv1-k\bmod2\). The
congruence in (5) determines \(k'\) uniquely among odd residues
modulo \(2L\).

For each fixed label consisting of a sign and \(s\), the actual
centered inverse \(m\bmod nq\) has \(|m|/n=qy\). Its sign is fixed
by the parent orientation and the row of (5). In particular \(m\)
is independent of \(q\) at this label. With \(\tau=k\) or \(-1-k\)
as in (5) we have
\begin{equation*}
q\mid (pm-1)/n,\qquad
\gcd((pm-1)/n,L)=(k',L)=(\tau-s,L).
\end{equation*}
It follows that for each label
\begin{equation*}
\sum_{\text{primes at label}}\log q
\le X+\log((s+\eta_*)/(\tau-s,L))+.0001,\tag{6}
\end{equation*}
where \(\eta_*\) is the upper endpoint for \(\eta\) or for
\(1-\eta\), respectively. Indeed the primes are distinct and
coprime to \(L\), and \(|pm-1|\le p|m|(1+1/p)\). This estimate
does not require a fixed parity of the actual signed \(m\).

\subsubsection*{\texorpdfstring{A dual inequality}{A dual inequality}}
Suppose prime \(q\) can be given a label \(j\) worth at most
\(v_{qj}\) or an unpriced choice worth at most \(b_q\ge0\).
Let \(w_q\le\log q\) be positive, and suppose the total weight
on label \(j\) is at most \(A_j\). Then for \textbf{any} \(c_j\ge0\)
the entire sum is at most
\begin{equation*}
\sum_j c_j A_j+
\sum_q\max\left(b_q,\ \max_j(v_{qj}-w_qc_j)\right).\tag{7}
\end{equation*}
This follows by adding and subtracting the individual charges
\(w_qc_j\). It applies unchanged to any suffix of the primes.

The continuation checker ({\small\ttfamily bridge\_\allowbreak{}continuation.py})
uses 1536 labels, the two signs for \(0\le s<1536\) of the required
parity. The table {\small\ttfamily matgrid} takes the maximum of \(13/8\) and
the upper angular bound over the intersected \(y\)-cells. At
infeasible choices it may use \(13/8\). The routine {\small\ttfamily fargrid}
starts at \(13/8\), then for each larger entry in an odd angular
cell checks all \(s\ge1536\) meeting that cell after multiplication
by \(q\), recording the maximum by \(s\bmod2\) and
\(qk'+s\bmod L\). Taking the maximum for the two possible residues
in (5) covers every unpriced choice. The \(v_{qj},b_q\) include
division by \(q\), rounded up in units \(2^{-41}\).

Log weights are rounded down in units \(10^{-4}\). In (6) use the
first point of this log grid whose lower exponential bound reaches
\(s+\eta_*\), subtract a lower log of the gcd and add one unit.
The lower exponential table is generated by a downward recurrence
starting at log \(-8\), scaled by 2048. For arguments below the
first entry the endpoint itself is an upper bound on the log.
In {\small\ttfamily rebates} keep the positive differences \(v_{qj}-b_q\)
in descending order. At a check of (7) stop only when the remaining
differences cannot improve the maximum, since \(c_j\ge0\). The
checks marked {\small\ttfamily report} recompute the maxima for every prime, add
the charges on the full label list and accumulate each suffix.
The other iterations only suggest prices. Use the best verified
bound for each suffix and round it up in units \(2^{-26}\).
This gives the table \(D_i\) in (4).

\subsection*{\texorpdfstring{4. Decomposing all smooth products}{4. Decomposing all smooth products}}
\pdfbookmark[2]{4. Decomposing all smooth products}{bridge_smooth_bounds-4}
For this section and the next two, divide the unweighted charge
by \(W\). For a pure product \(n\) with at most three generators
let \(T^*_n\) be a verified choice from \S{}2. For \(n>1\) abbreviate
\(D_i(n,U_n;X)\) to \(D_i(n)\). We retain the following terms
together, using \(s\in\mathcal A\), \(q=q_i\in\mathcal P\).
\begin{equation*}
\begin{aligned}
\mathcal L={}&T^*_1+\sum_s T^*_s/s\\
&+\sum_{\substack{n\ {\rm pure}\\2\ {\rm or}\ 3\ {\rm generators}}}
\frac{T^*_n+D_1(n)}n\\
&+\sum_i\frac1q
\left(Z_q+D_i(q)+\sum_s\frac{Z_{sq}+D_i(sq)}s\right).
\end{aligned}\tag{8}
\end{equation*}
The remaining pure products have been charged in \S{}2. For the other
remaining terms use \(D_i^{\max}\), the maximum over states, as follows.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
A product with one medium prime has that prime removed. If the
remaining \(n\) is 1 or \(s\), the product is explicitly present
in (8). If \(n\) has two or three small generators, the sum is in
\(D_1(n)\). For four or more use \(hD_1^{\max}\) with \(h\) as in \S{}2.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
From a product with at least two medium primes remove one occurrence
of the largest. If the remaining integer is \(n\) and its largest
prime is \(q_i\), the removed prime ranges over the suffix beginning
at \(i\), \textbf{including} \(q_i\). When \(n=q_i\) or \(sq_i\) the
corresponding sum has been included in (8). For all other \(n\)
use \(D_i^{\max}\) with total weight
\begin{equation*}
\frac1{q_i-1}H\prod_{j<i}(1-1/q_j)^{-1}
-\frac{1+\sum_s1/s}{q_i} .\tag{9}
\end{equation*}
The first term enumerates every \(n\) with that largest medium
prime, including repetitions.

This enumeration is unique. The cases using (4) satisfy its size
hypothesis. The routine {\small\ttfamily tails} of the smooth mass checker already
includes \(W\) in the weights (9) and \(Wh\) in the first entry.
It generates the product by adding the old upper bound divided by
\(q_i-1\), rounded up, so each added increment is itself an upper
bound for the corresponding class.

\subsubsection*{\texorpdfstring{A first estimate for all roots}{A first estimate for all roots}}
The initial checker ({\small\ttfamily bridge\_\allowbreak{}screen.py}) takes
\(T^*_1\) directly and maximizes each \(T^*_s,T^*_{st}\) separately
over all lifts of \(u\). For pure triples take the absolute log
bound. Use \(D_i^{\max}\) for the continuation terms of (8).
For the remaining sum use the upper envelope at \(\theta_{qL}\)
of
\begin{equation*}
Z_q+\sum_{s\in\mathcal A} Z_{sq}/s .\tag{10}
\end{equation*}
In each cell of a grid with \(630\cdot8192\) cells take the upper
bound for \(Z_q\), and for each \(s\) the maximum over its \(s\)
inverse images under multiplication by \(s\). The row crossing
cutoff is 59 for \(q<1201\) and 1201 thereafter. This covers
all lifts regardless of the residue at \(s\).

For each \(q\) enumerate its centered inverse \(t\), which determines
\(U_q\) given \(u\). Use (7) with the envelope values divided by
\(q\). Price the labels \(0<|t|\le768\) with
\begin{equation*}
\sum_{\text{primes at }t}\log q
\le X+\log|t|-\log((u-t,630))+.0001 .
\end{equation*}
This follows by divisibility of \(pt-1\) as in (6). The checker
uses the lower log table for \(|t|\) plus two mesh units, one for
rounding and one for the small additive error, and takes the
maximum of zero and all omitted values as the unpriced choice.
This estimate often suffices.

\subsection*{\texorpdfstring{5. A joint inequality for the lifts}{5. A joint inequality for the lifts}}
\pdfbookmark[2]{5. A joint inequality for the lifts}{bridge_smooth_bounds-5}
For roots where the first estimate is insufficient, use the
residue tables ({\small\ttfamily bridge\_\allowbreak{}star\_\allowbreak{}rows.py}). The
variables are
\begin{equation*}
\begin{aligned}
\sigma_s&\in\{j:0\le j<s,\ (u+630j,s)=1\},& U_s&=u+630\sigma_s,\\
t_q&\in\{\pm1,\ldots,\pm(q-1)/2\},& pt_q&\equiv1\bmod q .
\end{aligned}
\end{equation*}
This choice of the small variables keeps the extra powers at
\(25,27,49\), even though their primes divide 630.

\subsubsection*{\texorpdfstring{Tables for the objective}{Tables for the objective}}
Enumerate the pure products \(n\) of lengths one to three, without
ordering their factors, and all \(U_n=u+630j,\ 0\le j<n,\ (U_n,n)=1\).
At that lift compute an upper bound for
\begin{equation*}
\big(T_n^*+{\bf1}_{n\ {\rm not\ a\ single\ generator}}
D_1(n)\big)/n.
\end{equation*}
Use either the direct signed recursion or the upper angular table
at cap \(20.82\) when \(n\ge3001\). If a product contains just
one distinct generator \(s\), maximize over all lifts with
\(j\bmod s=\sigma_s\), giving a function of one variable. If there
are two distinct generators \(s,t\), keep both variables and
maximize over the remaining lifts. For three distinct generators
give one third to each of the three unordered pairs, with the
maximum for that pair over the third variable. This only increases
the upper bound at every actual assignment. Write the resulting
sums as \(A_s(\sigma_s)\) and \(A_{st}(\sigma_s,\sigma_t)\), \(s<t\).

For each medium prime \(q=q_i\), the variable \(t_q\) determines the
lift at \(q\). Together with \(U_s\) it determines the lift at \(sq\)
by the Chinese remainder theorem. Form tables for
\begin{equation*}
B_q(t_q)=Z_q+D_i(q),\qquad
B_{sq}(\sigma_s,t_q)=(Z_{sq}+D_i(sq))/s .
\end{equation*}
Here and below equality with a table allows upward rounding and
upper bounds for each \(Z\). Use the direct capped row recursion
for \(n<3001\) and the upper table on \(630\cdot2^{17}\) cells
otherwise. The two tables are added before division by \(q\).

One may group a set of \(t_q\)'s into a single extra choice. In the
computation these choices come only from \(q\ge1201\), with
\(|t_q|>10\). Use the maximum of the envelope (10) over the
group plus \((1+\sum_s1/s)D_i^{\max}\) as its \(B_q\), and zero
for all its \(B_{sq}\). Thus the sum of the tables covers every
member of the group simultaneously for every choice of small
variables. Thresholds for forming these groups affect only the
speed and strength of the estimate.

\subsubsection*{\texorpdfstring{Divisibility inequalities}{Divisibility inequalities}}
Take every signed integer \(m\) with \(1\le |m|\le192\). Define
\begin{equation*}
g_m=(u-m,630),\qquad e_{sm}=\gcd((U_s-m)/g_m,s).
\end{equation*}
Then
\begin{equation*}
\sum_s\log e_{sm}
+\sum_{q:\ t_q\equiv m\bmod q}\log q
\le X+\log|m|-\log g_m+10^{-6}=:H_m .\tag{11}
\end{equation*}
Indeed \(g_m e_{sm}\mid630s\) and \(g_m e_{sm}\mid U_s-m\),
so \(g_m e_{sm}\mid pm-1\). The \(s\)'s are pairwise coprime
and coprime to all medium primes. Thus the product of all the
\(e_{sm}\) and the indicated primes divides \((pm-1)/g_m\).
Use \(p\ge e^{37}\) for the additive error. For a grouped choice
at \(q\) ignore its contribution on the left. For a single choice
use every matching \(m\), including coincidences modulo small \(q\).

\subsubsection*{\texorpdfstring{Separating the variables}{Separating the variables}}
Choose nonnegative \(\lambda_m\) for (11). Choose arbitrary real
functions \(f_{st}(\sigma_s)\) and \(f_{sq}(\sigma_s)\) for the
two types of pair entries. Use
\begin{equation*}
\begin{aligned}
A_{st}(\sigma,\tau)&\le f_{st}(\sigma)+
\max_\alpha(A_{st}(\alpha,\tau)-f_{st}(\alpha)),\\
B_{sq}(\sigma,t)&\le f_{sq}(\sigma)+
\max_\alpha(B_{sq}(\alpha,t)-f_{sq}(\alpha)).
\end{aligned}\tag{12}
\end{equation*}
Put each term with its one remaining variable, keeping the factors
\(1/q\) in the second line. Add
\(\sum_m\lambda_m H_m\) and subtract the left sides of (11)
with those same multipliers. In particular at the \(q\)-variable
the resulting function before division by \(q\) is
\begin{equation*}
b_q(t)=B_q(t)+\sum_s\max_\alpha
(B_{sq}(\alpha,t)-f_{sq}(\alpha))
-q(\log q)\sum_{m\equiv t\bmod q}\lambda_m,\tag{13}
\end{equation*}
with zero last term at a grouped choice. Write \(a_s(\sigma)\)
for the corresponding functions at the small variables. We obtain
\begin{equation*}
\mathcal L\le T_1^*+\sum_m\lambda_m H_m
+\sum_s\max_\sigma a_s(\sigma)+\sum_q\max_t b_q(t)/q.\tag{14}
\end{equation*}
The right side only needs independent maxima.

The search routine ({\small\ttfamily bridge\_\allowbreak{}search.py})
proposes the prices and functions in (12), then rounds them to
units \(1/P\), \(P=2^{28}\). The
integer verifier ({\small\ttfamily bridge\_\allowbreak{}dual.py}) checks their
ranges and recomputes (11)--(14) from the integer tables. In (11)
use upper bounds for the right side and lower bounds on the left.
In (13) round the penalties down, so the resulting \(b_q\) are
upper bounds. The row tables use \(P\) for single-variable values
and for small pairs, and \(2^{15}\) for small-medium entries.
The integral arithmetic uses a common scale \(P\) before rounding
up the divisions by the medium primes. The floating-point search
has no role in the inequalities.

\subsection*{\texorpdfstring{6. Combining two medium primes}{6. Combining two medium primes}}
\pdfbookmark[2]{6. Combining two medium primes}{bridge_smooth_bounds-6}
A further deduction is useful for some of the hardest intervals.
It applies to the bound (14) on the charge \textbf{before} increasing
the option \(Z_{rq}\) of \S{}2 to (3). At a medium variable define
\begin{equation*}
S_q(t)=\min(10,\ \max_{t'}b_q(t')-b_q(t)).
\end{equation*}
Use the verifier's rounded scores in both places. Every member
of a grouped choice inherits its score. At any actual assignment
the sum of \(S_q(t_q)/q\) is available as slack in (14), by the
last maximization alone.

Fix cutoffs \(R_1\le300,\ R_2\le5500\) with \(R_1<R_2\), and
take \(r=q_i\le R_1\). The calculation uses only cutoffs with
all choices at these \(r\) kept separately. Let \(j\) be the
index of the first medium prime above \(R_2\). The term \(D_i(r)\)
in \(B_r\) bounds the following contribution before division by \(r\),
\begin{equation*}
A_r=\frac{Z_{r^2}}r+
\sum_{r<q\le R_2}\frac{Z_{rq}}q+
\sum_{q>R_2}\frac{\max(Z_{rq},13/8)}q ,
\end{equation*}
where the sums range over medium primes. In particular
\(D_i(r)-A_r\ge0\). This difference is available \textbf{in addition}
to the slack in (13), since \(D_i(r)\) was used at the actual
assignment before the maximization. Each product here has a
unique smaller prime, or is a square.

Choose \(\lambda,\mu_r\ge0\) such that at every medium prime \(q\)
\begin{equation*}
{\bf1}_{q\le R_1}\mu_q+
\lambda\sum_{\substack{r\le R_1\\r<q}}1/r
\le1.\tag{15}
\end{equation*}
For each \(t_r\) let \(V_r\) be an upper bound for \(Z_{r^2}/r\)
and \(P_r\) one for
\begin{equation*}
\sum_{r<q\le R_2}
\frac{Z_{rq}-\lambda S_q(t_q)}q .\tag{16}
\end{equation*}
Then we may deduct from (14)
\begin{equation*}
\sum_{r\le R_1}\frac1r\min_{t_r}
\left\{\mu_r S_r(t_r)+
\big(D_i(r)-D_j(r)-V_r-P_r\big)_+\right\}.\tag{17}
\end{equation*}
Indeed the available slack for each \(r\), before division by \(r\),
includes \(D_i(r)-A_r+\lambda\sum_{r<q\le R_2} S_q(t_q)/q\).
It is nonnegative, and is at least the expression inside the
positive part by (4) and (16). Condition (15) prevents reuse of
slack. This proves (17), including when no pair improvement is used
for some choices.

\subsubsection*{\texorpdfstring{Verifying the local bounds}{Verifying the local bounds}}
The pair checker ({\small\ttfamily bridge\_\allowbreak{}links.py}) uses the
maximum over the \(r\) lifts of \(U_r\) at \(r^2\) to obtain
\(V_r\). For (16) write the centered inverse modulo \(rq\) as
\(m=t_r+rl\), \(-q/2<l<q/2\). Necessarily \(q\nmid m\). The angle
and \(q\)-residue are exact at each such label. Namely,
\begin{equation*}
U_{rq}\equiv m+rq\left(\frac{U_r-m}r q^{-1}\bmod630\right)
\pmod{630rq},\qquad t_q\equiv m\bmod q .
\end{equation*}
Use the upper angular table since \(rq\ge59^2\). For each fixed \(l\)
the selected primes divide \((pm-1)/r\), which is also divisible by
\(\gcd((U_r-m)/r,630)\). Thus their total log weight is at most
\begin{equation*}
X+\log(|m|/r)-\log\gcd((U_r-m)/r,630)+.0001 .
\end{equation*}
Price the first 1536 labels in order \(0,-1,1,-2,2,\ldots\)
by (7), with the values from (16) rounded up. Bound every omitted
choice by the maximum over the omitted values and zero.
Use the exponential table of \S{}3 after rounding \(|m|/r\)
up on mesh \(1/2048\). The extra .0001 covers the numerator
correction. This proves a uniform upper bound \(P_r\) for the
given \(t_r\).

The numbers \(\lambda,\mu_r\) are rounded down in millionths with
(15) verified by exact fractions. The checker rounds down both
the penalty used in (16) and the reserved portion \(\mu_r S_r\).
For a lower bound on the minimum in (17) it may also cap that
minimum at 1. In order of increasing \(S_r\), the search can
stop when \(\mu_r S_r\) alone reaches the current minimum.
No omitted residue can lower the result.

Finally restore the factor \(W\) in \S{}\S{}4--6. A bound (14) computed at
\(X\) remains valid at any smaller \(X'\) in the range, keeping
the same continuation tables, prices, scores and (17) and reducing
the cost by \(W(X-X')\sum_m\lambda_m\). This uses only the explicit
linear term in (11). All other upper bounds computed with \(X\)
still hold and (15) is unchanged.

\chapterhead{8}{Starting the signed prefix at smaller primes}{bridge_start}{The initial prime calculation}
\setlength{\parskip}{3.3pt plus 1.0pt minus 1.0pt}
For the initial part of the proof of BBMXZ Conjecture 1.1 we give
a single checker ({\small\ttfamily bridge\_\allowbreak{}start.py}) for
\begin{equation*}
5<p\le\lfloor e^{24}\rfloor=26\,489\,122\,129,\qquad p\text{ prime}.
\end{equation*}
The bound proved here is \(G>.001\).
The calculation uses no archive of values of \(S\). The direct integer calculation
ends at \(1\,202\,604=\lfloor e^{14}\rfloor\). For all subsequent
primes we keep an initial segment of the signed cotangent rows.
Use the notation of \hyperref[doc:bridge_common]{the common identities\,\textsuperscript{\scriptsize\S2}} for
\(x=\log p,\ G=\pi^2 S(p)/(8p)\), the Euclidean kernel \(J\),
the rows \(T_a\) and their signed prefixes.

\subsection*{\texorpdfstring{1. Direct evaluation}{1. Direct evaluation}}
\pdfbookmark[2]{1. Direct evaluation}{bridge_start-1}
For odd \(a\) coprime to \(k\) put
\begin{equation*}
F(k,a)=\sum_{j=1}^{k-1}(-1)^{\lfloor aj/k\rfloor}.
\end{equation*}
Changing \(h\) to \(p-a\) in the definition
\(S(p)=\sum_{1\le h,j<p}(-1)^{j+1+\lfloor hj/p\rfloor}\)
gives the summand of \(F(p,a)\), since \(p\nmid aj\).
Even \(a\) cancel under \(j\mapsto p-j\). Thus it suffices to add
\(F(p,a)\) for \(a=1,3,\ldots,p-2\).

Reduce \(a\) modulo \(2k\), changing sign on replacing the residue
by its negative to put it in \([1,k]\). This is valid for \(k>1\)
by coprimality. With \(k=qa+r,\ 0<r<a\), we have
\begin{equation*}
F(k,a)=q+F(r,a).
\end{equation*}
Indeed expanding the sign by its successive jumps gives
\begin{equation*}
F(k,a)=k-1-2\sum_{i=1}^{a-1}(-1)^i\lfloor ki/a\rfloor .
\end{equation*}
The term \(k-1\) from each jump cancels in the alternating sum
over \(i\) since \(a\) is odd. On subtracting the expression
for \(F(r,a)\), use \(\sum_{i=1}^{a-1}(-1)^i i=(a-1)/2\).
If \(r=0\) then \(a=1\) after reduction, and the answer is
\(k-1\). Also \(F(1,a)=0\).

The program tabulates \(F(r,a)\) for odd \(a\le1023,\ 0<r<a\)
and uses the entry \(-1\) at \(r=0\). See
the integer recurrence ({\small\ttfamily image\_\allowbreak{}residual\_\allowbreak{}prime\_\allowbreak{}corpus.py})
and the lookup routine ({\small\ttfamily extend\_\allowbreak{}prime\_\allowbreak{}verification.py}).
Even when making unused entries at non-coprime arguments, reduction
preserves oddness and cannot give zero. After reduction, the sum
of the absolute contributions is at most \(k\) by induction, using
\(q+r\le k\). Thus the table fits signed 16 bits. The entire sum
for a prime and every partial sum have magnitude below \(p^2\).
Even \(1000p^2\) is below \(2^{63}\) on this interval.
The final integer test \(1000S(p)>p\) implies \(G>.001\), since
\(\pi^2>8\). As a separate check, the first 28
prime inputs are evaluated row by row also from the defining
floor sum.

\subsection*{\texorpdfstring{2. Bound on the remaining primes}{2. Bound on the remaining primes}}
\pdfbookmark[2]{2. Bound on the remaining primes}{bridge_start-2}
On \(x_0\le x\le X\) use the following choices, with
\(Q=\lfloor\sqrt p\,e^d\rfloor\).

\begin{center}
\small\setlength{\tabcolsep}{8pt}\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}rrrr@{}}\toprule
\textsf{\bfseries \(x_0\)} & \textsf{\bfseries \(X\)} & \textsf{\bfseries \(d\)} & \textsf{\bfseries \(Q_0\)}\\ \midrule
14 & 16 & 2.5 & 13000\\
16 & 18 & 3.5 & 90000\\
18 & 24 & 4 & 400000\\
\bottomrule\end{tabular}\end{center}

In all cases \(Q\ge Q_0\), \(p/Q\ge80\) and \(Q\le e^{16}\).

Use \hyperref[doc:bridge_fourier]{the short Fourier estimate\,\textsuperscript{\scriptsize\S3}}
(1), with the first choice \(D=HC\) in its notation.
Here is why this form holds at the smaller endpoints. The
absolute sums needed in that proof are bounded by
\begin{equation*}
H=.654+X/2,\qquad T=.251+X/4-d/2.
\end{equation*}
For \(T\), integrate \(1/t\) by the midpoint bound on the intervals
of radius one about the odd indices greater than \(Q\). The first
interval starts at or above \(Q\). Thus the logarithmic part is
at most \(\tfrac12\log(p/Q)\). Use \(Q\ge Q_0\),
\(\log(\sqrt p\,e^d/Q)\le 1/Q\) and
\begin{equation*}
\frac{(Q_0+1)^2}{4Q_0^2}+\frac1{2(Q_0-1)}<.251.
\end{equation*}
The completion constants of \S{}\S{}4--5 there require only \(p/Q\ge80\).
The estimate \(D=HC\) is obtained directly by summing the cosine
bound in absolute value. The frequencies \(2^i\), \(2\le i\le16\),
used as the two Vaaler parameters are below \(p\). Thus we can
use the indicated formula, with \((1+1/Q_0)e^{-d}\) as upper
bound for \(\sqrt p/Q\). The function {\small\ttfamily completion} evaluates this
error \(E_F\).

In the positive sum of initial edges use just \(a\le4095\), with
\(p\ge1\,202\,604,\ Q\ge13000\). The checker verifies
\begin{equation*}
\frac12\sum_{\substack{a\le4095\\a\ {\rm odd}}}
(a^{-2}-13000^{-2})
(x-\log a+.818(1-a/1202604))>.6167x+.295
\end{equation*}
by comparing the slope and intercept separately. All these terms
were positive before replacing the lower bounds.

For even \(A\le8192\), let \(U_A(p)=\sum_{a\le A,\ a\ {\rm odd}}T_a/a\).
Take \(B=2.193,\ B'=B+.019,\ K=28\), and set
\begin{equation*}
\begin{aligned}
E_A&=\frac{(\log A+.82)A^2}{8Q_0^2},\\
m_A(x_0)&=\tfrac12(x_0/2+d-\log A)-\tfrac14
+\frac1{2Q_0}+\frac{A^2}{4Q_0^2}.
\end{aligned}
\end{equation*}
Changing \(W_Q(a)\) to \(1/a\) in the prefix costs at most \(E_A\)
by \hyperref[doc:bridge_common]{the common identities\,\textsuperscript{\scriptsize\S2}}, (3), and
\(\sum_{a\le A,\ a\ {\rm odd}}a=A^2/4\). On the remaining odd
rows, midpoint integration out to \(Q+1\) and
\(\sum_{a\le Q,\ a\ {\rm odd}}a=\lceil Q/2\rceil^2\) give
\(\sum_{A<a\le Q}W_Q(a)\le m_A(x)\). We pay \(B'\) on these
rows plus the excess, with the latter estimated with weight \(1/a\).
The result is
\begin{equation*}
G>.6167x_0+.295-E_F-E_A-B'm_A(x_0)-E_s-E_n-E_t-U_A(p).\tag{1}
\end{equation*}
Here \(.6167-B'/4>0\). The three remaining charges use the common
upper parameters 24 for the log of \(p\) and 16 for the log of
\(Q\). For \(P^+(a)\le e^4\), where \(P^+\) denotes the largest
prime factor, use
\begin{equation*}
E_s=\sum_{\substack{A<a\le e^{16},\ a\ {\rm odd}\\P^+(a)\le e^4}}
\frac1a\left(\frac{\log a+.82}{2}-B\right)_+ .
\end{equation*}
This is bounded by {\small\ttfamily smooth(A,16)} in
the tail routines ({\small\ttfamily prefix\_\allowbreak{}tail.py}).
It enumerates the products of the fifteen odd primes through 53
in turn, allowing arbitrary multiplicities up to the cutoff and
rounding each \(\log a\) up on the grid of step \(1/20\).

\subsection*{\texorpdfstring{3. Allocation along a path}{3. Allocation along a path}}
\pdfbookmark[2]{3. Allocation along a path}{bridge_start-3}
On all other rows \(a>A\), follow the path of
\hyperref[doc:bridge_common]{the common identities, \S{}\S{}3--4\,\textsuperscript{\scriptsize\S2}}.
For odd \(h\ge3\) put
\begin{equation*}
f(h)=\max\{(4.3+\log(h/3))/h,\ 2B-.82-\log h\},
\qquad \alpha_h=hf(h).
\end{equation*}
In the sum for \(2T_a\) allow \(f(h)-f(k)\ge0\) on each edge
\((k,h)\) with \(h\ge3\). These allocations telescope to at
most \(f(k_*)\) where \((k_*,1)\) is the terminal edge.

Write \(z=k/h\). Only an adverse edge can exceed its allocation.
If \(f(k)\) uses its second branch we have allowed at least
\(\log z\), enough since
\(J(z)\le\log z+.82(1-z^{-2})\le2.64\log z\).
Otherwise \(kf(k)\le\alpha_h+\log z\), so the remaining excess
is bounded by \(D_h(z)_+/h\), where
\begin{equation*}
D_h(z)=\log z+.82(1-z^{-2})-\alpha_h+
(\alpha_h+\log z)/z .
\end{equation*}
With the edge label \(m=\delta U\), put \(Y=a/(h|m|)\) and take
\(\eta_h=.005\) for \(3\le h\le23\), \(\eta_h=.11\) for \(h\ge25\).
We claim
\begin{equation*}
D_h(z)_+\le \log^+(\eta_hY/h).\tag{2}
\end{equation*}
Indeed \(z^2D_h'(z)=z+1.64/z+1-\alpha_h-\log z\) is strictly
convex, negative at 1 and eventually positive, so \(D_h\)
decreases from zero then increases. For \(v=\log(h/\eta_h)\)
we have
\begin{equation*}
\alpha_h-.82-v\ge(1+\alpha_h+v)\eta_h/h.
\end{equation*}
The checker uses the second branch as a lower bound for
\(\alpha_h/h\) through 23 and the first at 25. For the first
branch the left side is constant from 25 and the right side
decreases. The inequality is preserved on increasing \(\alpha_h\).
Hence for \(y\ge h/\eta_h\)
\begin{equation*}
\begin{aligned}
D_h(1+y)&\le\log y+.82-\alpha_h+(1+\alpha_h+\log y)/y\\
&\le\log(y\eta_h/h).
\end{aligned}
\end{equation*}
Here \((\alpha_h+\log z)/z\) is decreasing. Taking
\(y=\max(Y,h/\eta_h)\) and using \(1<z<1+Y\) proves (2).

At the terminal edge, a favorable sign costs at most \(B\)
including the allocation divided by two. So does the adverse sign
when the second branch of \(f(k_*)\) is used. Otherwise the
adverse cost is bounded by
\begin{equation*}
C(k_*)=\tfrac12\left(\log k_*+.82(1-k_*^{-2})+
(4.3+\log(k_*/3))/k_*\right).
\end{equation*}
This increases on \([3,\infty)\), since twice the derivative
times \(k_*^2\) is \(k_*+1.64/k_*+1-4.3-\log(k_*/3)\),
positive at 3 and increasing. Also \(C(28)<B\) and
\(C(t)-\tfrac12\log t\) decreases beyond 28.
With \(Y=a/|m|\) at this edge, \(k_*<1+Y\). If \(k_*>28\),
then \(Y>27\) and \(\tfrac12\log(k_*/Y)<.019\).
Thus the terminal cost is covered by \(B'+Z_a\), where
\begin{equation*}
Z_a=\tfrac12{\bf1}_{\rm adverse}\log^+(Y/28).
\end{equation*}
The bound \(E_t\) for \(\sum_{a>A}Z_a/a\) on the nonsmooth rows
is given in \S{}5 below, using {\small\ttfamily terminal(A,24,16)}.

\subsection*{\texorpdfstring{4. Paying for (2)}{4. Paying for (2)}}
\pdfbookmark[2]{4. Paying for (2)}{bridge_start-4}
Write \(a=dq,\ q=P^+(a)>e^4,\ d\le e^{12}\). For each adverse
edge with \(h\ge3\) let \(\xi=|m|/d\). Use
\begin{equation*}
\log^+(\eta_hY/h)
\le\log^+(Y/(2q))+
\log^+\frac{\eta_hq}{h^2\max(\xi,1/(2h))}.
\end{equation*}
The first term descends by \hyperref[doc:bridge_common]{the common identities, \S{}\S{}6--7\,\textsuperscript{\scriptsize\S2}},
as in (8) there. For \(g=1\) the descended edge has \(h_0=h\ge3\),
so we retain \(1/h_0\le1/3\). For \(g=q\) use the reciprocal
squares as before. Thus if \(l\) is a lower bound on \(\log q\)
for this \(d\), use the total
\begin{equation*}
\frac{\log d}{2d}\left(\frac{8}{le^l}
+\frac1{e^l-1}\right).
\end{equation*}
For \(d=1\) it is zero. For other \(d\) take the maximum of
4 and the lower bounds for \(\log P^+(d)\) and \(\log(A/d)\)
on the same grid as in the terminal estimate. Omit empty ranges.
The price and mass are rounded up at scale \(10^{12}\).

For the second term fix \(d,h,m\). All corresponding primes
divide \(N=|pm-h|/d\), with \(0<N<pq\) for every such prime
because \(|m|<a/2\) and \(h<a<p\). Applying this to the smallest
prime gives \(\sum_q\log q/(24+\log q)\le1\). Consequently
\(\sum_q\log^+(cq)/q\le 7c/e\) by \(\log q>4\) and the maximum
of \(\log^+(ct)/t\).
On the two progressions of distances in \S{}7 there, the initial
pair costs at most \(2h+2\) in clamped reciprocal distances.
For the remaining pairs, convexity gives at most
\(1/(2i)+1/(2i+1)\), \(i\ge1\). Only \(2i<.11e^{16}/9\)
can contribute, so their sum is at most 16 by integration.
The odd harmonic mass through \(e^{12}\) is at most 6.64.
Taking account of \(1/(2h)\), the second term therefore costs
at most
\begin{equation*}
\frac{6.64\cdot7}{2e}(2S_2+18S_3),\quad
S_2=.005\cdot.234+\frac{.11}{48},\quad
S_3=.005\cdot.052+\frac{.11}{4\cdot24^2}.
\end{equation*}
Here \(S_j\) bounds \(\sum_{h\ge3,\ h\ {\rm odd}}\eta_h/h^j\)
by summing the unweighted series through 99 and using midpoint
integration for its tail and for \(h\ge25\). Both charges together
are \(E_n\), evaluated by {\small\ttfamily nonterminal(A)}.

\subsection*{\texorpdfstring{5. The terminal charge}{5. The terminal charge}}
\pdfbookmark[2]{5. The terminal charge}{bridge_start-5}
Again write \(a=dq,\ q=P^+(a)>e^4\), \(a>A\). To avoid
underestimating the sum of \(Z_a/a\) when the contribution is
concentrated at the first possible inverse labels, keep these
labels separate. For fixed \(d\) take \(4\le l\le\log q\le r\le16\)
incorporating \(q>A/d,\ q\ge P^+(d),\ q\le e^{16}/d\). Skip
empty intervals. Put \(V=24+.000001,\ \xi=|m|/d\). The primes
at a fixed adverse label divide the nonzero integer \((pm-1)/d\),
so their log sum is at most \(V+\log\xi\), using
\(\log(1+1/p)<.000001\). Before the factor \(1/d\) their charge
is therefore at most
\begin{equation*}
\sup_{l\le t\le r}
\frac{(V+\log\xi)(t-\log K-\log\xi)_+}{2te^t}.
\end{equation*}
Take directed bounds \(k_0\le\log K\le k_1\) and
\(h(t)=1+(V-k_0)/t\). A decreasing convex majorant is
\begin{equation*}
\psi(\xi)=\sup_{l\le t\le r}
\frac{h(t)}{2e^t}\log^+\frac{e^t}{K\xi},
\end{equation*}
since \(\log\xi<t-\log K\) for any nonzero contribution.
Its integral is bounded by
\begin{equation*}
I=\frac{h(l)}{2K}+\frac{r-l+(V-k_0)\log(r/l)}{2eK}.
\end{equation*}
Indeed in the variable \(\log\xi\), the integrand for
\(d\log\xi\) is the upper envelope of translates of
\(w\log^+(1/(Kw))/2\), \(w=\xi e^{-t}\), weighted by \(h(t)\).
The unweighted function is unimodal, of integral \(1/(2K)\)
against \(d\log w\) and peak \(1/(2eK)\). Taking the supremum
for \(l\le t\le v\) extends each nonempty positive superlevel
interval by \(v-l\). For the weighted supremum write \(h\) as
the integral of its superlevel indicators and move the supremum
inside. The resulting bound is \(h(l)/(2K)+
\int_l^r h(t)\,dt/(2eK)=I\).

At \(d=1\) the possible distances are distinct positive integers.
Use \(I\) by monotonicity. Otherwise the two signs give two
progressions of step two, as in \hyperref[doc:bridge_common]{the common identities, \S{}7\,\textsuperscript{\scriptsize\S2}},
with \(pm\equiv1\bmod d\). All except their first terms exceed
two. Midpoint integration with radius one on each progression
bounds the sum over those later terms by
\begin{equation*}
\int_1^\infty\psi(\xi)\,d\xi
\le I-\frac{h(l)(1+l-k_1)}{2e^l},
\end{equation*}
using just the term \(t=l\) for the integral up to one.

Both first distances are at least \(1/d\), and at least one is
\(\ge1/2\). Thus for \(s=-\log\xi\) use the respective upper
bounds \(z=\overline{\log d}\) and \(z=.694\). For fixed \(t\)
the maximum of \((V-s)(t-k_0+s)_+\) on \(s\le z\) occurs at
\(\min(z,(V-t+k_0)/2)\), which is at least .694. For any such
\(s\) with \(.694\le s<V\), dividing by \(te^t\) gives a
decreasing function of \(t\ge4\), since \(t-k_0+s>1\).
Consequently for \(d>1\) we may charge, before division by \(d\),
\begin{equation*}
\begin{aligned}
&I+e^{-l}\left(P(\overline{\log d})+P(.694)
-h(l)(1+l-k_1)/2\right)_+,\\
&P(z)=\frac{(V-\alpha)(l-k_0+\alpha)}{2l},\qquad
\alpha=\min(z,(V-l+k_0)/2).
\end{aligned}
\end{equation*}

The routine {\small\ttfamily terminal} multiplies these bounds by \(1/d\) and
adds them. For \(d>1\) use classes for \(\log d,\log P^+(d)\)
with mesh \(1/20\). Take the upper endpoint for \(\overline{\log d}\),
the maximum of 4 and the lower bounds for \(\log P^+(d),\log(A/d)\)
for \(l\), and 16 minus the lower bound for \(\log d\) for \(r\).
The floors of exponentials used both here and in the interval
endpoints are verified by Taylor expansion of \(e^{1/20}\)
through degree 54, rounding both ways at scale \(10^{50}\)
and checking equality of all required integer parts under
directed multiplication. Prices and masses round upwards in
units \(10^{-12}\).

\subsection*{\texorpdfstring{6. Integer comparison}{6. Integer comparison}}
\pdfbookmark[2]{6. Integer comparison}{bridge_start-6}
The signed prefix sieve ({\small\ttfamily prefix\_\allowbreak{}screen.py})
builds an upper score for \(2^{23}T_a(2n+1)/a\) at each
\(n\bmod a\). At scale \(2^{30}\) start with \(T_1=0\) and use
for \(r<a\) odd
\begin{equation*}
T_a(r)=T_r(a)-J(a/r)/(2r),\qquad
T_a(-r)=T_r(-a)+J(a/r)/(2r).
\end{equation*}
The entry at \(r=a\) is zero. Use the lower kernel in the first
formula and the upper in the second, by \hyperref[doc:bridge_common]{the common estimates, \S{}5\,\textsuperscript{\scriptsize\S2}}.
All divisions of signed scores round upwards. The raw integers
are checked in magnitude below \(64\cdot2^{30}\), and then
divided by \(2^7a\) for the upper score. The sum of the maximum
absolute scores per row is verified below \(2^{31}\), so all
partial sums fit signed 32 bits. Rows whose periods divide a
common multiple can be added after repetition. The checker
verifies the resulting partition into groups.

The segmented sieve visits every \(n\) with \(p=2n+1\) in the
specified interval. For each odd prime \(q\) through
\(\sqrt{\lfloor e^{24}\rfloor}\) it removes
\(n\equiv(q-1)/2\bmod q\). All candidates are larger than the
sieving primes. For a table of period \(a\le65536\), block size
\(2^{18}\) and block origin \(n_0\), put \(z=(n_0\bmod a)+n-n_0\).
The computation of the remainder uses
\begin{equation*}
\lfloor z/a\rfloor
=\lfloor z\lceil2^{38}/a\rceil/2^{38}\rfloor,
\end{equation*}
which is exact since \(za<2^{38}\). The product fits signed
64 bits. The five
prefix lengths are \(512,1024,2048,4096,8192\). At each step
the cutoff is the floor of \(2^{23}\) times the right side of
(1) with \(U_A(p)\) removed and .001 subtracted. An integer
upper score at most the cutoff gives \(G>.001\) by the strict
inequality in (1). The program
checks each prime count separately using the floor-quotient
recursion. Its block size is \(2^{18}\). The only prime count
needed for validity is the complete enumeration by the sieve.

Run from \texttt{numerical/} in 64-bit Python with NumPy, Numba and SymPy
and with assertions enabled.

\begingroup\footnotesize\begin{verbatim}
python -B -u experiments/codex/bridge_start.py --threads 13
\end{verbatim}\endgroup

The options {\small\ttfamily --part exact} and {\small\ttfamily --part signed} separate the two
computations. In the signed calculation the counts remaining
after each successive test were as follows.

\begin{center}
\footnotesize\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}rrrrrrr@{}}\toprule
\textsf{\bfseries Excluded through} & \textsf{\bfseries Primes} & \textsf{\bfseries After 512} & \textsf{\bfseries After 1024} & \textsf{\bfseries After 2048} & \textsf{\bfseries After 4096} & \textsf{\bfseries After 8192}\\ \midrule
1,202,604 & 502224 & 401420 & 162396 & 14274 & 106 & 0\\
8,886,110 & 3281845 & 1682787 & 302170 & 3225 & 0 & 0\\
65,659,969 & 1150229658 & 648567286 & 138055206 & 2181425 & 908 & 0\\
\bottomrule\end{tabular}\end{center}

The direct calculation included 93,114 primes and gave a minimum
of \(S(p)=10\), first attained at 7. The two calculations covered
1,154,106,841 primes in total, with no exceptions.

\chapterhead{9}{Resolving the inverse residues for \(24<\log p\le37\)}{bridge_front}{Testing arithmetic progressions}
\setlength{\parskip}{4.5pt plus 1.2pt minus 1.0pt}
Let \(p\) be prime and keep the notation of
\hyperref[doc:bridge_positivity]{the intermediate estimate\,\textsuperscript{\scriptsize\S4}}, in particular
\(x=\log p,\ G=\pi^2 S(p)/(8p)\). We describe the calculation for
\begin{equation*}
24<x\le37,\qquad (i-1)/4<x\le i/4=X,\qquad 97\le i\le148 .
\end{equation*}
The goal in this calculation is \(G>.001\). When uniform bounds are
insufficient, each adverse assignment at some of the small moduli
specifies arithmetic progressions of possible \(p\)'s. A short set of
integer tables retains how much is lost at each of the other moduli.
This permits exact tests on blocks of progressions. Only primes above
the cutoff of \hyperref[doc:bridge_start]{the starting calculation\,\textsuperscript{\scriptsize\S8}} are used.

\subsection*{\texorpdfstring{1. Changes to the common estimates}{1. Changes to the common estimates}}
\pdfbookmark[2]{1. Changes to the common estimates}{bridge_front-1}
Use \hyperref[doc:bridge_positivity]{the intermediate estimate\,\textsuperscript{\scriptsize\S4}} through (11)
there, with the following changes. Write \(n=\lfloor(i-1)/4\rfloor\)
and use \(n\le x\le n+1\) for monotone estimates involving just whole
endpoints. Take \(N=n+1,\ D=\lceil N/2+7\rceil,\ Q=\lfloor e^7\sqrt p\rfloor\),
\(q_0=Q/600\). We have \(p>14\,000\,000\,000,\ Q>6\,000\,000\),
\(p/Q>80\), and the short Fourier proof applies. The log error from
the floor in \(Q\) is less than \(10^{-7}\). Here \(Q<p\) but
\(LQ<p\) with \(L=315\) need not hold. For \(b\le Q\) we still have
\((bL,p)=1\), which suffices for all angles in the proof. Smooth
angles exist at every index as before.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
In \hyperref[doc:bridge_common]{the common estimates, \S{}7\,\textsuperscript{\scriptsize\S2}} use the same
intermediate-prime cost and (9) with \(D\ge19\). In its second
line use \(.64+\max(D-16,7)/2\)
for the harmonic bound, since \(e^7>1000\). The other lines
use only \(D-16\ge3\), \(D-10>0\) and the label bounds there.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
Use \S{}\S{}1--4 of \hyperref[doc:bridge_folded_bounds]{the nonsmooth estimate\,\textsuperscript{\scriptsize\S6}}.
The largest possible label distance is below \(Q/2\), so the
prefix argument still uses \(N_{\rm labels}<p\). All the
additive allowances of \(10^{-6}\) for \(\log(1+1/p)\) hold.
We make no dispersion deduction. In (9) of the intermediate
estimate the lower endpoint in the harmonic error is now \(n\).
The four values of \(C\) used are \(1.95,2,2.05,2.10\), rounded
up as in that proof.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
In \hyperref[doc:bridge_smooth_bounds]{the smooth estimate\,\textsuperscript{\scriptsize\S7}} retain \S{}1 and
\S{}\S{}3--5. In (6) and (11) there the same additive errors hold
because \(\log(1+1/p)<10^{-6}\). The continuation is computed
for \(Y\in\{29,33,37\}\) and used only when \(Y\ge X\).
We do not use \S{}6, the refinement for pairs of medium primes.
The change of weight in \S{}2 is replaced below.

For the total of the radial polynomials, keep the same eleven
polynomials and use \hyperref[doc:bridge_completion]{the radial calculation\,\textsuperscript{\scriptsize\S5}},
\S{}\S{}1--3, with \hyperref[doc:bridge_completion]{the transform correction in \S{}4\,\textsuperscript{\scriptsize\S5}}.
Only the polynomial sum on all odd rows is needed. The frequency
grouping integer \(L_*\) in place of 2520 in that calculation is
independent of \(L=315\).

\begin{center}
\footnotesize\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}lrrrrr@{}}\toprule
\textsf{\bfseries \(n\)} & \textsf{\bfseries \(24\)} & \textsf{\bfseries \(25,26\)} & \textsf{\bfseries \(27,28,29\)} & \textsf{\bfseries \(30,31\)} & \textsf{\bfseries \(32\) to \(36\)}\\ \midrule
\(L_*\) & 60 & 120 & 240 & 720 & 2520\\
\bottomrule\end{tabular}\end{center}

Indeed \(h=ru,\ u=(h,L_*)\) still partitions the nonzero frequencies,
and \(2\operatorname{lcm}\{u\}\mid2L_*\) in every group. The period
lower bound exceeds 1200, as checked for every \(n\). This is the
support condition in the Parseval proof and in the deduction for
the transforms. Use \(\sqrt p/q_0\le600/(e^7-\epsilon)\) with
\(\epsilon=10^{-5}\) below \(n=28\), \(10^{-6}\) thereafter.
The mean estimate uses \(q_0\ge10^5\) and a lower bound rounded
down to the integer. The mass of the difference of the weights is
less than 4 by variation. Thus the angle error is bounded by
\begin{equation*}
\max(10^{-7},4\cdot3.142\cdot1024\cdot25/e^n).
\end{equation*}
The routine {\small\ttfamily price} ({\small\ttfamily bridge\_\allowbreak{}radial.py})
evaluates these estimates.

\subsection*{\texorpdfstring{2. A boundary cost for every smooth row}{2. A boundary cost for every smooth row}}
\pdfbookmark[2]{2. A boundary cost for every smooth row}{bridge_front-2}
Use the usual boundary cost on \textbf{all} smooth products, including
the ones now handled directly. Write \(t=b/q_0\). At \(b\ge3001\)
this cost bounds the positive part of
\begin{equation*}
C-B(t)+R_b(t)-\max(Z_b,13/8) .\tag{1}
\end{equation*}
As in \hyperref[doc:bridge_smooth_bounds]{the smooth estimate, \S{}2\,\textsuperscript{\scriptsize\S7}}, the cost
for each index is an upper bound over its full log interval,
using the angular table at the knots and interpolation in \(t^2\).

For products of at least four small generators use the cap at
\(11.82\) and retain (1). For \(a=bv,\ v\mid315\), we have
\begin{equation*}
V_a+\tfrac12 R_{11}(a)\le(\log a+1.47)/2 .\tag{2}
\end{equation*}
In fact discard favorable edges. At an adverse edge of ratio \(z\)
the capped kernel plus \((\log z-11)_+\) is bounded by
\(\log z+1.47(1-1/z)\). For \(z\le e^{11}\) this follows from
the kernel bound. Otherwise use \(1.47(1-e^{-11})>.82\).
Now telescope. Also \(R_{11}(a)\le(\log a-11)_+\) by adding
all path logarithms. Since \(a\ge11^4\), (2) holds with \(13/8\)
in place of \(V_a\) as well. Averaging the two estimates over
\(v\mid315\) covers \(\max(Z_b,13/8)\) plus the removed excess.
This also covers indices beyond \(Q\), by allowing a nonnegative
extra excess there. Consequently use the log moment of the
remaining pure products in the smooth proof with 1.47 in place
of .82, an addition of \(.65Wh/2\) in its notation. No separate
radial error is needed on these products.

For the direct rows, take the following choices as in (8) of the
smooth proof.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
At pure products of length zero through three use the exact
signed row or its cap at \(20.82\), as appropriate. Here
\(315\cdot53^3<e^{20}\), so the cap needs no excess.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
At \(b=q,sq\), where \(q\) is medium and \(s\) small, take
the cap at \(11.82\) as usual.

The unweighted angular charge in either case must now be used
without the maximum with \(13/8\). The direct row values have
magnitude at most 12. The polynomial lower bound is \(-8\).
Thus the difference between the weighted residual and its
unweighted value is bounded by
\begin{equation*}
D(t)=\frac1W\sum_{v\mid315}\frac{12(1-w(tv/600))+
8(w(tv/600)-w(tv))}{v}.
\end{equation*}
This bound is affine in \(t^2\) on the same intervals as the
residual. Use the resulting table for \(C-B(t)+D(t)\).
For \(q,sq\ge3001\) we may also use the angular table for
\(C-B(t)+R_b(t)-Z_b\) and take the smaller upper bound.
The interval checker ({\small\ttfamily bridge\_\allowbreak{}front\_\allowbreak{}price.py})
adds the positive part of the difference between the new and
ordinary table bounds on all direct rows. It assigns them to
exactly the same indices as the original Euler product, by adding
the indices of the generators with repetitions. This proves the
replacement even at \(b<3001\), where only the direct bound
is used. The direct masses \(W/b\) are rounded up at scale
\(2^{28}\). The additional integer dot products are bounded by
\(9\cdot2^{28}\cdot20\cdot2^{16}<2^{63}\).

The other smooth terms use (1) without change. With the new
charges and no other weight changes, equation (11) of the
intermediate proof holds throughout the quarter interval.
We first test this inequality with the initial estimate and
then, where needed, with the joint estimate for the lifts.

\subsection*{\texorpdfstring{3. Deductions from a joint bound}{3. Deductions from a joint bound}}
\pdfbookmark[2]{3. Deductions from a joint bound}{bridge_front-3}
Use the notation of \hyperref[doc:bridge_smooth_bounds]{the smooth proof, \S{}\S{}4--5\,\textsuperscript{\scriptsize\S7}}.
The dual checker ({\small\ttfamily bridge\_\allowbreak{}dual.py}) returns its
upper bound together with the actual integer tables used in the
maximizations. Use units \(1/P,\ P=2^{28}\) \textbf{before} multiplying
by \(W\). Define the nonnegative losses
\begin{equation*}
\begin{aligned}
d_s(\sigma)&=\max_\alpha a_s(\alpha)-a_s(\sigma),\\
d_q(t)&=\max_{t'}b_q(t')-b_q(t),\\
d_{st}(\sigma,\tau)&=\max_\alpha
(A_{st}(\alpha,\tau)-f_{st}(\alpha))
-A_{st}(\sigma,\tau)+f_{st}(\sigma),\\
d_{sq}(\sigma,t)&=\max_\alpha
(B_{sq}(\alpha,t)-f_{sq}(\alpha))
-B_{sq}(\sigma,t)+f_{sq}(\sigma).
\end{aligned}
\end{equation*}
Here \(s,t\) in a subscript \(st\) denote small generators with
\(s<t\). In the medium tables the argument \(t\) denotes a choice
at the prime, including the grouped choice if present.
The entries in these formulas are \textbf{integers} from the verification,
with the small-medium table converted exactly from \(2^{15}\)
to \(P\).

At the actual assignment it is permissible to deduct
\begin{equation*}
\frac WP\left(
\sum_s d_s+\sum_{s<t}d_{st}+
\sum_q\frac{d_q+\sum_s d_{sq}}q\right)\tag{3}
\end{equation*}
from the cost in (14) of the smooth proof after restoring \(W\).
Indeed the last two losses on pairs are exactly the differences
introduced by (12), and the losses on single variables are obtained
on taking their maxima. Upward rounding of costs such as
\(f_{sq}/q\), and downward rounding of subtracted penalties, adds
only slack before those maxima. The change from \(Y\) to \(X\)
uses the right sides of the label inequalities alone, leaving (3)
available in full.

The residue routine ({\small\ttfamily bridge\_\allowbreak{}lifts.py}) uses a
lower bound on (3). For \(q<1201\) keep only
\(\lfloor d_q(t)/q\rfloor\), discarding all \(d_{sq}\).
Every choice is separate at these primes. For larger \(q\), give
each of the 15 small variables a share of the loss at \(q\).
For a given \(s,\sigma\) add to \(d_s(\sigma)\) the integer
\begin{equation*}
\left\lfloor\frac1q\min\left(2P,\min_t
\big(d_{sq}(\sigma,t)+\lfloor d_q(t)/15\rfloor\big)
\right)\right\rfloor .\tag{4}
\end{equation*}
This cannot use more than the indicated part of (3) at the
actual choice. Keep the \(d_{st}\) in full. Convert each resulting
nonnegative entry \(a\) to
\begin{equation*}
\min\{24576,\lfloor 8192 W\min(a,2P)/P\rfloor\}
\end{equation*}
with \(W=208/105\). Their sum divided by 8192 is a lower bound
in units of \(G\). For (4), the bounds of
\hyperref[doc:bridge_arithmetic]{the arithmetic checks, \S{}5\,\textsuperscript{\scriptsize\S13}} apply before
taking differences. For example even twice the bound
\((16+15\cdot21+384\cdot22027)P\) fits signed 64 bits. After
clamping, \(2P\cdot208\cdot8192<2^{63}\).

\subsection*{\texorpdfstring{4. Testing progressions}{4. Testing progressions}}
\pdfbookmark[2]{4. Testing progressions}{bridge_front-4}
For each root \(u\) write
\begin{equation*}
p=p_0+630k,\quad p_0=[u^{-1}]_{630},\qquad
k\in\left[
1+\left\lfloor\frac{\lfloor e^{(i-1)/4}\rfloor-p_0}{630}\right\rfloor,
1+\left\lfloor\frac{\lfloor e^{i/4}\rfloor-p_0}{630}\right\rfloor
\right).
\end{equation*}
Use the Taylor floors of the prefix checker ({\small\ttfamily prefix\_\allowbreak{}tail.py}).
For a small generator \(s\) the lift \(\sigma\) gives the unique
residue
\begin{equation*}
k\equiv\big([(u+630\sigma)^{-1}]_{630s}-p_0\big)/630
\pmod s .
\end{equation*}
This also holds for \(25,27,49\). A medium label \(t\) specifies
\(k\equiv(t^{-1}-p_0)/630\bmod q\) with division in the field.
Thus all three types of losses are now integer tables on residues
of \(k\), involving at most two small moduli at once. An absent
single residue would force divisibility by a prime \(\le1200\),
so we may assign 24576 there.

In units \(10^{-8}\), let \(d\) be the shortfall from .001 in the
strict lower bound obtained so far. For \(d\le0\) the cell is
proved. Otherwise use this test only for \(d<3\cdot10^8\).
It suffices that every \(k\) in the indicated interval has total
integer loss at least
\begin{equation*}
c=1+\lfloor8192d/10^8\rfloor\le24576 .
\end{equation*}
The following finite procedure proves this without requiring
a primality test.

\noindent\makebox[1.65em][l]{\textsf{\textbf{1.}}}%
For each of the 46189 residues modulo \(11\cdot13\cdot17\cdot19\)
deduct the four corresponding single losses and their six pair
losses from \(c\). Skip if the remainder is nonpositive.

\noindent\makebox[1.65em][l]{\textsf{\textbf{2.}}}%
Start at the first \(k\) in the interval having this residue.
Along the resulting progression, tabulate for each remaining
small \(s\) its single cost and its four interactions with the
fixed residues. Each array has period \(s\) in the progression
index. Cap the entries by the remaining cutoff. If the sum of
their minima meets it, skip this progression.

\noindent\makebox[1.65em][l]{\textsf{\textbf{3.}}}%
Add the periodic arrays in consecutive blocks of 512, accounting
for the actual length of the last block. Where the sum is still
insufficient, add all remaining small pairs and then the medium
losses through \(q<1201\). Stop on meeting the cutoff. The
count of indices still short after the final step must be zero
for the test to certify the cell.

All skipped losses are nonnegative. Every \(k\) lies in a unique
one of these progressions. The clamped arrays fit signed 16 bits.
Even the sum of \((15+105+2450)\) entries of 24576 fits signed
32 bits. Progression endpoints and counts are below \(2^{45}\),
using signed 64 bits. Counts combined across tests use Python
integers.

\subsection*{\texorpdfstring{5. Reproduction}{5. Reproduction}}
\pdfbookmark[2]{5. Reproduction}{bridge_front-5}
Run with assertions enabled in 64-bit Python with NumPy, Numba and SymPy.

\begingroup\footnotesize\begin{verbatim}
$env:OPENBLAS_NUM_THREADS = "2"
python -B -u experiments/codex/bridge_front.py --threads 13
\end{verbatim}\endgroup

The driver ({\small\ttfamily bridge\_\allowbreak{}front.py}) constructs all
bounds afresh. Suggested fees, numbers of search iterations and
limits on which progressions to try first affect the amount of work.
The driver removes a cell only on a successful verified bound or
a complete progression test there. It requires the lists of remaining
cells to be empty for every root. The optional {\small\ttfamily --roots} argument is
only for diagnostics.

In the calculation for this proof, 6,352 of the 7,488 combinations
of residue and quarter interval were settled by bounds alone.
The other 1,136 required the progression test of \S{}4. The table
counts integer positions \(k\), including those corresponding to
composite \(p_0+630k\).

\begin{center}
\small\setlength{\tabcolsep}{8pt}\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}lr@{}}\toprule
\textsf{\bfseries Step} & \textsf{\bfseries Positions remaining}\\ \midrule
Initial progression intervals & 18,069,137,868,079\\
After fixing four residues and testing minima & 30,035,609,701\\
After the periodic single sums & 946,336,501\\
After all small pairs & 304,696,038\\
After the medium prime tests & 0\\
\bottomrule\end{tabular}\end{center}

All 144 units have empty lists of unresolved intervals. The final
line is {\small\ttfamily Complete coverage 144 52 margin at least 100000 units 100000000}.
The strict inequality before comparison gives \(G>.001\)
throughout \(24<x\le37\).

\chapterhead{10}{Extending the angular argument to \(x=1250\)}{bridge_extension}{Extending the angular argument}
\setlength{\parskip}{4.5pt plus 1.2pt minus 1.0pt}
We give the continuation of \hyperref[doc:bridge_positivity]{the intermediate-range proof\,\textsuperscript{\scriptsize\S4}}
to
\begin{equation*}
186\le x=\log p\le1250 .
\end{equation*}
This is an alternative to the earlier large-prime calculations in
this range. We retain all notation of that proof. The two supporting
calculations will be called \hyperref[doc:bridge_folded_bounds]{the folded estimate\,\textsuperscript{\scriptsize\S6}}
and \hyperref[doc:bridge_smooth_bounds]{the smooth estimate\,\textsuperscript{\scriptsize\S7}}.

We describe the changes needed on a closed interval \(x_0\le x\le X\)
with integer endpoints. Use the same \(Q\), grouping and radial
polynomials as before, with \(C=2.30\) rounded \textbf{up} in units of
\(2^{-16}\), and use the same \(B\) for this \(C\).
The starting allowance in (10) of the intermediate proof is now
\begin{equation*}
(.616789-C/4)x_0+.296-E_F-E_K-E_>-E_A-H_B .
\end{equation*}
Here \(E_F\) uses {\small\ttfamily tail\_\allowbreak{}cost} on \([x_0,X]\), and \(E_A,H_B\) keep
their bounds from \(x\ge37\). In \(E_K,E_>\) take \(N=X\),
\(D=\lceil X/2+7\rceil\). The excess proof uses the fixed log cuts
10 and 16. Its descent and label charges remain valid because
\(a<p,\ h<K<p,\ x\le X\) and \(\log Q\le D\). In particular
\hyperref[doc:bridge_common]{the intermediate-prime calculation in \S{}7\,\textsuperscript{\scriptsize\S2}}
uses \(X\) only in the log bounds for heights below \(p\) and
\(150p\), respectively. We subtract the costs below from this
starting allowance.

\subsection*{\texorpdfstring{1. Changes on the smooth rows}{1. Changes on the smooth rows}}
\pdfbookmark[2]{1. Changes on the smooth rows}{bridge_extension-1}
Here smooth still means that all prime factors are at most \(e^{10}\).
For odd smooth integers the tilted product check ({\small\ttfamily bridge\_\allowbreak{}excess.py}),
{\small\ttfamily tilted}, gives
\begin{equation*}
\sum_a a^{-4/5}<500.
\end{equation*}
It multiplies over the odd primes through 22026 with each
\(q^{4/5}\) bounded below by an integer multiple of \(10^{-14}\)
by comparing fifth powers.

We reserve .001, unnormalized, for the following two costs
combined.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
Replace the smooth numerators of (7) of the intermediate proof
by unweighted angular estimates. On a direct term of absolute
value at most 12 in each component, the increase to be allowed
is at most \(\min(24,8000(b/q_0)^2)\). Indeed the coefficient of
\(C-B\) is bounded as in \S{}2 of the smooth estimate. The polynomial
term costs at most 20 times the difference of the two weights,
with that difference at most \(\min(1,(bv/q_0)^2)\). The loss
from dropping \(w\) on a signed row uses \(12/600^2\) in the
quadratic bound. For the constant bound on the total, combine
\(20(w(tv/600)-w(tv))\) and \(12(1-w(tv/600))\) before summing
in \(v\), and use \(C-B<4\). Here \(t=b/q_0\).
The same bound holds on a row estimated by its unweighted
absolute or positive part, with no weight loss on the row itself.
This covers the remaining pure products and, where used below,
all the smooth rows estimated by their positive parts.
The minimum is at most \(44(b/q_0)^{1/5}\).
Since \(q_0\ge e^{93}\), and \(W\sum_b b^{-4/5}\le\sum_a a^{-4/5}\)
by grouping the divisors of 315, the total is at most
\(44\cdot500e^{-93/5}\).

\noindent\makebox[1.65em][l]{\(\bullet\)}%
For any part of the removed smooth excess \(R_{11}(a)/(2a)\)
with \(a>e^{100}\) we can use
\(50\cdot500e^{-20}\), since \(R_{11}(a)\le\log a\)
and \(u e^{-u/5}\) decreases for \(u>5\).

The first bound uses \(1000+(20+12/600^2)\sum_{v\mid315}v/W<8000\). As well
as covering the radial support it covers \(b>Q\).

For \(X\le400\) take the least \(Y\ge X\) among
\begin{equation*}
200,\ 230,\ 250,\ 300,\ 400.
\end{equation*}
Use the smooth estimate \S{}\S{}3--5 at \(Y\) with the same set of
continuation states as before. In the proof of (6) there only the
height bound changes. In the continuation and initial residue
checks the log budgets are now at most \(410\cdot10^4\) in integer
units, and the bound on the product sum becomes
\(2048\cdot10^7\cdot410\cdot10^4+4096\cdot2^{41}<2^{60}\).
For (2) there take the value already computed at 186 multiplied by
\(Y/186\), restricting to the original range \(a\le e^{100}\).
Indeed a feasible fractional selection at \(Y\), multiplied by
\(186/Y\), is feasible at 186, and the other term is nonnegative
and independent of the budget. The restriction guarantees that
all necessary cofactor log indices through 104 are available.

For every unit modulo 630 use the initial estimate, and for
the few units whose cost exceeds the remaining allowance use
the joint estimate (14) of the smooth proof. No further deduction
for paired medium primes is needed. The program also permits the
nonnegative charge {\small\ttfamily change(186)} for the pure tail, though it is
already covered by .001.

For \(X>400\) use the positive part of every actual smooth row.
In place of all the smooth charges except .001, use the
\hyperref[doc:bridge_common]{linear smooth bound, (10)\,\textsuperscript{\scriptsize\S2}}
at \(M=10\), namely \(31+.0046 X\). Here
there is no clipping on smooth rows. The polynomial subtraction
was on all odd rows, so this choice is still legitimate in (7).

\subsection*{\texorpdfstring{2. A longer cofactor table}{2. A longer cofactor table}}
\pdfbookmark[2]{2. A longer cofactor table}{bridge_extension-2}
We use the ordered prime expansion (2) of the folded estimate.
Charge \(13(4+D/2)\cdot .00000461\) for repeated prime factors.
Indeed the admissible mass through \(Q\) is bounded by the odd
harmonic mass through \(315Q\), and the bound on the sum of prime
reciprocal squares is unchanged. For primes with \(10\le l\le r\le640\),
(1) of the folded estimate holds with .0001 instead of .00001,
since \((640+2)2.3\cdot10^{-8}<.0001\). The bounds \(-.027,.014\)
still hold.

Use the longer cofactor measure ({\small\ttfamily bridge\_\allowbreak{}long\_\allowbreak{}measure.py}).
The assigned logarithms are now in units \(1/64\), between 0 and
640. For each assigned value \(t\), the actual logarithm satisfies
\begin{equation*}
(1-1/1100)t-.008\le\log n\le(1+1/1100)t+.008 .\tag{1}
\end{equation*}
For the smooth part first run the Euler product of the original
cofactor argument at resolution \(1/256\) up to the end of the
longer table. Round its resulting indices once to the nearest
multiple of \(1/64\), giving the additive error in (1). For each
other prime through \(e^{14}\), round the midpoint of the mesh
bracket of width .001 to the nearest multiple of \(1/64\), and
check the bound without the .008. For larger primes use the same
transport by \(\vartheta\) as in \S{}1 of the folded estimate.
Since \(1/128+.0018<13/1100\), the same multiplicative bounds hold
without the additive error. These errors add under multiplication
of factors, yielding (1).

Convolve successively with the prime kernel, dividing by \(k+1\)
on including the \(k\)-th prime above \(e^{10}\). This gives
the desired weights \(\omega_n\), also for repetitions. The least
index of any prime in the kernel bounds the number of convolutions.
The code uses two-sided rounding, at scale \(2^{31}\) for the prime
kernel and \(2^{34}\) for the products. Before an integer convolution
it compares the product of the total mass on one side and the
largest entry on the other, plus the rounding denominator, to
\(2^{63}\).

Combine these indices in intervals \([z,z+1)\) of assigned
logarithms, \(z=0,\ldots,639\). Let \(z_-,z_+\) be the lower and
upper bounds for \(\log n\) from {\small\ttfamily weights}, enclosing (1) on the
interval. We can ignore all later indices by \(D\le632\). Use
\(r=X/2+7-z_-\). If \(r<10\) omit the interval. Use upper mass
for every positive charge and lower mass for a saving, including
where a single prime has its weight split by the transport.

\subsection*{\texorpdfstring{3. Constant profiles and savings}{3. Constant profiles and savings}}
\pdfbookmark[2]{3. Constant profiles and savings}{bridge_extension-3}
For each interval of cofactor logarithms, take the decreasing
envelopes \(F_{g,0}\) from the folded estimate, valid over the
\textbf{whole} radial range. The fixed ordinary charge per unit mass is
\begin{equation*}
(X+5.62)\left(\frac{J_0}{10}+M_0\log(r/10)
+\frac{2E_0}{10\cdot22026}\right)\tag{2}
\end{equation*}
plus (12) of the folded estimate. This is (11) there with the
single largest profile used everywhere. The accuracy gained by
changing the profile at intermediate radii is no longer needed.

For \(z<12\), take the matching saving of (16) of the folded
estimate. Keep the same fixed ordinary profile after the change
at \(t_0=x_0/2-j/8-d\). The ordinary part \(O\) up to \(t_0\)
in (16) is now simply the parentheses in (2) with \(t_0\)
in place of \(r\). We have \(t_0\ge13\) for the entire matching.
By (1), every paired cofactor, of true log at most \(95/8\),
has assigned log below 12. This allows exactly the fractions from
the original matching argument. The auxiliary functions \(D(y)\)
are charged once in this method.

For \(z\ge12\) take the lesser of the ordinary charge and the
following alternatives. Use
\begin{equation*}
C'\in\{2.6,2.8,3,3.2,3.5,3.8,4.1,4.6\}
\end{equation*}
rounded up to mesh \(2^{-16}\), and the corresponding radial
\(B'\) from {\small\ttfamily constant} in the
price calculation ({\small\ttfamily bridge\_\allowbreak{}long\_\allowbreak{}price.py}).
Here \textbf{omit the auxiliary functions} and charge the full
\((R-B')_+\). Bound it by the same construction used for (2),
with the ordinary parameters replaced by those of the new
profile. The code checks that at even \(k\) this positive
part vanishes. It checks (6) of the intermediate proof for the
new \(B'\) in the early region.

Add the cost of increasing \(B\) to \(B'\). On radial segment \(j\)
majorize \((B'-B)_+\) by the maximum \(a_j\) of the positive
difference over this knot and all later knots. Put
\(\rho_j=\lceil 256(7+\log(t_j/600))\rceil/256\) for the nonzero
knots, allowing upper rounding of the log. Partial summation gives
the bound
\begin{equation*}
.0014a_0+\sum_{j\ge1}(a_{j-1}-a_j)
\log\left(\frac{\max(10,X/2-z_-+\rho_j)}{10}\right) .\tag{3}
\end{equation*}
This follows as in (8) of the folded estimate since the shifts
only delay decreases. The endpoint error uses the upper prime
error \(.014/10\). The sum of (2) with the new parameters and
(3) bounds the positive cost before the next deduction.

\clearpage
\subsubsection*{\texorpdfstring{Computing the negative part}{Computing the negative part}}
On an early interval \(10<t\le t_0\), \(t=\log q\), round
\(t_0=x_0/2-z_+-d\) \textbf{down} to a quarter, using
\(d=1.5\) or \(2.25\). If the interval is empty, the saving is zero.
Otherwise estimate the saving from \((C'-Z_{nq})_+\) and subtract
the error \(\Gamma(t_0,d)\) from (13) of the folded estimate. Indeed
the negative part \((B'-R)_+\) is at least this saving before
the errors \(\gamma\), by (6) of the intermediate proof. For
each interval of cofactors we may also use zero as the saving.

The band calculation ({\small\ttfamily bridge\_\allowbreak{}long\_\allowbreak{}bands.py})
uses (17)--(18) of the folded estimate. It tries up to eleven
equal subintervals of \([10,t_0]\), rounding internal endpoints
to the nearest integer and dropping empty intervals. The number
of parts never exceeds \(1+\lfloor t_0-10\rfloor\). For two
or more parts the unrounded length is therefore at least \(1/2\),
so no rounded internal endpoint passes the end of the band. In a band
\((l,r']\) take \(K_0=13,15,17,19\), phase width \(H=e^{l-K_0}\)
and energy bound
\begin{equation*}
X-K_0+1.000001+
1.04 W \exp(r'-l+K_0-z_-)/m,\tag{4}
\end{equation*}
where \(m\) is the mass lower bound rounded down to millionths.
Skip the deduction if \(m=0\). The checker can restrict to exponents
at most 8 and energies at most \(10X\), using zero saving when
a trial is skipped. Exponents below \(-18\) may be raised to
\(-18\).

At each quarter step starting at \(t\) the width for the moving
maximum is
\begin{equation*}
\left\lceil N(e^{-t}+e^{l-K_0-t})\right\rceil,\qquad
N=630\cdot65536 ,
\end{equation*}
again allowing upward rounding. The window has one more cell
than this width. The code checks that the width is at most 2000
and is one at \(t=l+16\), hence also thereafter. It therefore
needs a table of initial values for just 64 quarter steps and a
single further prefix table for width one. The two tables are
added over disjoint steps. The cap in (18) is
\(\lfloor4096 C'\rfloor/4096\) or smaller, \(b\) has mesh
\(1/32\) and \(\sigma\) has mesh \(10^{-7}\). The code takes
the positive part of the bracket for each step. More precisely,
even if the trial brackets do not increase, we can use their
running maximum for the estimate, since earlier bounds hold on
later steps. The sum of the trial integrals is a lower bound for
the resulting integral. Subtract
\begin{equation*}
5(3.9 e^{-l/2}+.0001)/l
\end{equation*}
for the prime error on superlevel intervals and \(\sigma\) times
(4) once per band. Take the best nonnegative band savings and
then the best among partitions, with \(\Gamma(t_0,d)\) deducted
once. The constant part of \(\Gamma\) is covered by
\(11000/2^{25}\), using \(\log(t_0/10)<5\).

\clearpage
\subsection*{\texorpdfstring{4. Checking the inequalities}{4. Checking the inequalities}}
\pdfbookmark[2]{4. Checking the inequalities}{bridge_extension-4}
The verifier ({\small\ttfamily bridge\_\allowbreak{}extension.py}) runs the
entire calculation including the continuation prices and all
integer checks on the final dual bounds.

\begingroup\footnotesize\begin{verbatim}
$env:OPENBLAS_NUM_THREADS = "2"
python -B -u experiments/codex/bridge_extension.py --threads 10
\end{verbatim}\endgroup

For each panel subtract the nonsmooth charge of \S{}3 with its
deductions, the repeated-prime cost and .001 from the starting
allowance. This is {\small\ttfamily allowance}. For \(X\le400\) take the minimum
over all panels with the same \(Y\), subtracting the smooth cost
at \(Y\) for each residue. For \(X>400\) subtract the corresponding
uncapped smooth cost on that panel. The program checks that the
closed panels meet consecutively, beginning at 186 and ending
at 1250.

The logarithms used for (2), (3), the matching and the quarter
steps are the two-sided tables of the intermediate proof with
mesh \(1/256\), extended to 640. Each entry sums bounds on
\(\log(1+1/i)\) from the alternating series through terms two
and three at scale \(10^{14}\), then rounds outwards at \(10^8\).
The largest cubic denominator is below \(2^{54}\). The paired
and ordinary values of \(M\) in (2) are checked below .01, so
multiplication by the log table in units \(10^{12}\) and \(10^8\)
respectively stays below \(5\cdot10^{18}\). The total paired
saving uses Python integers.

For the band calculation the angular second moment numerator
is at most \(N(5\cdot4096)^2<2^{62}\). Computing via the first
and second moments has the same bound on each undoubled term and
at most twice that bound on a doubled term. After division by \(N\)
the multiplication by \(10^7\) is below \(2^{53}\). Prefixes are
bounded by \(25\cdot2^{25}\), using bracket at most 5 and log
integral below 5. This permits even two prefixes to be added in
signed 32 bits. The upward energy in millionths times the largest
trial \(\sigma\) in units \(10^{-7}\) is at most
\(12500\cdot10^6\cdot300000<2^{52}\). The payment in millionths
is rounded up before multiplying by \(2^{25}\). Finally the upper
and lower interval masses round outwards at \(2^{24}\) for the
last products. Their products with the charges or savings are
checked to be below \(2^{62}\) before summing in the final
\(10^{-8}\) units.

\subsection*{\texorpdfstring{5. Results}{5. Results}}
\pdfbookmark[2]{5. Results}{bridge_extension-5}
On 26 December 2026 the full check with array bounds checking
enabled gave the following results. In the first five rows the
smooth cost includes the charge for the smooth excess within the
table and the extra pure charge mentioned in \S{}1. The last row
uses a different cost on each interval.

\begin{center}
\small\setlength{\tabcolsep}{8pt}\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}rrr@{}}\toprule
\textsf{\bfseries Range} & \textsf{\bfseries Smooth cost used} & \textsf{\bfseries Minimum lower bound on \(G\)}\\ \midrule
186 to 200 & 23.00516560 & .03967200\\
200 to 230 & 23.76218438 & .06890093\\
230 to 250 & 24.95201820 & .23492534\\
250 to 300 & 25.65579853 & .64112667\\
300 to 400 & 26.85912014 & 1.48021191\\
400 to 1250 & {\small\ttfamily unsplit} & .15847470\\
\bottomrule\end{tabular}\end{center}

There were 246 closed intervals. Of 144 units, the joint estimate
was used for \(209,317,629\) at \(Y=200\) and for \(629\) at
\(Y=230\), always with grouping threshold 235. This proves
\(G>.0396\) in the stated range and connects directly with the
\hyperref[doc:bridge_middle]{prime-weight argument\,\textsuperscript{\scriptsize\S11}}.

\chapterhead{11}{Prime weights and an estimate for products of large primes}{bridge_middle}{The weighted prime estimate}
\setlength{\parskip}{4.5pt plus 1.2pt minus 1.0pt}
We prove positivity in the range
\begin{equation*}
1250\le x=\log p\le 9\,000\,000.
\end{equation*}
We use the notation and reduction of \hyperref[doc:bridge_positivity]{the intermediate-range proof,
\S{}1\,\textsuperscript{\scriptsize\S4}}, with the same \(Q\), grouping divisors
of \(L=315\) and factor \(W\). The checker ({\small\ttfamily bridge\_\allowbreak{}middle.py})
uses four parameter choices.

\begin{center}
\small\setlength{\tabcolsep}{8pt}\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}rrr@{}}\toprule
\textsf{\bfseries Range of \(x\)} & \textsf{\bfseries \(M\)} & \textsf{\bfseries \(c\)}\\ \midrule
1250 to 5000 & 16 & 11\\
5000 to 50,000 & 17 & 14\\
50,000 to 1,000,000 & 19 & 18\\
1,000,000 to 9,000,000 & 20 & 23\\
\bottomrule\end{tabular}\end{center}

Throughout a closed interval \(x_0\le x\le X\) in the table, put
\begin{equation*}
D=X/2+7,\quad H=.64+D/2,\quad C=(c+.83)/2,\quad R=e^c-1.
\end{equation*}
The starting lower bound for \(G=\pi^2 S(p)/(8p)\) is
\(.616789x_0+.296\). Subtract the Fourier error in (2) there,
using {\small\ttfamily tail\_\allowbreak{}cost} on \([x_0,X]\), and the costs below. We do not
use radial polynomials in this range.

\subsection*{\texorpdfstring{1. Prime and Euler product estimates}{1. Prime and Euler product estimates}}
\pdfbookmark[2]{1. Prime and Euler product estimates}{bridge_middle-1}
Use \hyperref[doc:bridge_folded_bounds]{the two Chebyshev function bounds\,\textsuperscript{\scriptsize\S6}}
from \S{}1 there. For \(r\ge l\ge14\), \(\alpha=1.000001\),
\(\eta(l)=1.95e^{-l/2}+5\cdot10^{-8}\), and a nonnegative decreasing
function \(f\), we have
\begin{equation*}
\sum_{l<\log q\le r}\frac{\log q}q f(\log q)
\le\alpha\int_l^r f(t)\,dt+\eta(l) f(l) .\tag{1}
\end{equation*}
As throughout this argument \(q\) is prime. For \(f=1\) use the
endpoint terms and integral of
\(e^{-t}\vartheta(e^t)-1\), which is at most \(2.3\cdot10^{-8}\)
and at least \(-1.95e^{-t/2}-2.3\cdot10^{-8}\). Then integrate over
the superlevel sets. We can use .0018 for \(\eta(14)\), and .0007
for \(\eta(l)\) at \(l\ge16\).

For \(14\le t\le D\) write
\begin{equation*}
P_t=\prod_{3\le q\le e^t}(1-1/q)^{-1},\qquad
B_t=\sum_{3\le q\le e^t}\frac{\log q}{q-1}.
\end{equation*}
The following bounds suffice.
\begin{equation*}
12.468<P_{14}<12.469,\quad B_{14}<13,\quad
P_t\le .891t,\quad B_t\le 1.00001t,\quad P_t B_t\le .9t^2.\tag{2}
\end{equation*}
The first two use the sieve in \hyperref[doc:bridge_common]{the common estimates, \S{}8\,\textsuperscript{\scriptsize\S2}}.
For the increase in \(B_t\) use (1) times \(1.000001\) to allow
denominator \(q-1\). Similarly the log increase in \(P_t\) is at
most \(\alpha^2\log(t/14)+\alpha\cdot .0018/14\). Here
\(\log(D/14)<13\). The checker uses \(e^y\le1/(1-y)\) for
\(0\le y<1\) on the small excess over \(\log(t/14)\).

\subsection*{\texorpdfstring{2. Clipping and changes of weight}{2. Clipping and changes of weight}}
\pdfbookmark[2]{2. Clipping and changes of weight}{bridge_middle-2}
Call a row small if \(P^+(a)\le e^{14}\), with \(P^+(1)=1\).
First allow the following cost for \textbf{all} rows through
\(P^+(a)\le e^M\), before weighting them radially.
\begin{equation*}
.45M(M+.82).\tag{3}
\end{equation*}
This follows from \(|T_a|\le(\log a+.82)/2\) by (2). Here and
below we bound the positive part where the radial weight has
been dropped. For \(X\le10000\) we may instead use
\begin{equation*}
B_{\rm small}(X)+C(.891 M-12.468),\tag{4}
\end{equation*}
together with the clipping errors below. The first term bounds
the actual \(T_a^+\) on the small rows by
\hyperref[doc:bridge_common]{the common estimates, (10)\,\textsuperscript{\scriptsize\S2}}, with \(M=14\)
there, giving \(B_{\rm small}(X)=45.1+.0063X\).
The second term uses the
absolute bound \(C\) on the clipped rows for the difference of the
Euler products. If (3) is used, the charges below over non-small
rows can still be made.

Use \(V^{(c)}_a\) from (3) of the intermediate proof. The cap
argument there holds for all the \(c\)'s used here, as checked
for each cutoff \(100c+83\). To control the error, first clip
all edges with \(h<K_2=10^{12}\), then drop the clipped edges
with \(h\ge K=524289\). By telescoping, in addition to the excess
\begin{equation*}
\frac12\sum_{\substack{\text{adverse edges}\\h<K_2}}
\frac{(\log(k/h)-c)_+}{h}
\end{equation*}
on each non-small row we need at most
\begin{equation*}
H\left(\frac{D+1.47}{2K_2}+\frac C K\right)\tag{5}
\end{equation*}
over all rows. We use \(.64+\tfrac12\log T\) for the odd reciprocal
sum through \(T\) only for large \(T\), here \(Q\) and \(K_2\).

\subsubsection*{\texorpdfstring{The excess}{The excess}}
For \(a=dq,\ q=P^+(a)>e^{14}\), write
\(s=\max(14,\log P^+(d))\). Use
\hyperref[doc:bridge_common]{the excess decomposition, (7)\,\textsuperscript{\scriptsize\S2}}
with the present \(c,R\). Thus with \(r=|m|/d,\ Y=a/(h|m|)\),
\(dq\mid pm-h\), the two terms before the weight \(1/(2ah)\)
are
\begin{equation*}
\log^+(Y/(2q)),\qquad
\log^+\frac q{R h\max(r,1/(2h))}.
\end{equation*}

The first term descends to cost at most
\(\sum_d\Gamma_d\log(d)/(2d)\) by (8) of the common estimates,
where we can use
\begin{equation*}
\Gamma_d=X e^{-s}/s+1.01 e^{-s}.
\end{equation*}
Indeed the primes dividing the descent integer have log sum at
most \(X\), and the remaining sum of reciprocal squares is at
most \(1/(e^s-1)\) even allowing equality at a repeated factor.
For any \(t\ge14\), the mass and log moment over the allowed \(d\)
with \(s\le t\) are at most \(.9t\) and \(.9t^2\) by (2),
using \(D\) instead of \(t\) there if \(t>D\).
Integrating against the negative derivative of \(\Gamma\)
gives the bound
\begin{equation*}
.45 e^{-14}\big(16 X+1.01(14^2+28+2)\big).\tag{6}
\end{equation*}

In the second term with \(r<1\), there are at most two labels
at each \(d,h\). At each label \(|pm-h|/d<p\), so there are at
most \(X/14\) primes. With \(l=\log q\), a bound for one summand
including \(1/q\) is
\((l-c+.694)_+ e^{-l}\). We can also use \(2/(eR)\) by maximizing
the exact logarithmic quotient. Put \(t_0=\max(14,c+1)\).
Use the constant \(2/(eR)\) up to \(s=t_0\), and thereafter use
\((s-c+.694)e^{-s}\) by monotonicity. This is a decreasing bound
including the transition, and its integral beyond \(t_0\) is at
most \(4/(eR)\). Partial summation with the preceding mass
estimate and \(\log K_2<28\) gives the total
\begin{equation*}
\frac{2X\cdot .9(t_0+2)(.64+14)}{14eR}.\tag{7}
\end{equation*}

For \(r\ge1\) use the argument of
\hyperref[doc:bridge_common]{the last estimate of \S{}7\,\textsuperscript{\scriptsize\S2}}
with \(c-1\) in place of 10. A positive contribution requires
\(\log q>c-1+\log r,\ \log d\le z-\log r\), where \(z=D-c+1\).
The label height has log at most \(X+1+\log r\). In the
two progressions of adverse distances, sum the decreasing function
\((X+1+\log r)/(r(c-1+\log r))\), cut off at \(e^z/d\),
using three times its initial value plus its integral over
\(r\ge1\). Summing over odd \(d\) with mass at most
\(1+(z-\log r)/2\) and using \(\sum_{h\ {\rm odd}}h^{-2}<1.235\)
gives, with \(b=1+z/2\),
\begin{equation*}
\frac{1.235}{2eR}
\left[(X-c+2)\left((b+(c-1)/2)\log(D/(c-1))-z/2\right)
+z+z^2/4+3b(X+1)/(c-1)\right].\tag{8}
\end{equation*}

\subsubsection*{\texorpdfstring{Grouping}{Grouping}}
It remains to charge the clipped rows with \(P^+(a)>e^M\).
Write \(Z_b=W^{-1}\sum_{v\mid L} V^{(c)}_{bv}/v\).
Replace their weighted sum by the unweighted
\(W\sum_{b\le Q,\ P^+(b)>e^M} Z_b/b\), over admissible \(b\).
The cost is at most \(.72 C\). In fact every coefficient increases.
The sum of the increases, even including the other rows, is
\begin{equation*}
W\sum_{b\le Q}\frac1b-\sum_{a\le Q}\frac1a+
Q^{-2}\sum_{a\le Q}a ,
\end{equation*}
where the last two sums are odd. Use (8) of the intermediate
proof and the odd sum in its derivation. The result is at most
\(\sum_{v\mid L}(\log v)/(2Wv)+1/4+.001<.72\) since
\(Q>e^{100}\). All new indices satisfy \(bL<p\).

\subsection*{\texorpdfstring{3. Using a weighted prime sum}{3. Using a weighted prime sum}}
\pdfbookmark[2]{3. Using a weighted prime sum}{bridge_middle-3}
Write \(b=nq\) in all possible ways with \(q>e^M\) prime.
Write \(n=sv\) where \(s\) has all prime factors at most \(e^M\)
and \(v\) has all prime factors above \(e^M\). Put
\(w_n=\log v,\ \nu_n=W/(n\prod_{\ell>e^M}v_\ell(n)!)\), using
prime valuations. We bound
\begin{equation*}
\sum_{n\le Q/e^M}\nu_n
\sum_{e^M<q\le Q/n}\frac{\log q}{q(w_n+\log q)}(Z_{nq})_+ .\tag{9}
\end{equation*}
Indeed at \(b\) the aggregate coefficient equals
\(W/(b\prod_{\ell>e^M}v_\ell(b)!)\). To see it, the choice of
\(q\) supplies the fraction \(v_q(b)\log q\) divided by the log
of the product of the large prime factors with multiplicity.
Removing \(q^2\) and summing \(1/q^2\) as in \S{}2 bounds the cost
of repeated large primes by
\begin{equation*}
C(4+D/2)/(e^M-1).
\end{equation*}
Here \(W\sum_{b\le Q}1/b\le4+D/2\) by including all odd indices
through \(315Q\).

\subsubsection*{\texorpdfstring{The case \(v=1\)}{The case v=1}}
Put \(I=\log(D/M)\), \(\eta=.0007\). The mass in this group is at
most \(P_M\le.891M\), including the factor \(W\). We can use
\(C(\alpha I+\eta/M)\) per unit mass by (1).

For \(c=11,14\) use in addition, for \(B=3,3.25,3.5,4\),
\begin{equation*}
B(\alpha I+\eta/M)
+(X+6.31)\left(\frac{J_B}M+V_B I+\frac{2E_B}{M e^M}\right).\tag{10}
\end{equation*}
Here \(J_B,V_B,E_B\) are the area, maximum and count error
of \hyperref[doc:bridge_folded_bounds]{the folded estimate, \S{}\S{}2--3\,\textsuperscript{\scriptsize\S6}} for
\((Z-B)_+\). More precisely, use the angular table for \(Z\)
with cap \(c+.82\), \(630\cdot 2^{15}\) cells, and the same
single-row crossing threshold 3001. Its derivation in \S{}3 of
the intermediate proof only needs \(\log(3001)<c\) and the
checked absolute cap. After reflection into \(0<y<1/2\) all even
\(k\) entries are at most 3. For each odd gcd class \(g\) use
the decreasing envelope \(F_g\) of the positive excess over \(B\).
Then \(J_B,V_B\) are \(J,M\) there for this \textbf{constant} profile,
and we take
\begin{equation*}
E_B=\max_{k_*}\sum_g e_g(k_*)F_g(0+)
\end{equation*}
using just the elementary count estimate for (9) there. In the
height bound use 6.31 for both signs. The proof of the prefix
bound applies since the labels for each \(n,q\) have size at most
\(Q\), with \(Q<p\). Using \(M\le t\le D\) in the supremum for a
label, (7) there gives \(J_B/M+V_B I\). This proves (10).

\subsubsection*{\texorpdfstring{Transporting the distribution of \(v>1\)}{Transporting the distribution of v>1}}
The following estimate avoids enumerating products with an
unbounded number of factors as \(X\) grows. Transport each
prime's mass \(1/q\) to \(u=\log y\),
\(\vartheta(q^-)<y\le\vartheta(q)\), as in \S{}1 of the folded
estimate. Write \(a=M-.002\). The transported density
\(e^u/(q\log q)\) is supported on \(u\ge a\) and at most
\(\alpha/u\). In fact \(e^u/q\le1+2.3\cdot10^{-8}\) and
\(u\le\log q+2.3\cdot10^{-8}\). The lower endpoint follows from
the bound for \(\vartheta(e^M)\). In particular
\(\log q\ge .999999u\).

The transported coordinate for \(v\) is the sum of its prime
coordinates. For \(f(u)=\alpha{\bf1}_{u\ge a}/u\), the resulting
mass in (9) has density bounded by \(P_M R_*(u)\), where
\begin{equation*}
R_*(u)=\sum_{j\ge1}\frac{f^{*j}(u)}{j!}.
\end{equation*}
Indeed these are the ordered prime products with precisely the
factorials in \(\nu_n\), and we can drop restrictions on the small
part \(s\) to obtain the upper bound. Only a finite number of terms
are present for any bounded interval. On the required range,
\begin{equation*}
R_*(u)\le
\begin{cases}
\alpha/u,&a\le u<2a,\\
.5681/a,&2a\le u\le (D-M)/.999999 .
\end{cases}\tag{11}
\end{equation*}

To see this, observe that for \(v\ge1\) the rescaled density
\(g(v)=aR_*(av)\) satisfies
\(vg(v)=\alpha(1+\int_1^{v-1}g(y)\,dy)\), with empty integrals
zero. This follows by distributing the sum of the \(j\) coordinates
over the \(j\) identical factors. For \(2\le v\le3\) the numerator
is \(\alpha(1+\alpha\log(v-1))<.568v\), by the tangent to the log
at \(v-1=7/4\). For \(v\ge3\) induction on successive unit intervals
gives \(g(v)\le .568v^{\alpha-1}\), since
\begin{equation*}
\alpha(1+\alpha\log2)-.568\,2^\alpha<.568,\qquad
v^\alpha-(v-1)^\alpha\ge1.
\end{equation*}
Use \(\log v<13\) in this range to obtain (11).

\subsection*{\texorpdfstring{4. The collision bound on each interval of cofactor logarithms}{4. The collision bound on each interval of cofactor logarithms}}
\pdfbookmark[2]{4. The collision bound on each interval of cofactor logarithms}{bridge_middle-4}
Partition \([a,(D-M)/.999999]\) by successive multiplications by
1.012 rounded down in units \(10^{-10}\), stopping also at \(2a\)
and rounding the final endpoint up. Each transported portion in
an interval starting at \(l\) has \(w_n\ge w\), where \(w\) is
\(.999999 l\) rounded down in the same units. The endpoint covers
every possible \(n\) in (9), since \(w_n+\log q\le D\).
Let \(m\) be the mass bound from (11) integrated over this interval
and multiplied by \(.891M\), and \(m_0\le m\) the true mass.
Ignore an interval if \(m_0=0\) or \(w+M\ge D\).

Replace \(w_n\) by \(w\) and extend the prime range to
\(M<\log q\le D-w\). We estimate a positive part, so both changes
are valid. All the cofactor angles and additional prime angles
are defined since \(315n<p,\ q<p\) and neither has factor \(p\).
Normalize the portions in this interval to probabilities.
A single \(n\) has probability at most \(We^{-w}/m_0\).

For each \(j=1,\ldots,M\), use
\begin{equation*}
k=\left\lceil\frac{D-w-M}{w-M+j}\right\rceil,\qquad
d=\frac{D-w-M}{k}
\end{equation*}
and partition the prime range into \(k\) equal bands of log
length \(d\). In particular \(0<d\le w\). In a band starting at
log \(t\) take the phase width \(e^{t-M}\) in
\hyperref[doc:bridge_folded_bounds]{the conditional estimate, (17)\,\textsuperscript{\scriptsize\S6}}.
The log-weighted sum of conditional collision probabilities is
at most
\begin{equation*}
X-M+1.000001+1.04 W e^{d+M-w}/m_0
\le X-M+2+2.1e^j/m_0 .\tag{12}
\end{equation*}
The bound at each digit must be enlarged by at most \(e^{-M}\)
in either direction to cover every point of the centered grid
cell, by the argument of (18) there.

Let \(U_\beta\) be an upper bound on the root mean square of
\((Z-\beta)_+\) on the angular table, taking the supremum over
these enlargements. For \(\beta=i/32\), \(0\le i\le128\), this
is computed by the same moving maximum used in (18), now just
over \(1+\lceil2\cdot630\cdot2^{15}e^{-M}\rceil\) consecutive
cells cyclically. Thus the sum of squared excess bounds on the
\(q\) digits is at most \(qU_\beta^2\) for each phase.

Apply Cauchy--Schwarz as in \hyperref[doc:bridge_limit]{the infinite-tail proof, (4)\,\textsuperscript{\scriptsize\S12}},
using \(\beta\) as common charge for all bands. In the excess
bound \(m_0\sqrt{X-M+2+2.1e^j/m_0}\) increases in \(m_0\), so use
\(m\) throughout and put \(E_j=X-M+2+2.1e^j/m\). The bound on
the excess for one band is
\begin{equation*}
m U_\beta\sqrt{E_j}
\left(\sum_{t<\log q\le t+d}
\frac{\log q}{q(w+\log q)^2}\right)^{1/2}.
\end{equation*}
With \(v=w+t\), (1) bounds the sum under the radical by
\((\alpha+2\eta/d)d/(v(v+d))\), since \(d\le v\).
We use \(d/\sqrt{v(v+d)}\le1.021\log(1+d/v)\) on this interval.
The maximum ratio is at \(d=v\) by monotonicity of \(\sinh u/u\)
at \(2u=\log(1+d/v)\). The logarithms sum to \(I=\log(D/(w+M))\).

Consequently for this entire cofactor interval we can take the
least of \(mC(\alpha I+\eta/(w+M))\) and all the bounds
\begin{equation*}
m\left[I\left(\alpha\beta+
1.021 U_\beta
\sqrt{\frac{E_j}{d}(\alpha+2\eta/d)}\right)
+\frac{4\eta}{w+M}\right] .\tag{13}
\end{equation*}
The last summand covers the endpoint error for the common
charge over the whole prime range. All intervals are then added
together.

\clearpage
\subsection*{\texorpdfstring{5. Arithmetic and outcome}{5. Arithmetic and outcome}}
\pdfbookmark[2]{5. Arithmetic and outcome}{bridge_middle-5}
Run with assertions enabled in 64-bit Python.

\begingroup\footnotesize\begin{verbatim}
python -B experiments/codex/bridge_middle.py
\end{verbatim}\endgroup

For the logarithm in {\small\ttfamily loghi}, the checker removes powers of
two, then uses \(v=(r-1)/(r+1)\le1/3\) for the residual ratio
\(1\le r\le2\). The first ten terms of
\(2\sum_{j\ge0}v^{2j+1}/(2j+1)\) have remainder below \(10^{-10}\).
The code rounds upwards in this series. It uses exact integer
square roots rounded up for the moment and multiplier in (13).
The width \(d\) used numerically in denominators is rounded down.
All these operations and the final additions use Python integers
or rational numbers. The angular tables use the same integer
bounds as the intermediate proof. The sum of squares in {\small\ttfamily angles}
is at most \(630\cdot2^{15}(12\cdot4096)^2<2^{62}\), and
{\small\ttfamily moments} checks its maximum times the sum of log weights before
the dot product. The price \(E_B\) uses twelve terms, each below
\(4\cdot315\cdot12\cdot4096\) in integer units.

On each of the 270 closed intervals the code subtracts (3) or
(4), the Fourier error, (5)--(8), the change of weights, the
repeated prime allowance and the upper bound on (9).
Here are the minimum lower bounds divided by \(X\), in millionths.

\begin{center}
\small\setlength{\tabcolsep}{8pt}\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}rrrr@{}}\toprule
\textsf{\bfseries Range} & \textsf{\bfseries Intervals} & \textsf{\bfseries Lower bound in millionths} & \textsf{\bfseries Interval where attained}\\ \midrule
1250 to 5000 & 113 & 4010 & 1250 to 1256\\
5000 to 50,000 & 59 & 44776 & 47258 to 49857\\
50,000 to 1,000,000 & 56 & 49254 & 50000 to 52750\\
1,000,000 to 9,000,000 & 42 & 51837 & 1000000 to 1055000\\
\bottomrule\end{tabular}\end{center}

This proves \(G>.004x\) on the stated range. Since \(e^{16}<9\,000\,000\),
the last interval overlaps the infinite-tail proof.

\chapterhead{12}{A uniform angular estimate for the infinite tail}{bridge_limit}{The infinite tail}
\setlength{\parskip}{4.5pt plus 1.2pt minus 1.0pt}
We prove a uniform estimate for
\begin{equation*}
t=\log x\ge16,\qquad x=\log p .
\end{equation*}
It uses the angular grid and conditional collision estimate of the
\hyperref[doc:bridge_positivity]{intermediate-range proof\,\textsuperscript{\scriptsize\S4}}, with one finite
second moment and no asymptotic bilinear estimate. The lower bound
we obtain here is \(G>.011x\), where \(G=\pi^2 S(p)/(8p)\).
The numerical comparisons and the moment are in the
tail checker ({\small\ttfamily bridge\_\allowbreak{}limit.py}).

\begingroup\footnotesize\begin{verbatim}
python -B experiments/codex/bridge_limit.py
\end{verbatim}\endgroup

\subsection*{\texorpdfstring{1. Clipping and weights}{1. Clipping and weights}}
\pdfbookmark[2]{1. Clipping and weights}{bridge_limit-1}
Use (2) of the intermediate-range proof, with its notation for
\(Q,T_a,L,W\) and admissible integers. Put
\begin{equation*}
D=x/2+7<.501x,\qquad M=3t,\quad Y=e^M=x^3,\quad
C=(M+.83)/2<1.53t.
\end{equation*}
Use the \hyperref[doc:bridge_fourier]{short Fourier estimate, (1)\,\textsuperscript{\scriptsize\S3}}
with both integer parameters equal to the least multiple of four at
least \(x^2\), which is below \(p\). This gives \(E_F<.001x\).
Indeed \(H<.501x,\ T<.251x,\ \sqrt p/Q<.000913\) in its notation,
and the two \(J\)'s there are below \(1.35t\). Bound its \(D\) by
\(1.35(.000913)H\). The other terms divided by \(x\) are bounded
by taking \(t=16\) in the decreasing functions \(t^j/e^t\) for
\(j=0,1,2\).

Let \(V^M_a\) retain \textbf{every} Euclidean edge, with the cap \(M+.82\)
on \(J\). Then \(|V^M_a|\le C\) as in \S{}1 of the intermediate-range
proof, since the elementary cap inequality there holds also for
\(M\ge48\), by differentiation. Use \(R_M(a)\) as in that proof
without restricting \(h\). We have
\begin{equation*}
T_a\le V^M_a+R_M(a)/2,\qquad
\sum_{a\le Q} R_M(a)/(2a)<.001x .\tag{1}
\end{equation*}
To prove the second bound, first
\begin{equation*}
\sum_{q\le Y}\frac{\log q}{q-1}\le1.2M\tag{2}
\end{equation*}
over primes. For the part with denominator \(q\) use
\(\vartheta(y)\le1.03883y\) and partial summation, giving at most
\(1.03883(1+M)\). The remainder is below 3 by summing
\((\log n)/(n(n-1))\) for integers \(n\ge2\), using the first
term and integrating \(2(\log y)/y^2\). The reciprocal sum of all
odd \(Y\)-smooth integers is below \(1.8M\). Indeed at exponent
\(1+1/M\) this Euler product is at most \(.51(1+M)\) by comparison
with \((1-2^{-(1+1/M)})\zeta(1+1/M)\) and integration. Reducing
the exponent to 1 multiplies the product by at most \(e^{1.2}\)
by (2) and the logarithmic derivative. Since \(R_M(a)\le\log a\),
the smooth cost is at most \(1.08 M^2\).

Otherwise write \(a=dq\) with \(q=P^+(a)>Y\). At an edge with lower
entry \(h\) use its signed inverse label \(m\), so that
\(dq\mid pm-h\), \(0<|m|<dq/2\). For \(r=|m|/d\) the excess
before division by \(h\) is at most
\(\log^+(q/((Y-1)hr))\) by the edge inequality. For fixed
\(d,h\) each possible \(m\) lies in one residue class modulo \(d\).
There are at most two labels with \(r<1\). For each, the integer
\(|pm-h|/d\) lies in \([1,p)\) since \(h<p\), so at most \(x/M\)
primes are possible. Use \(D\) for the excess and \(1/Y\) for
\(1/q\). The two odd reciprocal sums through \(Q\), for \(d,h\),
are each at most \(.64+D/2<.251x\), so the total is at most
\((.251x)^2 xD/(MY)\).

For \(r\ge1\) the height is below \(p e^{D+1}\) and there are at
most \(2x/M\) primes per label. The excess divided by \(q\) is at
most \(1/(e(Y-1)hr)\). For each sign the distances \(r\) have step
one, so \(\sum 1/r\le2(1+D)\) including both signs. Summing \(1/h^2\)
and \(1/d\) now costs at most
\begin{equation*}
\frac{1.235\cdot .251x\cdot2(1+D)x}{e(Y-1)M}<1 .
\end{equation*}
Each \(h\) occurs only once per row. The three bounds give (1).

Put \(Z_b^M=W^{-1}\sum_{v\mid L}V_{bv}^M/v\).
We can replace the clipped sum with weights \(w(a/Q)/a\) by
\begin{equation*}
W\sum_{b\le Q} Z_b^M/b
\end{equation*}
at a cost of at most \(15C<.0001x\). In fact for each \(v\)
sum \(\min(1,(bv/Q)^2)/b\) through \(Q\), first to \(Q/v\)
and then above it, even allowing all integers. The result is at
most \(2+\log v\) by summation and integration, and
\(\sum_{v\mid L}(2+\log v)/v<15\). All \(bv\le LQ<p\).

Pay \(B=1.6\) for the common term. For \(z\ge0\) the admissible
mass satisfies
\begin{equation*}
W\sum_{b\le e^z}1/b\le4+z/2
\end{equation*}
by the odd harmonic estimate through \(Le^z\). Thus the common term
is at most \(.401x\). For the positive excess write \(b=nq\) in
all possible ways with a prime \(q>Y\), using the fraction
\((\log q)/\log b\) once for each distinct such prime. The sum to
be estimated is now bounded by
\begin{equation*}
W\sum_{n\le Q/Y}\frac1n
\sum_{Y<q\le Q/n}\frac{\log q}q\,
\frac{(Z_{nq}^M-B)_+}{\log n+\log q}\tag{3}
\end{equation*}
plus the following costs.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
Missing fractions at repeated large primes cost at most
\(C(4+D/2)/(Y-1)<.0001x\) by removing \(q^2\).

\noindent\makebox[1.65em][l]{\(\bullet\)}%
At the smaller factors, remove powers of each admissible generator
\(s\le Y\). Their coefficients sum with weights
\(\sum_s (\log s)/(s-1)\le1.2 M\) by (2), since
\(j/(q^j-1)\le1/(q-1)\) for \(j\ge1\). After removing \(s^j\)
the denominator \(\log b\) is at least \(\max(1,\log n)\)
for the remaining \(n\). Its weighted reciprocal sum is at most
\(4.5+.5\log D\) by partial summation of the admissible mass.
With \(b=1\) added separately this costs at most
\(C(2+1.2M(4.5+.5t))<.0021x\).

The part of (3) with \(\log n<10M\) is at most
\(1.000001 C(4+5M)(t+1)<.012x\). Indeed the sum of \(1/q\) is at most
\((1+2.3\cdot10^{-8})(\log(D/M)+1/M)\) by partial summation of
\(\vartheta(y)\le(1+2.3\cdot10^{-8})y\) for \(y\ge e^{48}\),
and \(\log(D/M)\le t\).

\subsection*{\texorpdfstring{2. A moment for arbitrary shifts up to \(x^{-3}\)}{2. A moment for arbitrary shifts up to 1/x cubed}}
\pdfbookmark[2]{2. A moment for arbitrary shifts up to 1/x cubed}{bridge_limit-2}
On the circle of length one consider the positive excess
\((Z_b^M-1.6)_+\) at \(\theta_{bL}\) for \(b\ge3001\). At each
point of the circle allow \textbf{any} such row whose angle is within
\(\Delta=x^{-3}\) of the point. The supremum, allowing zero, has
root mean square below .11.

First take the tabulated \(Z_b\) of the intermediate proof at
cap \(11.82\) and \(h<K=524289\). By \S{}3 there, form the upper
table on \(630\cdot2^{17}\) cells. The permitted interval has
length \(2\Delta\) below one cell width. By enlarging it to a
full cell width, the integral of the squared positive excess is
at most the mean square using the maximum over each consecutive
pair of cells, including wraparound. Indeed as the center moves
uniformly the enlarged interval intersects each successive pair
for equal lengths, apart from a null set. The integer check bounds
this mean square by \(.010181600<.102^2\).

Restore the omitted edges at cap \(11.82\) for cost at most
\(11.83/(2K)\) by telescoping. In raising the cap, the increase
at \(h>1000M\) costs at most \(C/(1000M)\), again by telescoping
on the adverse edges. At the remaining odd \(h\) bound the increase
on a single row of angle \(\theta\) by
\begin{equation*}
U_h(\theta)=\frac{1}{2h}\min\left(M,
\log^+\frac1{(e^{11}-1)h\|2h\theta\|}\right) ,
\end{equation*}
where \(\|\cdot\|\) is distance to the nearest integer and the
value at a pole uses the cap. This follows from the same
inverse-distance inequality as (1). Its integral of the square
is at most \(1/((e^{11}-1)h^3)\) by integrating
\(\int_0^1\log^2 s\,ds=2\). The superlevel sets have at most \(2h\)
components. Enlarging by \(315\Delta\) in each direction increases
the integral by at most \(315\Delta M^2/h\), since the superlevel
length increases by at most \(4h\cdot315\Delta\).
This enlargement covers all the dilations \(L/v\), each of which
preserves uniform measure. The group is a weighted mean.

By the triangle inequality for the root mean square the extra cost
on these \(h\) is at most
\begin{equation*}
\frac{1.708}{\sqrt{e^{11}-1}}+
M\sqrt{315\Delta}\,(1+\sqrt{1000M})<.0071 .
\end{equation*}
Use midpoint integration after \(h=1\) for the two odd sums of
\(h^{-3/2}\) and \(h^{-1/2}\). In the second term the function of
\(t\ge16\) is decreasing. Combining all four costs proves the claim.

\subsection*{\texorpdfstring{3. Dispersion with growing bands}{3. Dispersion with growing bands}}
\pdfbookmark[2]{3. Dispersion with growing bands}{bridge_limit-3}
Partition \(10M\le\log n\le D-M\) into cells
\([z,1.01z)\) starting at \(10M\), intersected with this range.
Allow the last endpoint in the final cell. In each nonempty cell
let \(m\) be the total mass in weights \(W/n\) and normalize to
probabilities. The largest probability is at most \(We^{-z}/m\).
Enlarge the prime range in (3) to \(M<\log q\le D-z\) and replace
\(\log n\) in the denominator by \(z\). This only increases the
bound, since we use the positive part. All \(nL<p,\ q<p\) and
the extra angles are defined even when \(nq>Q\).

Use successive bands \(l<\log q\le r\) of length \(d=.9z\)
starting at \(M\), shortening the last. Take \(H=e^{l-M}\).
By \hyperref[doc:bridge_folded_bounds]{the collision estimate, (17)\,\textsuperscript{\scriptsize\S6}}, the
conditional probabilities on the \(q\) grid points satisfy
\begin{equation*}
\mathbb E_\phi\sum_{l<\log q\le r}(\log q)\sum_i P_q(i)^2
\le x-M+1.000001+1.04 W e^{r-l+M-z}/m\le x+2.1/m .
\end{equation*}
Here \(d+M\le z\). The true angle at a grid digit is within
\(H/(2q)\) of the grid point. Each point in its centered grid cell
of length \(1/q\) is thus within \((H+1)/(2q)\le e^{-M}=\Delta\)
of that angle. Consequently the sum of the squared upper values of
the positive excess at the digits is at most \(.11^2 q\), uniformly
in the phase by \S{}2. Cauchy--Schwarz over digits, primes and phase
gives the following upper bound on this band's contribution to (3),
including the mass \(m\),
\begin{equation*}
.11\left(m\sqrt x+\frac{1.05}{\sqrt x}\right)
\left(\sum_{l<\log q\le r}
\frac{\log q}{q(z+\log q)^2}\right)^{1/2}.\tag{4}
\end{equation*}
Indeed \(m\sqrt{x+2.1/m}\le m\sqrt x+1.05/\sqrt x\).

Let \(v=z+l,\ b=r-l\). For \(\delta=2.3\cdot10^{-8}\), the sum
under the root is at most
\begin{equation*}
(1+\delta)\frac b{v(v+b)}+2\delta/v^2 .\tag{5}
\end{equation*}
This follows by partial summation using
\(|\vartheta(y)/y-1|\le\delta\) from \(e^M\) onwards, with the
decreasing test function \(1/(y(z+\log y)^2)\). The main term
integrates \(1/(z+s)^2\) in \(s=\log y\).

The sum of the square roots of (5) over these bands is at most
\begin{equation*}
f(z)=\frac{1.09\log(D/z)+.35z/D+.001}{\sqrt z}.\tag{6}
\end{equation*}
To see this, for \(0\le b/v\le.9\) use
\begin{equation*}
\frac b{\sqrt{v(v+b)}}\le1.02\log(1+b/v).
\end{equation*}
The ratio increases with \(b/v\), as seen by writing it as
\(\sinh w/w\) at \(2w=\log(1+b/v)\), and the endpoint is checked.
For the full bands divide by \(\sqrt d\). On the last band use
\(\sqrt b\le b/\sqrt d+\sqrt d/4\). Since \(v+b=D\) there and
\(v\ge D/1.9\), the additional term before multiplication by
\(\sqrt{1+\delta}\) is at most \(.33\sqrt z/D\). The remaining
term from (5) is at most
\begin{equation*}
.00022\sum_{\rm bands}1/v
\le .00022(1/z+\log(D/z)/d),
\end{equation*}
using integration on the preceding full bands. These give (6)
using \(d=.9z\) and \(z\ge480\).

For \(z\le w\le1.01z,\ w\le D\), the expression in (6) is at most
\begin{equation*}
F(w)=\frac{1.1\log(D/w)+.35w/D+.02}{\sqrt w}.
\end{equation*}
It is decreasing in \(w\). Use \(F(\max(w,10M))\) for \(0\le w\le D\).
In particular \(f(z), F(10M)\le t\). By the cumulative mass
bound in \S{}1 and partial summation,
\begin{equation*}
\sum_{\rm cells}m f(z)
\le4t+\tfrac12\int_0^D F(w)\,dw
<4t+2.34\sqrt D.
\end{equation*}
There are at most \(102t\) cells since \(\log(1.01)>1/101\).
The resulting cost from (4) divided by \(x\) is at most
\begin{equation*}
.11\left(\frac{4t}{\sqrt x}+1.657+
\frac{1.05\cdot102t^2}{x^{3/2}}\right)
<.186 .
\end{equation*}
The scalar tests in the checker are taken at \(t=16\). Every
exponential error ratio used here decreases thereafter, by
differentiation.

Finally the costs divided by \(x\), in the order Fourier error,
removed excess, change of weights, common term, repeated primes,
small factors, small cofactors and (4), are bounded by
\begin{equation*}
.001+.001+.0001+.401+.0001+.0021+.012+.186<.605 .
\end{equation*}
The positive coefficient .616789 in (2) of the intermediate proof
therefore gives \(G>.011x\), as claimed.

\chapterhead{13}{Arithmetic checks for the prime sign proof}{bridge_arithmetic}{Verification arithmetic}
\setlength{\parskip}{4.5pt plus 1.2pt minus 1.0pt}
We describe the rounding and precision used in the
\hyperref[doc:bridge_positivity]{intermediate proof\,\textsuperscript{\scriptsize\S4}} and its continuations.
The computation uses 64-bit Python, with assertions enabled. Sums of
fractions, powers, and high-precision Taylor bounds use Python's
arbitrary-length integers. Arrays used in the inequalities are
integers with a stated scale, apart from Boolean index sets.
A floor of a signed quotient is mathematical floor and
\(\lceil n/d\rceil=-\lfloor -n/d\rfloor\) for \(d>0\).

Search can use approximate arithmetic. In particular
the price search ({\small\ttfamily bridge\_\allowbreak{}search.py})
does not need to converge. Only the integer inputs to the
dual inequality ({\small\ttfamily bridge\_\allowbreak{}dual.py})
and its recomputed upper bound affect acceptance. The same
distinction applies to the choice of profiles and partitions.
No array produced by an earlier experimental run supplies any
of the bounds in a full replay.

\subsection*{\texorpdfstring{1. Scalar enclosures and the angular grid}{1. Scalar enclosures and the angular grid}}
\pdfbookmark[2]{1. Scalar enclosures and the angular grid}{bridge_arithmetic-1}
\hyperref[doc:bridge_common]{The common identities\,\textsuperscript{\scriptsize\S2}} give the row recursion
and interpolation proof. For the cotangent at \(0<z<1/2\) use
\begin{equation*}
\pi\cot(\pi z)=1/z-\sum_{j\ge1}2z/(j^2-z^2).
\end{equation*}
In the interval routine ({\small\ttfamily reciprocal\_\allowbreak{}slope\_\allowbreak{}rational\_\allowbreak{}windows.py})
after \(J\) terms the subtracted tail is between
\(2z/(J+1)\) and \(2z/(J(1-1/(4J^2)))\), by the integral
bound on reciprocal squares. Use reflection and the zero at
\(1/2\) for other arguments. In the general
logarithm routine ({\small\ttfamily factor\_\allowbreak{}family\_\allowbreak{}global\_\allowbreak{}budget.py})
extract powers of two to reduce to \(1\le t\le2\). For
\(v=(t-1)/(t+1)\), the positive series for \(2\operatorname{atanh}v\)
through degree 23 leaves at most \(2v^{25}/(25(1-v^2))\).
For \(s\ge0\), {\small\ttfamily exp\_\allowbreak{}lower} sums through degree 54. At \(s<56\)
the error is at most \(s^{55}/(55!(1-s/56))\). The uses of
\(10^{-20},10^{-22}\) through 1 and \(10^{-8}\) through 10
as upper errors follow at once. For large \(s\) only a lower
bound is used, or a power of an upper enclosure at 1.

Here are bounds for the angular checker ({\small\ttfamily bridge\_\allowbreak{}rows.py}).
Its basic log and kernel scale is \(D=2^{30}\).

\noindent\makebox[1.65em][l]{\(\bullet\)}%
The four tables have entries smaller in magnitude than \(16D\).
The short-prefix recursion checks each resulting raw row entry
below \(64D\) in magnitude before the next row is formed.
The sum of the worst scores is checked below \(2^{31}\).

\noindent\makebox[1.65em][l]{\(\bullet\)}%
For a direct row, all lower entries are distinct. Even the
additional diagnostic rows have \(a<2^{36}\), so
\(16384a<2^{50}\). At most 24 shifts are needed for a
logarithm. A crude bound on the magnitude of the raw numerator
of an edge is \(1000D\). Summing after division by \(2h\) and
allowing one rounding unit per edge gives at most
\(1000D(1+36)/2+2^{36}\). Multiplication by the grouping weights
and summation increases this bound by at most 624. The extended
Euclidean inverse routine uses moduli at most \(2^{37}\),
and the successive coefficient magnitudes are bounded by the
modulus, by the alternating quotient recurrence.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
For storage of direct rows in the smooth tables the moduli are
at most \(315\cdot53^3<47\,000\,000\). The directed log widths
are below .00021 after shifting, and the difference between
opposite kernel bounds at neighboring mesh points is below .002.
These comparisons are checked on the actual tables. Even after
charging .003 per edge before division by \(2h\), and one raw
unit per edge after division, the error is below .08 by the
harmonic bound. Together with the absolute row bounds this
fits the \(2^{26}\) scale in signed 32 bits. Direct rows with
the cap 11 at smaller moduli use scale 4096 and fit inside
\((-8,8)\) at that scale before packing.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
On the crossing grid \(h<3001,\ k_0<9003\), and the mesh in
the proof is \(2^{23}\). Thus the arc numerator before division
is at most \(2^{23}(6002\cdot9003+1)\). Finite parent bounds
are less than \(2^{23}+9003\). To check them put \(g=k_0-h\)
and let \(t\) be the distance \(\delta(2h\theta-j)\) in mesh
units. By (5) of the common proof,
\begin{equation*}
\frac{2^{23}-(g+2h)t}{2ht}<m<
\frac{2^{23}-gt}{2ht},\qquad k=k_0+2hm .
\end{equation*}
Use the larger endpoint of \(t\) for the lower bound and the
smaller for the upper, dropping the latter if it is nonpositive
in \(t\). The integer formulas may enlarge the range. Negative
cell indices are reduced modulo the grid size. The suffix score
times \(128h\) is below \(2^{51}\) in magnitude, and the cap
and tail additions are each below \(32D\). The stored cell value
is checked in \((-32,32)\) at scale \(2^{24}\).

\noindent\makebox[1.65em][l]{\(\bullet\)}%
Grouped grids have at most \(630\cdot2^{17}\) cells in the
proof. Their endpoint products with \(2^{23}\) fit signed
64 bits. The maximum possible absolute sum before division is
\(624\cdot32\cdot2^{24}\cdot4096<2^{51}\), allowing the final
scale factor.

\subsection*{\texorpdfstring{2. Radial profiles}{2. Radial profiles}}
\pdfbookmark[2]{2. Radial profiles}{bridge_arithmetic-2}
The common completion calculation uses exact fractions for the
Gram matrices and integer fourth roots. Its numerical integral
improvement uses the bounds in
\hyperref[doc:bridge_completion]{the transform correction, \S{}\S{}3--4\,\textsuperscript{\scriptsize\S5}}.
In particular both the transform products and the squared
distances there fit signed 64 bits. The normalizing mass is the
sum of absolute coefficients before combining equal knots.
For \(x\ge37\) the \(10^{-7}\) reciprocity allowance uses the mass of the
difference of the radial weights, at most
\(\tfrac12\log600+2/10^6<4\). The period lower bound uses the
checked upper integer for \(e^7\). The polynomial with coefficients
after the layer transformation need not itself majorize any row.

In the integer Fourier transform ({\small\ttfamily bulk\_\allowbreak{}bandlimited.py})
the roots are enclosed by repeated half angles and integer square
roots. Each tabulated component has error at most \(2/2^{24}\)
by the endpoint check. Its complex error is therefore at most
\(3/2^{24}\). In a butterfly, the two previous error radii add,
as do this last error times the sum of the absolute real and
imaginary parts of the stored multiplier input, and one unit for
rounding both coordinates together. The extra unit may be omitted
if the input is exactly zero in storage. Before each stage the
magnitudes are checked below \(2^{36}\), so two products and
rounding use less than \(2^{62}\). Bit reversal and the positive
exponential transform of \(a-ib\) give the grid values of
\(\sum_h(a_h\cos(2\pi h\theta)+b_h\sin(2\pi h\theta))\)
in their real parts.

In the radial calculation ({\small\ttfamily bridge\_\allowbreak{}radial.py})
the lower grid after subtracting the Fourier error and curvature
allowance lies within \(8\cdot2^{27}\) in magnitude. Linear
interpolation with denominator at most \(630\cdot2^{22}\) uses
less than \(2^{62}\). The weights at scale \(2^{26}\) are
nonnegative, and the grid bounds they multiply have magnitude
at most \(8\cdot2^{18}\). Hence even 36 unnormalized products
fit signed 64 bits. After normalization the knot bounds, including
the allowance for rounding the weights, fit signed 32 bits.
When a polynomial value is subtracted it is its \textbf{lower grid bound}
that enters the products and the rounding error calculation.

The parallel loop partitions the angular cells into disjoint
blocks, with a separate array of maxima per block. The independent
rows of the other angular tables are also written separately.
Only the final maxima or sums over these arrays are used.

\subsection*{\texorpdfstring{3. Folded bounds}{3. Folded bounds}}
\pdfbookmark[2]{3. Folded bounds}{bridge_arithmetic-3}
The following checks refer to \hyperref[doc:bridge_folded_bounds]{the folded estimate\,\textsuperscript{\scriptsize\S6}}.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
The logarithmic steps of a profile are computed with Python
integers before storage. Heights are products of values in units
\(2^{-16}\) and positions in units \(2^{-22}\). The heights
use values below 20 in real units. This bound follows from the
radial profile checks, or from the paired excess with the two
grouped upper bounds at most 6 apiece. Before each moment dot
product the largest height times the sum of the steps is checked
below \(2^{63}\). Its final weighted mean uses Python integers.
In the discrepancy sum the running maximum divided by the current
right endpoint cannot exceed \(20\cdot2^{16}\). The largest
numerator in the division on the progression is bounded by
\(22027\cdot20\cdot2^{16}\cdot2^{21}\). The count additions use
at most 5508 samples and a period of 315. The auxiliary functions
only use products of small integers with the value and position
scales.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
In the paired table ({\small\ttfamily bridge\_\allowbreak{}pair.py})
the largest product for selecting the first profile is bounded
by \(5\cdot10^8\cdot2^{17}\cdot2^{16}<2^{63}\).
On a refined cell the upper quotient used for (15) is bounded
by its prefix alternative, which is at most \(6\cdot2^{16}\).
The grid widths sum to \(2^{21}\).
In the fractional matching ({\small\ttfamily bridge\_\allowbreak{}matching.py})
the generated mass before truncation is bounded by the total
harmonic mass through the finite cutoff. The coefficients in
units \(10^{-12}\) have peak below .01, area and jump below .1,
and discrepancy below 25, all checked. Thus the product of a
peak with a log in units \(10^{-8}\) through \(\log(104/10)\)
is below \(2.35\cdot10^{18}\). Use the same bound on the sum
of such products against successive decreases, since the total
decrease is at most the initial peak. The final multiplication
by allocated masses is checked against \(2^{62}\).

\noindent\makebox[1.65em][l]{\(\bullet\)}%
The interval tables ({\small\ttfamily bridge\_\allowbreak{}bounds.py})
use integer indices up to \(104\cdot1024\). The log increments
at scale \(10^{14}\), their partial sums, and the denominators
\(3i^3\) and \(2i^2\) lie below \(10^{16}\).
The knot interpolation over log cells, including the scale
\(10^{18}\) for the squares, uses Python integers. The subsequent
upper masses for this boundary cost sum to less than
\(10\cdot2^{28}\) and the upper differences are below
\(3\cdot2^{16}\). For the nonsmooth comparison the upper masses
sum to less than \(28\cdot2^{28}\). The ordinary bracket of
(11) before multiplying by \(X+5.62\) is below .029, using
the checked area below .05, peak below .01 and discrepancy
below 25. The change of profile is below
\(2(\log(104/10)+.0014)\) before rounding. In units \(10^{-8}\)
even the product of either final price bound with the full mass
fits below \(2^{62}\).

\noindent\makebox[1.65em][l]{\(\bullet\)}%
For the dispersion tables ({\small\ttfamily bridge\_\allowbreak{}collision.py})
there are \(N=630\cdot65536\) cells, and the largest width
is below 2200. Each monotone stack has distinct heights in
\([0,3\cdot4096]\). The signed differences in one histogram
column are bounded by \(4N<2^{31}\). After one cumulative sum
each cell contributes only \(0,1,-1\), and after the second
the entries are counts of windows. The moment sums are bounded
by \(N(3\cdot4096)^2\) and even four times this fits signed 64 bits.
The mean squares after dividing by \(N\) and rounding up are
multiplied by at most \(10^6\) in the bracket calculation.
Its cumulative integrals are checked below \(8\cdot2^{26}\)
before storage in signed 32 bits. The diagonal price in
millionths is below \(150\cdot10^6\) before division by the
cofactor mass. For a retained trial its energy is at most
\(2000\cdot10^6\) and the price multiplier below 30000.
The first product is divided upwards by \(10^4\) before
multiplication by \(2^{26}\), so even the intermediate result
is below \(5\cdot10^{17}\).

\subsection*{\texorpdfstring{4. Positive convolutions and the smooth estimates}{4. Positive convolutions and the smooth estimates}}
\pdfbookmark[2]{4. Positive convolutions and the smooth estimates}{bridge_arithmetic-4}
In the cofactor measure ({\small\ttfamily bridge\_\allowbreak{}measure.py})
the Euler table scale is \(10^{16}\). The exact mass at every
stage is below 9. To bound accumulated upward rounding, at a
generator \(q\) the new total is at most the previous total plus
one unit per cell, all multiplied by \(q/(q-1)\). Thus even
allowing all 2465 stages and \(2\cdot10^5\) cells per stage,
the error in real units is below
\(9(100+2465\cdot2\cdot10^5)10^{-16}\). This also bounds the
effect on partial products and on tables started at the separate
divisors of 315. The direct prime counts before rescaling have
fewer than \(10^5\) inputs with each term below \(2^{45}/22026\).
Before convolution the code checks the full previous upper mass
times the largest prime kernel entry below \(2^{62}\).
All summands are nonnegative. After division by \(2^{32}(k+1)\)
each entry is again small. Even a factor 2.35 growth for the full
mass at each of ten steps, ignoring the factorial, stays within
the 64-bit range at scale \(2^{34}\).

For the descent prices ({\small\ttfamily bridge\_\allowbreak{}descent.py})
the bin log upper bound is below 105. The numerators of rates
are below \(105\cdot10^6\cdot10^{10}\), and adding a denominator
below \(22027\cdot10^7\) is safe. A rate is at most
\(\lceil105\cdot10^{10}/(59\cdot4)\rceil\).
The budget in millionths is at most \(186\cdot10^6\). The
reciprocal-square portion before multiplication by \(10^6\)
is at most \(105\cdot10^{10}/58+2450\).
The combined value is checked below \(10^{18}\) before division
by \(10^6\). To multiply the resulting value by a mass \(u\)
and divide by \(10^{14}\), write
\(u=q10^{12}+t10^6+y\) with \(t,y<10^6,\ q<90000\).
All three products fit and the total over all bins is below
\(9\cdot10^{16}\cdot10^{12}/10^{14}+3\cdot3329\cdot2450\).
The price of the other smooth products uses the same positive
Euler calculation or fractions. Its final moment product is
checked below \(2^{62}\).

\subsection*{\texorpdfstring{5. Smooth continuations and joint prices}{5. Smooth continuations and joint prices}}
\pdfbookmark[2]{5. Smooth continuations and joint prices}{bridge_arithmetic-5}
We refer to the equations of \hyperref[doc:bridge_smooth_bounds]{the smooth proof\,\textsuperscript{\scriptsize\S7}}.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
In the continuation calculation ({\small\ttfamily bridge\_\allowbreak{}continuation.py})
all angular bounds used for (4) are checked below \(7\cdot4096\)
in magnitude. The first estimate ({\small\ttfamily bridge\_\allowbreak{}screen.py})
for (10) uses \(10\cdot4096\) instead. These fit signed 32 bits,
and the former also fit signed 16 bits. In the envelope calculation
the largest preimage index numerator is at most
\(53(630\cdot8192)(630\cdot65536)\). In the continuation grid
a numerator needs at most \(2048(1536+1)65536\), and the
lower and upper indices in the far grid come from products of
at most \(65536\cdot22026\).

\noindent\makebox[1.65em][l]{\(\bullet\)}%
Write \(U'=2^{41}\). The routine {\small\ttfamily rebates} implements (7),
also for the label lists in (10) and (16). In all three cases
the unpriced choices are nonnegative. Values above these choices
are stored only when positive, in units of \(1/U'\), and are
bounded by \(B=\lceil 10U'/59\rceil\). Thus the stored encoding
\(2048v+j\), \(j<1536\), fits below \(2^{50}\). At a price
change the increase is a nonnegative integer at most
\(\lfloor(v-w_qc_j)/w_q\rfloor\) for a winning label. Starting
at zero, no price can exceed \(B/40000<10^7\). The temporary
encoding of an increase times 4096 plus the prime index also
fits. The total log weight in a list is at most \(2450\cdot10^5\).
The full sum for a report is below
\(2048\cdot10^7\cdot410\cdot10^4+4096U'<2^{60}\).
Every continuation bound is required to be below \(8\) before
conversion to scale \(2^{26}\). The initial signed prefix in
the first estimate adds fewer than 140 terms bounded by
\(12U'\) in magnitude. Repacking the lists in place writes
only at or before the entry just read.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
The residue tables ({\small\ttfamily bridge\_\allowbreak{}star\_\allowbreak{}rows.py})
use at most \(630\cdot53\cdot22026\) as an angle denominator
on the small and medium pairs, and a grid with \(630\cdot2^{17}\)
cells. The product is below \(2^{62}\). For small triples the
denominator is at most \(630\cdot53^3\). A packed pair value
has a state in \([0,2205)\) and an angular bound of magnitude
below \(8\cdot4096\) offset by 32768. Its encoding is below
\(2205\cdot65536\). For the smaller edge storage the code
substitutes a sentinel for anything outside \((-2^{15},2^{15})\)
and checks that no sentinel was used. In the projection of
pure products every term before division is bounded by
\(19P\), \(P=2^{28}\), using the angular and continuation
checks. There are fewer than 1000 products. A placeholder
\(-P\) before maximization is harmless even when larger than
an actual value.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
In the dual check ({\small\ttfamily bridge\_\allowbreak{}dual.py})
(11) has weights in millionths and the 384 multipliers have
numerators at most \(P/10\). The dot products using the small
residues have magnitude at most
\(384\cdot4\cdot10^6P/10<2^{62}\). At a medium prime each
product uses one weight at most \(10^7\), with division by
\(10^6\) \textbf{before} multiplication by \(q\). Even charging
every multiplier in one residue would cost less than
\(384P\cdot22027\). Prior to these charges the starting vector
is checked within \(16P\), and each of 15 additions is bounded
by \(21P\). The absolute peaks are checked below \(10000P\)
before summation. A small-variable entry, apart from the dot
product just bounded, uses at most
\((5+2450\cdot21+15\cdot15)P\). The final sum, including
label budgets, uses Python integers.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
In the two-prime deduction ({\small\ttfamily bridge\_\allowbreak{}links.py})
the largest product for the angular index is below
\(630\cdot300\cdot5500\cdot(630\cdot2^{17})\).
The slack used as a penalty is truncated to \(10P\), so its
multiplication by a coefficient in millionths is bounded by
\(80\cdot10^6P<2^{62}\). For (16) discard nonpositive
differences and use (7) as above, since remaining positive
numerators are at most \(6P\) before rescaling. The two
continuation entries compared in (17) are in \([0,8\cdot2^{26}]\)
and their difference fits signed 32 bits. All subsequent
computations at scale \(P\) fit signed 64 bits.

\subsection*{\texorpdfstring{6. The full verification and separate consistency tests}{6. The full verification and separate consistency tests}}
\pdfbookmark[2]{6. The full verification and separate consistency tests}{bridge_arithmetic-6}
The entry point is the complete driver ({\small\ttfamily prime\_\allowbreak{}positivity.py}).
It runs the range checks with assertions and array bounds checking.
For the starting interval and the progression calculation the
additional integer ranges are proved in
\hyperref[doc:bridge_start]{the initial calculation, \S{}\S{}1 and 6\,\textsuperscript{\scriptsize\S8}} and
\hyperref[doc:bridge_front]{the progression calculation, \S{}\S{}2--4\,\textsuperscript{\scriptsize\S9}}.
For the upper ranges see \hyperref[doc:bridge_extension]{the extension, \S{}4\,\textsuperscript{\scriptsize\S10}},
\hyperref[doc:bridge_middle]{the prime weights, \S{}5\,\textsuperscript{\scriptsize\S11}} and
\hyperref[doc:bridge_limit]{the uniform estimate, \S{}2\,\textsuperscript{\scriptsize\S12}}. In the last case
the second moment numerator is at most
\(630\cdot2^{17}(30\cdot4096)^2<2^{62}\), before division by
the number of cells and the square of the scale \(5\cdot4096\).
The remaining scalar checks there use rational numbers.

Here are some of the separate tests in
the audit program ({\small\ttfamily bridge\_\allowbreak{}audit.py}).
These tests can detect errors. The universal bounds follow from the
proofs and the full range checks.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
For each odd prime through 127 the two finite transforms are
checked as polynomial identities. At \(z=e^{\pi i/p}\),
\(\cot(\pi s/(2p))=-i\sum_{j=1}^{p-1}z^{sj}\) for odd \(s\).
Cancel the common scalar in (1) of the common proof and use
\(z^p=-1\). After reduction the coefficient vector of each
difference alternates with constant magnitude and represents
a multiple of \(1-z+z^2-\cdots+z^{p-1}=0\).

\noindent\makebox[1.65em][l]{\(\bullet\)}%
Every exponential floor used in the two meshes of steps \(1/20\)
and \(1/1000\) is also checked with logarithms. For a proposed
floor \(a\) at \(j/d\), check \(\log a\le j/d<\log(a+1)\)
with the positive series of \S{}1 at scale \(10^{40}\) through
degree 99. The remaining tail is below one unit.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
For every word on three symbols of lengths one through six,
the cyclic histograms of all window maxima are checked by direct
enumeration. Another test uses a repeated word with larger
labels to check both second-moment procedures.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
Signed paths and the two cases of descent are compared with
direct modular calculations. A direct enumeration of short
progressions checks the periodic arrays and the handling of
incomplete blocks. Small continuation problems are tested against
exhaustive assignments.

\noindent\makebox[1.65em][l]{\(\bullet\)}%
The joint upper bound and the residue losses are tested at
primes with specified root. The test forms the products of
one to three small generators and the terms involving one
medium prime by direct modular inversion. It uses rational
arithmetic to compare that objective and the allowed deductions
with the integer bound. Further signed-row tests use three
different caps.

\clearpage
\subsection*{\texorpdfstring{7. A second calculation of the angular bounds}{7. A second calculation of the angular bounds}}
\pdfbookmark[2]{7. A second calculation of the angular bounds}{bridge_arithmetic-7}
An optional angle check ({\small\ttfamily check\_\allowbreak{}positivity\_\allowbreak{}angles.py})
starts with the cotangent sum itself. It checks all \(13\,600\,523\)
pairs of odd \(a\le8191\) and odd units modulo \(2a\), including
\(a=1\). This removes the row recursion from the comparison.
The check covers every entry used in \hyperref[doc:bridge_start]{the signed prefix\,\textsuperscript{\scriptsize\S8}}
and all three shorter tables used for angular bounds.

For \(0<v<a\) odd and \(z=(\pi v/(2a))^2\), the term of the
unsigned sum before applying its residue sign is
\begin{equation*}
\frac{\pi}{2a}\cot\frac{\pi v}{2a}
=\frac{\cos\sqrt z}{v(\sin\sqrt z/\sqrt z)}.
\end{equation*}
Use Machin's formula and the alternating arctangent series to
round \(\pi^2/4\) down at scale \(2^{82}\). A further floor gives
\(z\) within two units. Use the Taylor sums for cosine and sinc
through degree 14 in \(z\), with error below one unit since
\(3^{15}2^{82}<30!\). Evaluate from the highest degree down,
using the recursions \(R_j=1-zR_{j+1}/d_j\) with \(R_{14}=1\)
and \(d_j=(2j+1)(2j+2)\) or \((2j+2)(2j+3)\). For \(j\ge1\)
the multiplier is at most \(1/4\), so the roundoff stays below
two units before the final step and four units afterwards.
Both functions have derivative of magnitude at most \(1/2\)
in \(z\), using \(\int_0^1\cos(t\sqrt z)\,dt\) for sinc.
Allow 16 units in each direction and divide outwards at scale
\(2^{54}\). The direct sums fit signed 64 bits. If the multiplier
has gcd \(g\) with \(a\), the labels are multiples of \(g\)
with at most \(g\) repetitions on each side. The absolute sum
is thus at most \(2(1+\log a)+8192\cdot2^{-54}\).

The same direct sums at odd \(h\le567\) give the kernel values
at \(z=(h/567)^2\) by reciprocity. Interpolating on this finer
grid as in \hyperref[doc:bridge_common]{the common identities, \S{}5\,\textsuperscript{\scriptsize\S2}}
checks every entry of the correction table. The logarithm tables
are checked separately by the positive series through degree 49.

Finally, for each odd \(h\) below the crossing threshold, enumerate
all \(j\bmod2h\) coprime to \(h\) and both signs \(\delta\).
Solve \(jk\equiv-\delta\bmod h\) for the first eligible odd \(k\)
and visit the cells outwards from \(j/(2h)\). If the distance
\(\delta(2h\theta-j)\) in the cell runs from \(l\) to \(r\),
the preceding integer \(k'\) lies in the progression \(k+2mh\)
with \(m\ge0,\ k'>1/r-h\) and \(k'\le1/l+h\) when \(l>0\).
Use the direct bound for \(T_h((-1)^j\delta k)\) along with the
crossing and tail bounds of the \hyperref[doc:bridge_positivity]{intermediate proof, \S{}3\,\textsuperscript{\scriptsize\S4}}.
The check compares each resulting bound with the stored angular
envelope, allowing the absolute cap. At threshold 3001 this gives
\(7\,295\,652\) arcs and \(15\,678\,260\) cell comparisons per
cap, with \(c=11,14,18,20,23\). The check also covers thresholds
59 and 1201 at \(c=11\).

\clearpage

\section{The proof in Lean}\label{sec:lean}\label{doc:lean}

The Lean development starts from the double sum and proves both strict
inequalities for every prime. It uses the same cotangent reduction as the
preceding argument, with its own choice of cutoffs, subdivisions and finite
checks. In particular, the Lean proof does not read a table of conclusions
from the numerical proof. We describe the differences and give a worked
example of the passage from an integer comparison to an inequality on a
real interval.

\subsection*{Statement and division into ranges}
\pdfbookmark[2]{Statement and division into ranges}{lean-Statement}

The definitions of the two sums in \texttt{Maths/ThetaSum.lean} follow
the Formal Conjectures file \cite{fc}. For a prime $p>5$, the theorem
\texttt{ThetaSum.prime\_positivity\_explicit} gives
\[
  0<\sum_{h=1}^{p-1}\sum_{j=1}^{p-1}
       (-1)^{j+1+\lfloor hj/p\rfloor}.
\]
The terms are integers. The quotient inside the floor is rational and
nonnegative, so its natural floor agrees with integer division of $hj$
by $p$. The declaration \texttt{ThetaSum.prime\_strong\_all} has the sole
hypothesis that $p$ is prime. Its conclusion, with the integer sum
embedded in $\mathbb R$, is
\[
  \max\{p/1250,\,p\log p/46250\}<S(p).
\]
The three extra values are $S(2)=1$, $S(3)=2$ and $S(5)=4$. Lean evaluates
these by kernel reduction and uses $\log p\le p$ to check the second bound.

Put $x=\log p$ and $G(p)=\pi^2 S(p)/(8p)$. For $p>5$, the usual target
in the formal proof is
\[
  G(p)>g(x),\qquad g(x)=\max\{1/1000,\,x/37000\}.
\]
Indeed, $8/\pi^2>4/5$. The three results combined in
\texttt{prime\_strong} belong to the namespace \texttt{ThetaSum.PrimeSign}.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Range & Lean declaration & Principal estimate\\
\midrule
$x\le 24$ & \texttt{early\_strong} & Direct sums and signed prefixes\\
$24<x\le1050$ & \texttt{central\_strong} & Interval bounds for each residue\\
$1050\le x$ & \texttt{mid1050\_strong} & Successive bounds and a uniform tail\\
\bottomrule
\end{tabular}
\end{center}

For $x\le14$, it suffices to check $p\le1\,202\,604$. The integer test
gives $p<1000S(p)$, which implies $G(p)>1/1000$ since $\pi^2>8$.
For the intervals $[14,16]$, $[16,20]$ and $[20,24]$ the calculation
instead combines a finite initial segment of the signed sum with a
bound for the omitted terms.

At the other end, the final uniform estimate starts at $\log x=64$.
With $Q=p^{0.505}$ and $W_Q(a)=\max\{1/a-a/Q^2,0\}$, the lemma
\texttt{uniform\_rows} gives
\[
   \sum_{\substack{1\le a<p\\a\ {\rm odd}}} W_Q(a)T_a(p)
        \le 0.53x .
\]
Combining the initial contribution and the Fourier error gives
$G(p)>0.085x$. This argument uses a second moment of grouped square waves
and a count of coincidences of translated residues. It needs no numerical
tables. The intervening estimates cover $1050\le x\le e^{64}$.

\subsection*{What an interval certificate asserts}
\pdfbookmark[2]{What an interval certificate asserts}{lean-What}

In the central range Lean uses $Q=1462\sqrt p$. For a rational interval
$[l,h]\subseteq[24,1050]$ containing $x$, the reduction is
\[
 G(p)>0.616789x+0.296
   -\sum_{\substack{1\le a<p\\a\ {\rm odd}}}W_Q(a)T_a(p)-F(h),
\]
where $F(h)$ bounds the Fourier error. The proof of the complete
Kloosterman sum bound used here connects the extension-field sums to the
power sums of the two reciprocal roots of a quadratic polynomial. It
uses the formal development of the bound for curves by Math, Inc.\
\cite{math-inc}.

The interval calculation separates the part for which we use the
inverse residue of $p$ from the estimates common to all residue classes.
To describe that part, let
\[
 \begin{split}
  D&=\sum_{v\mid315}1/v=624/315,\qquad
  M=\max\{\lfloor Q\rfloor,\lfloor e^{100}\rfloor\},\\
  Z_c(n)&=D^{-1}\sum_{v\mid315}\frac{T^{(c)}_{nv}(p)}{v},
 \end{split}
\]
where $T^{(c)}$ is the signed row with each reciprocity edge capped at
$c+0.82$ before multiplication by its signed weight. Write $\mathcal A$
for the primes from $11$ to $53$ together with $25,27,49$, and
$\mathcal B$ for the primes from $54$ to $22026$. Let $\mathcal N$ be
the set of products of these generators up to $M$, including $1$.
Every $n\in\mathcal N$ has a unique factorization in these generators.
Write $i$ and $j$ for the numbers of factors in $\mathcal A$ and
$\mathcal B$, respectively, counted with multiplicity. The quantity
called \texttt{bridgeScore} in Lean is
\[
 U(p)=\sum_{n\in\mathcal N}\frac{z(n)}n,\qquad
 z(n)=
 \begin{cases}
 Z_{20}(n) & j=0,\ i\le3,\\
 (\log n+5/2)/2 & j=0,\ i>3,\\
 Z_{11}(n) & j=1,\ i\le1,\\
 \max\{13/8,Z_{11}(n)\} & \text{otherwise}.
 \end{cases}
\]
Let $\beta$ denote the value of the radial baseline at zero. The
estimate for the signed sum has the form
\[
  \sum_{\substack{1\le a<p\\a\ {\rm odd}}}W_Q(a)T_a(p)
   \le \frac{\beta x}{4}+B+R(l)+E(h)+D\,U(p).
\]
Here $B$ collects the baseline error and the bounds for the remaining
products, $E(h)$ accounts for clipping, and the cost $R(l)$ of the
radial polynomials is $3.446292$ for $l<26$ and $3.425128$ for $l\ge26$.
Thus, with $v=0.616789-\beta/4$, a sufficient upper bound on $U(p)$ is
\[
 A=\frac{\min\{vl,vh\}+0.296-g(h)-B-R(l)-F(h)-E(h)}{D}.
\]
Taking the minimum allows either sign of $v$. The strict inequality
in the initial reduction permits equality in $U(p)\le A$.

The verifier checks the hypotheses of these estimates. If they hold
and $A\ge0$, it records the triple
\[
  (L,H,C)=
  \bigl(\lceil10^6l\rceil,\ \lfloor10^6h\rfloor,\ \lfloor10^{11}A\rfloor\bigr).
\]
Otherwise it returns $(0,0,0)$, which cannot extend the covered range.
Rounding both endpoints inward and the allowance downward gives
\[
  L\le 10^6x\le H,\quad 10^{11}U(p)\le C
   \quad\Longrightarrow\quad
  S(p)>\max\{p/1250,\,p\log p/46250\}.
\]
The Lean lemmas \texttt{BridgeSetup.strong} and
\texttt{BridgeBook.Checked.ticket} establish these two steps.

\subsection*{Two checks at the left endpoint}
\pdfbookmark[2]{Two checks at the left endpoint}{lean-Two}

The first triple, from \texttt{GradesFront}, is
\[
  (24\,000\,000,\ 24\,125\,000,\ 702\,605\,687\,535).
\]
Fix $u=p^{-1}\bmod 630$. An affine bound for this class has an
endpoint $X_r$, an intercept $a$, a nonnegative slope parameter $b$ and
a tail bound $T_r^*$. For $H\le X_r$ the test is
\[
 a+\left\lceil\frac{(H-20\,000\,000)b}{1000}\right\rceil+T_r^*\le C.
\]
For $u=367$, the second entry of \texttt{StarNativeA} uses the endpoint
$29\,000\,000$. With the corresponding entry of \texttt{StarTails} the
left side is
\[
 588\,613\,172\,285+4\,125\cdot89\,294+100\,867\,564\,447
 =689\,849\,074\,482<C.
\]
For $u=13$, the first entry of \texttt{SiftNativeA} gives a bound
on progressions with exactly the displayed endpoints. Its upper bound
$694\,680\,167\,827$ is also below $C$. Both calculations apply throughout
$24\le x\le24.125$ in their respective classes.

There are $596$ interval triples, $1\,393$ affine bounds and $680$
progression bounds. Two auxiliary tables bound the sums over products
of small generators. For each table the verifier compares the proposed
bounds with a new calculation in $4\,095$ angular zones, at $20$
endpoints and for $2\,451$ prefix lengths, giving $200\,736\,900$
comparisons.

For each of the $144$ units modulo $630$, order the triples by increasing
$L$ and start with $k=24\,000\,000$. Whenever $L\le k<H$ and one
applicable bound passes, replace $k$ by $H$. Inductively the conclusion
holds for all primes in that class with $24<x\le k/10^6$. In particular,
a missed interval cannot be concealed by a successful later comparison.
The computation \texttt{central\_coverage} checks that $k$ reaches
$1\,050\,000\,000$ for every class. The theorem
\texttt{BridgeAudit.strong} proves the induction and hence the real
interval assertion.

\subsubsection*{Following one certificate through the proof}
The first example above involves three different assertions. The
allowance is a sufficient condition for the desired inequality. The
affine estimate verifies that condition for one residue and interval.
The coverage test shows that every admissible prime belongs to at least
one such interval with a successful estimate. The following modules
separate these steps. The first three names are relative to
\texttt{Maths}, the last two to \texttt{Maths.Research}.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Module & Role in the argument\\
\midrule
\texttt{ThetaSumBridgeProfiles} & Relate interval data to the analytic estimates\\
\texttt{ThetaSumBridgeGrade} & Round the allowance and endpoints\\
\texttt{ThetaSumBridgeCoverage} & Prove that the coverage test suffices\\
\texttt{ThetaSumCentralVerified} & Apply the test to the middle range\\
\texttt{ThetaSumPrimeVerified} & Combine the three ranges and check dependencies\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\subsection*{Reproduction and scope of the checks}
\pdfbookmark[2]{Reproduction and scope of the checks}{lean-Reproduction}

The development uses Lean and Mathlib v4.33.1 \cite{lean}. From the
\texttt{lean} directory of the companion package, with Python 3.10 or
later and Elan installed, run
\begin{footnotesize}
\begin{verbatim}
python -B bootstrap_external.py
lake exe cache get
python -B experiments/codex/check_prime_lean.py -j 8 --sweep-threads 1 --resume --fresh
lake env lean experiments/codex/CheckPrimeStatement.lean
lake env lean experiments/codex/CheckPrimeDecisions.lean
\end{verbatim}
\end{footnotesize}
The first command reconstructs the adapted curve files from the pinned
upstream sources. The Python driver builds the libraries and invokes Lean
on the arithmetic modules. All propositions and computations used in
this proof are in the Lean sources. On a first run in a clean directory
the driver recomputes all the finite checks. The option
\texttt{--resume} allows a later invocation to reuse a completed check
if its recorded input and output hashes agree. The two small client
files display the theorem statements and identify the compiled decisions
on which they depend.

The distinction between the two statements can be checked without
reading the reduction. In \texttt{CheckPrimeStatement.lean} the first
example includes both sums with \texttt{Finset.Ico 1 p}, the half-open
interval from $1$ to $p$. A second example replaces the rational
floor by natural-number division. The third applies the quantitative
theorem with no hypothesis beyond primality. These checks also give
a short way to test an import of the final result in another project.

\subsubsection*{Computational assumptions}

The transitive dependencies of the five final theorems agree. Besides
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound},
they include $100$ equations introduced by \texttt{native\_decide}.
Each records that a compiled Boolean test returned true. There is no
\texttt{sorryAx}. The kernel checks the deductions from those equations,
including the proofs that the tests suffice. Their evaluation relies on
the Lean compiler and runtime. A fresh kernel replay retains these
equations as axioms.

\subsubsection*{Rebuilding the proof}
A second build reused the pinned packages, rebuilt all $1\,346$
project modules and recomputed the finite tests. The imports, declaration
types and bodies agreed in all $15\,299$ declarations compared, including
those in the $259$ modules whose binary files differed. Both builds
passed a fresh kernel replay. The comparison tests reproducibility with
the same toolchain. The files \texttt{prime-axioms.txt} and
\texttt{prime-replay.json} in \texttt{output/lean} record the dependencies,
source hashes and individual propositions.

The comparison concerns the declarations reachable from the project
modules in this proof. A change to a binary file need not change its
mathematical contents. The comparison therefore checks the imported
modules, declaration names and kinds, safety annotations, universe
parameters, types and expression bodies. Three additional compiled
decisions appear in the modules inspected but do not occur in the
dependencies of the theorem. The replay record lists them separately.

\clearpage
\markboth{References}{}
\pdfbookmark[1]{References}{references}

\end{document}